\documentclass{amsart}

\usepackage{microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage{booktabs}
\usepackage{mathtools,amssymb}
\usepackage{tabularx,graphicx,float}
\usepackage{enumitem}
\usepackage[colorlinks,citecolor=black,linkcolor=black,urlcolor=black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The sphere packing problem in dimension 4},
 pdfsubject={The sharp density bound and periodic equality in dimension four, formalized in Lean 4},
 pdfkeywords={sphere packing, four dimensions, 24-cell, positive definite kernels, formal verification, Lean, rigidity},
 pdfauthor={},pdflang={en-US}}
\usepackage{xurl}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{.5\linespacing\@plus.2\linespacing}{-.5em}{\normalfont\itshape}}
\makeatother

\newcommand{\R}{\mathbb{R}}

\title{The sphere packing problem in dimension 4}
\date{December 16, 2026}

\begin{document}

\begin{abstract}
We prove that the greatest upper density of a packing of
congruent balls in four dimensions is $\pi^2/16$. Up to scaling and
isometry, the $D_4$ lattice packing is the unique periodic maximizer.
For any finite set of centers in a packing of unit balls, the balls of
radius $\sqrt2$ about those centers have a union of volume at least eight
per center. The proof combines a sharp cubic weighted count of neighbors
with a partition of the open neighborhood into sectors. A single angular
comparison on chains of faces yields the score inequalities for cells
with four or five sites. The formal proof checks the polynomial and
matrix certificates by exact arithmetic.
The author was made aware of a
solution produced by an internal version of Claude at Anthropic
several months ago.
\end{abstract}

\maketitle

\tableofcontents

\nocite{BV,DLLK,Hales,Lean,Marchal,Mathlib,Tomar}
\section{Introduction}\label{sec:intro}

The sphere packing problem asks how much of $\R^n$ can be filled by
congruent balls with disjoint interiors. Such a set of balls is called
a sphere packing, and its density is the fraction of space that the
balls cover, taken as an upper limit over large balls. The greatest
possible density is known in dimension $1$, where it is trivial, and in
dimensions $2$ \cite{Thue,FejesToth}, $3$ \cite{HalesKepler}, $8$
\cite{Viazovska} and $24$ \cite{CKMRV}. In dimension four the densest
known packing places the centers on a scaled copy of the lattice
\[
 D_4=\{z\in\mathbb Z^4:\textstyle\sum_i z_i\ \text{is even}\},
\]
and its density is $\pi^2/16\approx0.6168502751$. Korkine and Zolotarev
proved that no lattice packing is denser \cite{KZ}.

We prove that no packing is denser. Thus
$\pi^2/16$ is the greatest density of a sphere packing in $\R^4$. We
also prove that, up to scaling and isometry, the $D_4$ packing is the
only periodic packing of this density. The proof is formalized in
Lean~4~\cite{Lean} with Mathlib~\cite{Mathlib}. In particular, the
formalization proves the geometric reductions and verifies the
polynomial identities and inequalities on which they depend.

Throughout, the balls have radius one, so that a packing is a set of
centers $\Lambda\subset\R^4$ at pairwise distance at least two. We allow
the empty set. Since the open unit balls of a packing are disjoint,
every bounded set contains finitely many centers. We write $|\cdot|$ for
Euclidean length on vectors and Lebesgue volume on regions, $B_t(y)$ for
the closed ball of radius $t$ about $y$, and $v=\pi^2/2$ for the volume
of a unit ball. In this normalization the $D_4$ packing has its centers
on $\sqrt2D_4$, whose least nonzero length is two and whose covolume is
$2(\sqrt2)^4=8$.

Our main theorem gives a lower bound for the volume of a union of balls
of radius $\sqrt2$ about centers of a packing. The bound contains a
correction term that depends on a weighted count of neighbors. Write
$x_+=\max\{x,0\}$. For $p\in\Lambda$ and $X\subseteq\Lambda$, put
\[
 \begin{gathered}
 a=\sqrt2,\qquad L=2a,\qquad g=L-2,\\
 w(d)=\left(\frac{(L-d)_+}{g}\right)^3,\qquad
 B_X(p)=\sum_{q\in X\setminus\{p\}}w(|p-q|).
 \end{gathered}
\]
The weight $w$ decreases from $w(2)=1$ to zero at distance $L$, so
only distances in $[2,L)$ contribute to $B_X(p)$, which we call the
\emph{cubic count}. In $\sqrt2D_4$ every point has 24 neighbors at
distance two and no other neighbor closer than $L$, so its cubic count
is 24. In this notation a subscript that denotes a set
indicates a weighted count, whereas a subscript that denotes a radius
indicates a ball.

\begin{theorem}[Sharp density bound and periodic uniqueness]\label{thm:main}
Let $\Lambda$ be a packing of unit balls in $\R^4$.
\begin{enumerate}[label=(\alph*)]
\item For every finite $X\subseteq\Lambda$,
\begin{equation*}\tag{1}\label{eq:union}
 \left|\bigcup_{p\in X} B_a(p)\right|
 \ge 8\,\#X+\frac16\sum_{p\in X}(24-B_\Lambda(p))
 \ge 8\,\#X .
\end{equation*}
\item For every $t>0$ and every $y\in\R^4$, the fraction of
$B_t(y)$ covered by the unit balls is at most
\begin{equation*}\tag{2}\label{eq:window}
 \frac{\pi^2}{16}\left(1+\frac{1+\sqrt2}{t}\right)^4 .
\end{equation*}
Consequently the upper density is at most $\pi^2/16$, and the upper
number of centers per unit volume is at most $1/8$.
\item The lattice $\sqrt2D_4$ attains both values. For a packing
with finitely many translation orbits, equality in either density
bound holds if and only if the packing is isometric to $\sqrt2D_4$.
\end{enumerate}
\end{theorem}

Here the upper density is the upper limit, as $t\to\infty$, of
\[
 \sup_{y\in\R^4}
 \frac{\big|B_t(y)\cap\bigcup_{p\in\Lambda} B_1(p)\big|}{v t^4}.
\]
The upper number of centers per unit volume, or center density, is
defined in the same way with the numerator replaced by
$\#(\Lambda\cap B_t(y))$. Since \eqref{eq:window} is uniform in $y$, the
same bounds hold for a fixed window center. Rescaling preserves upper
density for any common positive radius. Disjoint open balls have the
same maximum even with all windows centered at the origin.

We call a packing \emph{periodic} if its group of translations has
finitely many orbits on the centers. A packing invariant under a
full-rank lattice of translations has this property, since a bounded
fundamental region contains only finitely many centers. The periodicity
hypothesis in Theorem~\ref{thm:main}(c) is necessary. Deleting one ball
from the lattice packing gives a nonperiodic packing with both densities
unchanged (Section~\ref{window:attainment}).

\subsection{Previous results}

For arbitrary packings in $\R^4$, upper bounds on the density include
the linear programming bound of Cohn and Elkies \cite{CE}, the
three-point bound $0.636108$ of Cohn, de Laat and Salmon \cite{CdLS},
and the bound $0.63477$ of Bhattacharjee, Bhattacharya, Mandal and
Bhattacharya from truncated Voronoi cells~\cite{BBMB}. The November 28,
2026 version of Cohn's table~\cite{CohnTable} lists an upper bound due
to Kravatskiy, which rounds up to $0.629521$.

Locally, a ball in $\R^4$ touches at most 24 others \cite{Musin}, and
the centers of 24 balls that touch it are the vertices of a regular
24-cell \cite[Theorem~5.3]{DLLK}. The exact certificate for this
uniqueness is one of the ingredients of our proof.

\subsection{Proof strategy}

Our starting point is a covering property of the lattice $\sqrt2D_4$.
Every point of $\R^4$ lies within $\sqrt2$ of this lattice, by the
rounding argument at the end of Section~\ref{window:propagation}. Thus
the balls of radius $\sqrt2$ about the lattice points cover $\R^4$.
Since the covolume is eight, their union covers an average of eight units
of volume per lattice point. For an arbitrary packing we enlarge all
balls to radius $\sqrt2$ and bound the volume of their union from below.
A ball of radius $\sqrt2$ about one center can meet many of the
other enlarged balls, so this volume is shared between centers. The
inequalities in \eqref{eq:union} give a lower bound of eight units per
center for every finite subset of an arbitrary packing.

Part (b) of Theorem~\ref{thm:main} follows from \eqref{eq:union} by
counting. If $X$ consists of the centers within $t+1$ of $y$, then the
enlarged balls about $X$ lie in $B_{t+1+a}(y)$, and therefore $8\,\#X$
is at most the volume of that ball. Section~\ref{sec:window} gives this
argument and proves (c). It remains to explain the two inequalities in
\eqref{eq:union}, which have different sources.

\paragraph{The local count.}
The second inequality in \eqref{eq:union} holds because
$B_\Lambda(p)\le24$ at every center. Section~\ref{sec:local} proves
this bound, and shows that equality holds only if the neighbors of
positive weight form a regular 24-cell of radius two. To see how,
suppose that the count is at least 24 and keep only the neighbors of
positive weight. We move these radially outward until their total
weight is exactly 24, leaving them fixed in the equality case. After
the move the neighbors are still at distance at least two from each
other and from the center. We then show that the nearest 24 neighbors
carry all the weight and form a regular 24-cell of radius two. This
also rules out a count above 24, because then every neighbor would
have moved beyond distance two.

The argument has three parts. First, a positivity certificate bounds
the number of neighbors of positive weight by 78. Second, positivity
certificates at total weight exactly 24 show that the nearest 24
neighbors have total radial excess less than $10^{-4}$ over radius
two. Third, in this range a pairing argument places the 24 nearest
directions near the vertices of a regular 24-cell, and an infinitesimal
rigidity estimate then forces equality. The exact certificate of
\cite{DLLK} for the uniqueness of the 24-cell gives polynomial
identities whose slack terms are nonnegative when all cosines are at
most $1/2$. In our setting a cosine above $1/2$ can occur when a
neighbor lies beyond distance two, and we bound what the identities then
lose. Sections~\ref{app:stars} and~\ref{app:pairing} give the
certificates. They use harmonic kernels on the sphere, the three-point
kernels of \cite{BV}, the kernel on pairs of directions of
\cite{DLLK}, and an integer certificate for the rigidity estimate.
Our estimate is related to Tomar's
infinitesimal rigidity bound for the 24-cell~\cite{Tomar}.

To bound the total radial excess $\sigma$, Section~\ref{local:return}
uses the weights $w_i$ outside the nearest 24. If one weight is large
enough, we test its direction alone. Otherwise the bound on each weight
and the total weight give a lower bound on $\sum_i w_i^{2/3}$, and
we test all these directions together. Once $\sigma<10^{-4}$, the
rigidity estimate puts each of the 24 directions within $10\sigma$ of
its assigned unit vector. The nearest 24 lose at least $\sigma$ in
weight, while separation allows the others to supply at most
$54(52\sigma)^3$ (Section~\ref{local:small}). Since the total weight
of all neighbors is 24, we must have $\sigma=0$.

\paragraph{The volume inequality.}
For the first inequality in \eqref{eq:union} we adapt the idea of
Marchal cells \cite{Hales,Marchal}. In dimension three Marchal used
such cells to reduce the Kepler conjecture to an inequality of the
form $\sum M(|v|)\le12$ over the neighbors $v$ at distance between
$2$ and $\sqrt8$, where $M$ is a quartic polynomial
\cite[Remark~3]{Hales}. The weight $w$ and the bound
$B_\Lambda(p)\le24$ play the corresponding roles here.

Fix the finite set $X$ and call its points sites.
Section~\ref{sec:partition} partitions the open neighborhood of $X$,
which is the set of points at distance less than $a$ from $X$, into
sectors. Each sector is labeled by a set $S$ of at most five sites and
is part of a full cell $K_S$ that depends on $S$ alone.
Section~\ref{sec:account} gives each full cell a score. The score is the
volume of the cell, minus twelve times the fraction of directions that
the cell occupies at each of its sites, plus $w(\ell)/3$ times the
fraction that it occupies at the midpoint of each of its edges, where
$\ell$ is the length of the edge. The score of each sector is a
nonnegative multiple of the score of its full cell. If every full cell
has nonnegative score, then so does every sector. Summing over the
sectors gives the volume bound of Proposition~\ref{prop:account}(b)
with the count $B_X(p)$. Since $B_X(p)\le B_\Lambda(p)$, replacing it
by the ambient count can only decrease the deficit. This proves the
first inequality in~\eqref{eq:union}.

Thus the first inequality reduces to the claim that the scores of the
full cells are nonnegative, which we prove in Section~\ref{sec:signs}.
For at most three sites this is a direct calculation. For four and five
sites we subdivide the cells into simplices indexed by nested faces.
We need only control the sum of their scores. A single angular
comparison, averaged with the barycentric coordinates of the
circumcenters, gives a nonnegative total in both cases.
Section~\ref{app:cells} proves this comparison.

Section~\ref{sec:verification} explains how Lean expresses the density
bounds and how its kernel checks the proof.

\subsection{Organization and conventions}

All terminating decimals in mathematical bounds denote exact rationals.
The table separates the main deductions from the estimates they use.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Proof & Certificates and checks\\
\midrule
Cubic count at most 24, with its equality case
 & Section~\ref{sec:local}
 & Sections~\ref{app:stars} and~\ref{app:pairing}\\
Sectors partition the open neighborhood of $X$
 & Section~\ref{sec:partition} & none\\
Volume inequality from the cell scores
 & Section~\ref{sec:account} & none\\
Nonnegative scores of the full cells
 & Section~\ref{sec:signs}
 & Section~\ref{app:cells}\\
Density bound, attainment and periodic equality
 & Section~\ref{sec:window} & none\\
Formal statements and verification
 & Section~\ref{sec:verification} & throughout\\
\bottomrule
\end{tabular}
\end{center}
\section{The cubic count at a single center}\label{sec:local}

This section proves the second inequality in \eqref{eq:union} and
determines when equality holds.

\begin{proposition}[Local count]\label{prop:local}
For every packing $\Lambda$ and every center $p\in\Lambda$,
\begin{equation*}\tag{3}\label{eq:count}
 \begin{aligned}
 &B_\Lambda(p)\le24,\\[-2pt]
 &B_\Lambda(p)=24\quad\Longleftrightarrow\quad
 \text{the positive support is a regular}\\[-2pt]
 &\phantom{B_\Lambda(p)=24\quad\Longleftrightarrow\quad}
 \text{24-cell of radius two about }p .
 \end{aligned}
\end{equation*}
Here the positive support consists of the $q\in\Lambda\setminus\{p\}$
with $|p-q|<L$.
\end{proposition}

The proof occupies the rest of this section, and its certificates are in
Sections~\ref{app:stars} and~\ref{app:pairing}. First, we bound the
number of neighbors of positive weight. If their total weight, which we
call the mass, is at least 24, we then move them outward until the mass
is exactly 24. For a configuration of mass 24, we call the nearest 24
sites inner and the others omitted. Let $D$ be the mass of the
omitted sites. Let $\sigma$ be
the sum of the amounts by which the inner radii exceed two, and $E$
the sum of the amounts by which the cosines between inner directions
exceed $1/2$. We bound these quantities in several steps until we reach
$\sigma=0$ and $D=0$. The following table lists the steps and the
certificates that they use.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Section & Conclusion & Certificate\\
\midrule
\ref{local:budget} & At most 78 sites
 & Section~\ref{stars:sites}\\
\ref{local:mass} & Mass exactly 24 and $D<.16$
 & Section~\ref{stars:dispersion}\\
\ref{local:excess} & Linear bounds for $\sigma$ in terms of $D$, and $E\le9\sigma/4$ under a cosine cap
 & in the text\\
\ref{local:marked} & $D<.02$ and $\sigma<.0055606$
 & Section~\ref{stars:marked}\\
\ref{local:return} & $\sigma<.0001$
 & Sections~\ref{stars:harmonic}, \ref{stars:single} and~\ref{stars:exterior}\\
\ref{local:small} & $\sigma=0$ and $D=0$
 & Proposition~\ref{pair:statement}\\
\bottomrule
\end{tabularx}
\end{center}

We translate the center to zero and keep only the sites $d_i u_i$ of
positive weight, where $|u_i|=1$ and $2\le d_i<L$. We call this
configuration a star with radii $d_i$ and directions $u_i$, and we write
$N$ for its number of sites. It is convenient to measure a radius by its
inward fraction
\[
 b_i=\frac{L-d_i}{g}\in(0,1],\qquad d_i=L-gb_i,\qquad w_i=w(d_i)=b_i^3 .
\]
Put $t_{ij}=u_i\cdot u_j$, including $t_{ii}=1$.
For distinct indices the separation condition $|d_iu_i-d_ju_j|\ge2$ is
\[
 t_{ij}\le s(d_i,d_j),\qquad
 s(d,r)=\frac{d^2+r^2-4}{2dr}.
\]
For fixed $r\in[2,L]$, the function $d\mapsto s(d,r)$ is nondecreasing
and convex for $d\ge2$, since
\[
 \partial_d s=\frac{d^2+4-r^2}{2d^2r}\ge0,\qquad
 \partial_d^2s=\frac{r^2-4}{d^3r}\ge0.
\]
The same holds with the two variables exchanged. In particular,
$t_{ij}\le s(L,L)=3/4$ for $i\ne j$. Finally, if
$x,y\ge2$ then
\begin{equation}\label{local:pair}
 4s(x,y)\le x+y-2,
\end{equation}
because the difference of the two sides, multiplied by $xy$, equals
$(x-2)(y-2)(x+y+2)\ge0$.

\subsection{Site budget}\label{local:budget}
We begin by showing that a star has at most 78 sites. The degree-16
polynomial $f=\sum_j A_j P_j$ of Section~\ref{stars:sites} has integer
coefficients $A_j\ge0$ in the basis $P_j=U_j/(j+1)$, where $U_j$ is the
Chebyshev polynomial of the second kind. Thus $P_j$ is the Gegenbauer
polynomial with parameter one normalized by $P_j(1)=1$. We have
$f\le0$ on $[-1,3/4]$. On $N$
directions the harmonic addition formula gives $A_0N^2\le\sum_{i,j}f(t_{ij})$,
while the sign of $f$ off the diagonal gives $\sum_{i,j}f(t_{ij})\le N f(1)$.
If $N>0$, it follows that
\[
 N\le\frac{f(1)}{A_0}=\frac{6301}{80}<79.
\]
Thus $N\le78$ in all cases.

\subsection{Exact normalization}\label{local:mass}
Next, we reduce to stars of mass exactly 24 and show that $D<.16$ for
such a star.

Let $B=\sum_i w_i$ be the mass of the star. Suppose $B\ge24$, so
$N\ge24$ since each weight is at most one. We choose $0<z\le1$ with
$z^3B=24$ and replace each inward fraction $b_i$ by $zb_i$. This
multiplies each weight by $24/B$, so the new mass is 24. The radii stay
in $[2,L)$, increase weakly and preserve order and ties. Thus the new
star is separated, by the monotonicity of $s$. If $B>24$, then every new
radius is strictly greater than two. We will show that mass 24 forces
the entire positive support to be a regular 24-cell of radius two, and
this also rules out $B>24$. From now on we use the normalized radii.

Write $P$ for the nearest 24 sites, breaking ties arbitrarily, and $Q$
for the rest. Thus $P$ consists of the inner sites and $Q$ of the
omitted ones. With $\delta_i=d_i-2=g(1-b_i)$ put
\[
 D=\sum_{i\in P}(1-w_i)=\sum_{e\in Q} w_e,\qquad Z=\sum_iw_i(1-w_i),\qquad
 \sigma=\sum_{i\in P}\delta_i .
\]
The two expressions for $D$ agree because the mass is 24, and the sum
$Z$ runs over all sites.

Put $m_0=\min_{i\in P} w_i$. The ordering of the sites gives $w_e\le m_0$
on $Q$. Thus $w_i(1-w_i)\ge m_0(1-w_i)$ for $i\in P$ and
$w_e(1-w_e)\ge(1-m_0)w_e$ for $e\in Q$. Hence
\[
 \begin{aligned}
 Z&\ge m_0D+(1-m_0)D=D,\\
 Z&=2D-\sum_{i\in P}(1-w_i)^2-\sum_{e\in Q}w_e^2\ge2D(1-D).
 \end{aligned}
\]
The last step holds because the sum of the squared losses on $P$ and the
sum of the squared weights on $Q$ are each at most $D^2$. The dispersion
certificate of Section~\ref{stars:dispersion} at mass
\emph{exactly 24} gives $Z<.255$. Consequently, the first inequality
excludes $D\ge1/2$ and the second excludes $[.16,1/2]$, since there
$2D(1-D)\ge.2688$. This proves that $D<.16$.

Section~\ref{stars:dispersion} obtains the dispersion bound from four
residual polynomials, weighted and summed over the sets of one to
four sites. The summation uses the fact that the weights outside a set $I$
total $24-\sum_{i\in I}w_i$, which requires mass exactly 24. It also
uses the bound $N\le78$ from Section~\ref{local:budget}.

\subsection{Angular excess}\label{local:excess}
We now bound $\sigma$ in terms of $D$, and $E$ in terms of $\sigma$ when
the cosines between inner directions are suitably capped. Put
$\Delta(t)=(t-1/2)_+$ and
\[
 E=\sum_{\{i,j\}\subset P}\Delta(t_{ij}).
\]
We prove three facts.
\begin{enumerate}[label=(\roman*)]
\item If $m,k\ge0$, $D<1-m^3$ and $k(1+m+m^2)\ge.82843$, then
$\sigma\le kD$. In particular $\sigma\le .285D$ if $D\le.08$,
$\sigma\le.294D$ if $D\le.16$, and $\sigma\le.27803D<.0055606$ if $D<.02$.
\item For distinct $i,j\in P$ we have
$t_{ij}\le1/2+(\delta_i+\delta_j)/4$. Consequently
$t_{ij}\le1/2+\sigma/4$ and $4\Delta(t_{ij})\le\delta_i+\delta_j$.
\item If the inner cosines are at most $c=.514846$, then
$E\le9\sigma/4$.
\end{enumerate}

For (i), let $i\in P$. Since $1-b_i^3\le D<1-m^3$, we have $b_i>m$.
As $g<.82843$, this gives
\[
 \delta_i=g(1-b_i)\le k(1+m+m^2)(1-b_i)\le k(1+b_i+b_i^2)(1-b_i)=k(1-w_i),
\]
and summing over $P$ gives $\sigma\le kD$. The three special cases use
$(k,m)=(.285,.972)$, $(.294,.943)$ and $(.27803,.9932)$, together with
$.27803\cdot.02=.0055606$.

For (ii), we use \eqref{local:pair} with $x=d_i$ and $y=d_j$ and the
separation condition. Since $d_i+d_j-2=2+\delta_i+\delta_j$, this gives
$4t_{ij}\le2+\delta_i+\delta_j$.

For (iii), suppose that the inner cosines are at most $c$. We
first show that each direction has at most nine other
inner directions with cosine above $1/2$. To see why, we project those
directions to the orthogonal three-space and normalize. For two of them
with pivot cosines $x,y>1/2$, the projected cosine is at most
\[
 \frac{c-xy}{\sqrt{(1-x^2)(1-y^2)}}\le\frac{4c-1}3=\bar c,\qquad
 \bar c=\frac{44141}{125000}.
\]
Indeed, the pivot cosines lie in $(1/2,c]$. The derivative of the left side
in $x$ has the sign of $cx-y$, which is negative since $cx\le c^2<1/2<y$.
The same holds in $y$, so the left side is at most its value at $x=y=1/2$.
The polynomial $(t-\bar c)(t+1)(t+3/5)^2$ is nonpositive on $[-1,\bar c]$.
In increasing Legendre degree its coefficients are
\[
 18/25-82\bar c/75,\quad (42-54\bar c)/25,\quad
 282/175-22\bar c/15,\quad (22-10\bar c)/25,\quad 8/35 .
\]
They are positive, and the value at one, $128(1-\bar c)/25$, is below ten times
the constant coefficient. The argument of Section~\ref{local:budget}, with
Legendre polynomials on $S^2$ in place of the $P_j$, therefore gives fewer
than ten projected directions. Finally, we sum the bound in (ii) over the
pairs with cosine above $1/2$, at most nine of which contain any given site,
and obtain $E\le9\sigma/4$.

\subsection{The marked inequality}\label{local:marked}
We show that $D<.02$. If the omitted sites carry mass at least $.02$, the
separation conditions force enough angular excess among the inner
directions to contradict Section~\ref{local:excess}(iii).

We use the angular inequality of Section~\ref{stars:marked}. Give
each omitted direction $e$ a mark $a_e\in[0,1]$ with
$n=\sum_Q a_e^2\le1$. Suppose that the inner cosines are at most $c$,
the mixed cosines are at most $(1-a_e)b_0+a_e b_1$ and the cosines
between distinct omitted directions are at most $3/4$. Then
$E>L_0+(1-n)v_0$, where
\[
 (c,b_0,b_1,L_0,v_0)=(.514846,.70741,.59407,.13559,-.155143).
\]

Suppose $.02\le D\le.16$ and put $U=2.048$, $q=.20$ and $k=.58$.
There are at most $78-24=54$ omitted sites by
Section~\ref{local:budget}. By Section~\ref{local:excess}(i) we have
$\sigma\le.294D\le.04704$, so that $2+\sigma\le U\le4c$.
Thus every inner radius is at most $U$, and (ii) gives inner cosines at
most $(2+\sigma)/4\le c$. Consequently $E\le9\sigma/4$ by (iii).

We now choose the marks. Let $\beta=(\sum_Qb_e^2)^{1/2}$, put
$\zeta=\max\{k,\beta\}$ and $a_e=b_e/\zeta$. Then $n=\beta^2/\zeta^2\le1$,
so each mark lies in $[0,1]$, and $ka_e\le b_e$ because $\zeta\ge k$. We
also have
\[
 D^2\le q^2n^3 .
\]
Indeed, each $b_e$ is at most $\beta$, so that $D=\sum_Qb_e^3\le\beta^3$. If
$\beta\le k$ this gives $D^2\le\beta^6=k^6n^3\le q^2n^3$, since $k^3\le q$.
Otherwise $n=1$ and $D\le q$.

For the mixed cap, we have $d_e=L-gb_e\le L-gka_e$.
Squaring gives $2.82842<L<2.82843$, so $d_e\le2.82843-.82842ka_e$.
Since $U\in[2,L]$, the function $s(U,\cdot)$ is nondecreasing and convex
on $[2,\infty)$. Its secant bound gives
\[
 t_{ie}\le s(U,d_e)\le(1-a_e)\,s(U,2.82843)+a_e\,s(U,2.82843-.82842k).
\]
The two values of $s$ are at most $b_0$ and $b_1$ by exact rational
evaluation. The marked inequality therefore applies, and
$E>L_0+(1-n)v_0$.

We use the same marks throughout, but take two linear lower bounds
for $n$. On each interval $[d_0,d_1]$ in the following display, the cubic
$d^2-q^2(\alpha d+\gamma)^3$ has nonnegative coefficients in the basis
$(d_1-d)^{3-j}(d-d_0)^j$ for $0\le j\le3$, where $\alpha d+\gamma$
is the indicated linear function. Since $D^2\le q^2n^3$, this gives
\[
 n\ge
 \begin{cases}
  5.45D+.1063 & \text{if } .02\le D\le.08,\\
  3.95D+.225 & \text{if } .08\le D\le.16 .
 \end{cases}
\]
In the first interval we also have the stronger bound
$\sigma\le.285D$ from Section~\ref{local:excess}(i). Thus
\[
 .64125D\ge E>.13559-.155143(.8937-5.45D).
\]
In the second interval we obtain
\[
 .6615D\ge E>.13559-.155143(.775-3.95D).
\]
In each case the right side exceeds the left at both endpoints,
hence throughout the interval. Since $D<.16$, this proves
\[
 D<.02,\qquad \sigma\le KD<\sigma_1,\qquad
 K=.27803,\qquad \sigma_1=.0055606.
\]

\subsection{Two cases at exact mass}\label{local:return}
We next prove that $\sigma<.0001$. The omitted sites must carry
mass $D\ge\sigma/K$. If one of them carries a large share of the
required mass, its direction alone forces a large harmonic energy
on the inner directions. Otherwise the sum of the squared inward
fractions is large, and we use all the omitted directions together.

For the five positive coefficients $\mu_j$ of
Section~\ref{stars:harmonic}, put
\[
 \mathcal M=\sum_{i,k\in P}\sum_{j=1}^5\mu_jP_j(t_{ik}).
\]
This includes both orders and the diagonal. The corresponding price
for an unordered pair is $2\sum_j\mu_j(P_j(t)+1/23)$, since
$2\cdot276/23=24$. We use the following bounds.
\begin{enumerate}
\item[(U)] If the inner cosines off the diagonal are at most $.503$,
then $\mathcal M\le E+.000407$ (Section~\ref{stars:harmonic}).
\item[(S)] If one direction has cosine at most $.70711-h$ with
every inner direction, where $.014\le h\le.0565$, then
$\mathcal M\ge4.5h^2$ (Section~\ref{stars:single}).
\item[(L)] Give the at most 54 omitted directions depths
$0\le h_e\le11/200$. Suppose $t_{ie}\le L/4-h_e$ for every
$i\in P$ whenever $h_e>0$, with no mixed condition at zero depth.
If also $t_{ef}\le s(L-4h_e,L-4h_f)$ for distinct $e,f\in Q$,
then $\mathcal M\ge3.7\sum_Q h_e^2$ (Section~\ref{stars:exterior}).
\end{enumerate}
Since $1/2+\sigma/4<.503$, Section~\ref{local:excess}(ii) and (iii)
and (U) give
\[
 \mathcal M\le E+.000407\le\tfrac94\sigma+.000407 .
\]

To measure the space needed by a direction $e\in Q$, put
\[
 C=.2057,\qquad h_e=(Cb_e-\sigma^2/8)_+ .
\]
These depths satisfy both cosine conditions of (L). Indeed, with
$r=d_e=L-gb_e$ the identity
\[
 4r(2+\sigma)\big(L/4-s(2+\sigma,r)\big)
   =(2r-L\sigma)(L-r)-2\sigma^2
\]
gives $L/4-s(2+\sigma,r)\ge Cb_e-\sigma^2/8$, since $r\ge2$ and
$g(1-L\sigma/4)/(2(2+\sigma))\ge C$ for $0\le\sigma\le\sigma_1$.
Thus $t_{ie}\le s(2+\sigma,r)\le L/4-h_e$ when $h_e>0$.
Also $4C\le g$, so $d_e\le L-4h_e$, and monotonicity of $s$ gives
the condition on $t_{ef}$. For $\varepsilon=1/1000$ we have
\[
 h_e^2\ge (1-\varepsilon)C^2b_e^2-\frac{\sigma^4}{64\varepsilon},
\]
by $(x-z)_+^2\ge x^2-2xz$ and $2xz\le\varepsilon x^2+z^2/\varepsilon$
for $x,z\ge0$.

Suppose now that $.0001\le\sigma<\sigma_1$. Put $y=(\sigma/K)^{1/3}$,
so $.0711\le y\le.2715$. Exact mass gives
$\sum_Q b_e^3=D\ge y^3>0$. Choose $e_*\in Q$ with $b_{e_*}$ maximal.

\paragraph{Case 1.} Suppose $b_{e_*}\ge.97y$. Since $\sigma<\sigma_1$,
\[
 h_{e_*}\ge h=.97Cy-\sigma_1^2/8,\qquad .014\le h\le.0565 .
\]
Thus every $t_{ie_*}$ is at most $L/4-h<.70711-h$, and (S)
gives $\mathcal M\ge4.5h^2$.

\paragraph{Case 2.} Suppose $b_{e_*}<.97y$. Then
$h_e\le.97C\cdot.2715<11/200$ for every $e\in Q$, so (L) applies.
We claim that $\sum_Q b_e^2\ge1.13y^2$. Write $z_e=b_e/y$ and
$x=z_{e_*}$. Since $\sum_Q z_e^3\ge1$, if $x\le.88$ then
$\sum_Q z_e^2\ge1/.88>1.13$. Otherwise
\[
 \Big(\sum_{e\ne e_*}z_e^2\Big)^3
 \ge\Big(\sum_{e\ne e_*}z_e^3\Big)^2
 \ge(1-x^3)^2\ge(1.13-x^2)^3 .
\]
The first inequality follows by bounding each $z_e$ in the sum
by the square root of the sum of squares. The last follows by the
interval sign test of Section~\ref{stars:sites} on $[.88,.97]$.
Adding $x^2$ after taking cube roots proves the claim. By (L) and
the squared depth bound we obtain
\[
 \mathcal M\ge3.7\left((1-\varepsilon)C^2\cdot1.13y^2
                    -\frac{54\sigma_1^4}{64\varepsilon}\right).
\]

In each case the lower bound contradicts the upper bound.
Indeed, writing $H(y)=9Ky^3/4+.000407$, we have $\mathcal M\le H(y)$,
whereas
\[
 \begin{aligned}
 4.5(.97Cy-\sigma_1^2/8)^2-H(y)&\ge10^{-7},\\
 3.7\left((1-\varepsilon)C^2\cdot1.13y^2
           -\frac{54\sigma_1^4}{64\varepsilon}\right)-H(y)&\ge10^{-7}.
 \end{aligned}
\]
Both cubic inequalities follow by the same interval sign test on
$[.0711,.2715]$. This proves $\sigma<.0001$.

\subsection{Small excess}\label{local:small}
It remains to show that $\sigma<.0001$ forces $\sigma=0$ and $D=0$.
By Section~\ref{local:excess}, for distinct $i,j\in P$ we have
$t_{ij}\le1/2+(\delta_i+\delta_j)/4$ and $E\le 9\sigma/4$, and
the cap is now below $20001/40000$. Proposition~\ref{pair:statement}
therefore gives an orthogonal alignment and a labeling of the 24 directions
by all normalized roots $v_i=(\pm e_j\pm e_k)/\sqrt2$, $j<k$, with
\[
 y=\sum_{i\in P}|u_i-v_i|^2\le100\sigma^2 .
\]
In particular $|u_i-v_i|\le10\sigma$ for every inner site.

We next show that the omitted sites lie so far out that they cannot
balance the mass lost by the inner ones unless $\sigma=0$.
Every unit vector $x$ satisfies $x\cdot v_i\ge1/\sqrt2$ for some $i$.
Indeed, in the coordinates of Section~\ref{window:propagation}, the
$v_i$ are the eight signed unit axes and the sixteen vectors with
coordinates $\pm1/2$. If some $|x_j|\ge1/\sqrt2$, a signed axis
suffices. Otherwise
\[
 1=\sum_j x_j^2\le \frac1{\sqrt2}\sum_j|x_j|,
\]
so we may take the vector with coordinates $\pm1/2$ whose signs
agree with those of $x$ on its nonzero entries. In either case,
$x\cdot u_i\ge x\cdot v_i-10\sigma$, and therefore
$L\le4x\cdot u_i+40\sigma$.
We take $x=u_e$ for an omitted site $e$. By separation and
\eqref{local:pair},
\[
 4u_e\cdot u_i\le4s(d_e,d_i)\le d_e+d_i-2\le d_e+\sigma .
\]
Hence $gb_e=L-d_e\le41\sigma$, and $b_e\le52\sigma$ since $g>.8$. The omitted
mass is therefore $D\le54(52\sigma)^3$. The inner loss
satisfies $\delta_i=g(1-b_i)\le1-b_i^3$, since $g<1\le1+b_i+b_i^2$, and
thus $\sigma\le D$. Both bounds together give
$\sigma\le54\cdot52^3\sigma^3$, and $54\cdot52^3\sigma^2<1$ because
$\sigma<10^{-4}$. Thus $\sigma=0$, so $D=0$ and $y=0$. There are no
omitted positive weights, every inner radius equals two and $u_i=v_i$
for all $i$.

Finally, reversing the initial normalization proves the forward implication
in \eqref{eq:count} and rules out $B_\Lambda(p)>24$. Indeed, every
normalized inward fraction equals $zb_i=1$ with $z,b_i\le1$, which forces
$z=1$. The reverse implication follows from $w(2)=1$. This completes the
proof of Proposition~\ref{prop:local}.\hfill$\square$
\space
\section{Strict sectors partition the open neighborhood}\label{sec:partition}

Fix a finite packing $X$ and call its points sites. We partition the
open neighborhood $\bigcup_{p\in X}\{x:|x-p|<a\}$ into sectors, one
for each of the labels defined below. Strictly positive site
coefficients will ensure that the label of a point is unique even
when several sites are equally near.

As labels we take the nonempty sets $S\subseteq X$ admitting an equidistant
point at distance strictly below $a$ from every site of $S$. Orthogonal
projection onto $\operatorname{aff}S$ gives the unique equidistant point
there, the circumcenter $c_S$, of radius $r_S<a$. It is unique because two
such points would differ by a vector in the span of the site differences
and orthogonal to that span. Every nonempty subset of a label is a
label, since we can use the same equidistant point.

For a label $S$ let $T_S$ consist of the points $z$ with $|z-s|=a$ for all
$s\in S$, and let $Y_S$ be the subset with $|z-p|\ge a$ for all $p\in X$.
For $Y\subseteq T_S$ we define the mixed set
\[
 \begin{aligned}
 M(S,Y)=\Big\{&\sum_{s\in S}\lambda_s s+t z:
     \ \lambda_s>0,\quad t\ge0,\quad \sum_s\lambda_s+t=1,\\
 &\hspace{32mm} t>0\ \Longrightarrow\ z\in Y\Big\}.
 \end{aligned}
\]
The full cell is $K_S=M(S,T_S)$ and the sector is $C_S=M(S,Y_S)$.
Thus $C_S\subseteq K_S$, and the full cell depends on $S$ alone, whereas
the sector also depends on the other sites of $X$ through $Y_S$. When $t=0$ the
relative interior of $\operatorname{conv}S$ is included even for $Y=\varnothing$.

\begin{proposition}[Partition into sectors]\label{prop:partition}
Let $X$ be a finite packing.
\begin{enumerate}[label=(\alph*)]
\item The sites of a label $S$ are affinely independent, so
$\#S\le5$. The circumcenter $c_S$ is a convex combination of the
sites of $S$ with all coefficients positive. Every site of $X$
outside $S$ is at distance greater than $r_S$ from $c_S$.
\item Every point of the open neighborhood lies in exactly one
sector, and the sectors contain no other point. If one representation
$\sum_s\lambda_s s+tz$ of a point in its sector has $t>0$, then every
representation of that point in the sector has positive endpoint
coefficient and the same endpoint $z$.
\item The label of the sector containing a point $x$ of the
open neighborhood includes every site nearest to $x$.
\end{enumerate}
\end{proposition}

By (a) the convex hull of a label $S$ is a simplex, which we call the
labeled simplex. First, Section~\ref{partition:centering} proves (a). Next,
Section~\ref{partition:coverage} shows that every point of the open
neighborhood lies in a sector whose label includes all its nearest
sites. Finally, Section~\ref{partition:unique} proves the rest of (b),
and then (c) follows from the uniqueness in (b).

\subsection{Strict centering}\label{partition:centering}
To prove (a), we translate the circumcenter to the origin and examine
the signs of the inner products. Write $c=c_S$ and $r=r_S$. For $p\ne q$ in $S$,
\[
 (p-c)\cdot(q-c)=r^2-|p-q|^2/2<0.
\]
A linear dependence among the translated vectors with both signs would give
two positive combinations on disjoint supports representing the same vector.
Their inner product would be negative, contradicting the sign of its squared
norm. Furthermore, a nonzero dependence with one sign cannot omit a site, as
we see by taking the product with the omitted vector. Since
$c\in\operatorname{aff}S$, any affine coefficients of $c$ give a nonzero
dependence among the translated vectors, and thus they are positive. An
affine dependence is impossible, since its coefficients would sum to zero.
In particular $\#S\le5$.

If $q\in X\setminus S$ satisfied $|q-c|\le r$, then for every $p\in S$
we would have
\[
 2(q-c)\cdot(p-c)=|q-c|^2+r^2-|p-q|^2\le2r^2-4<0.
\]
This contradicts the positive combination of the $p-c$ that gives
zero. The argument includes singletons.

Write $V=\operatorname{aff}S-c$. Then $T_S$ is the sphere of radius
$\sqrt{2-r^2}$ in $c+V^\perp$, empty when $\#S=5$. Both $T_S$ and $Y_S$
are compact. For Section~\ref{sec:account} we also need that $M(S,Y)$
is bounded and Borel for closed $Y$. We write it as a countable union
of compact images by bounding each positive coefficient below by $1/n$
and treating $t=0$ separately with $z=0$.

\subsection{Coverage}\label{partition:coverage}
We now show that every point of the open neighborhood lies in a sector
whose label includes all its nearest sites. The idea is to move the point
away from the circumcenter of its nearest sites, adding sites as they become
equally near.

Let $x$ be a point at distance below $a$ from $X$, and let $J_0$ be
the set of its nearest sites. It is a label, with $x$ as an
equidistant point. Put $y_0=x$. Suppose that $y_i$ has nearest sites
$J_i$, at common distance below $a$. If $y_i=c_{J_i}$, we stop. Otherwise
we move from $y_i$ along the ray from $c_{J_i}$ through $y_i$. This ray
is orthogonal to $\operatorname{aff}J_i$, so the distances to the
sites of $J_i$ stay equal and strictly increase. The difference of
the squared distances to any two sites is affine along the ray.

Suppose that some other site becomes equally near at a common
distance below $a$. Then let $y_{i+1}$ be the first such point and
$J_{i+1}$ its set of nearest sites, which strictly contains $J_i$.
Since a label has at most five sites, this happens at most four times.
Otherwise the common distance reaches $a$ at a point $z$, possibly
with new ties at that level. No site is nearer to $z$ than $a$, so
$z\in Y_{J_i}$. We use $z$ as the endpoint and stop without adding
these ties.

Let $k$ be the last index with common distance below $a$.
Either $y_k=c_{J_k}$, which has positive
coefficients on $J_k$, or $y_k=(1-\tau)c_{J_k}+\tau z$ with
$0<\tau<1$. In both cases $y_k\in C_{J_k}$. For $i<k$ we have
$y_i=(1-\tau_i)c_{J_i}+\tau_iy_{i+1}$ with $0<\tau_i<1$, and
$J_i\subseteq J_k$. Therefore, if $y_{i+1}\in C_{J_k}$, then
$y_i\in C_{J_k}$, with the same endpoint when there is one. Hence
$x\in C_{J_k}$, and $J_k$ contains all sites nearest to $x$.

\subsection{Uniqueness and containment}\label{partition:unique}
It remains to prove disjointness, uniqueness of the endpoint in (b)
when $t>0$, and containment in the open neighborhood. The idea is that
every representation of a point maximizes the same quantity over the
empty open balls of radius at most $a$.

For $x=\sum_s\lambda_s s+t z$ in $C_S$, choose $(z,R)=(c_S,r_S)$ if $t=0$ and $R=a$
otherwise. The open ball centered at $z$ of radius $R$ contains no site.
Every $s\in S$ satisfies $|z-s|=R$, including when $S$ is a singleton and
$R=0$. For another empty open ball of center $y$ and radius $0\le b\le a$,
expansion gives
\[
 \begin{aligned}
 &(R^2-|z-x|^2)-(b^2-|y-x|^2)\\
 &\qquad=\sum_{s\in S}\lambda_s\big(|y-s|^2-b^2\big)
    +t(2-b^2)+t|z-y|^2\ge0 .
 \end{aligned}
\]
Thus any two representations attain the same maximum, with equality in all
summands in both comparisons. If $t>0$, the last two summands force
$b=a$ and $y=z$ for the second representation. Its endpoint
coefficient must also be positive, since the radius for a zero
coefficient is strictly less than $a$.
When both coefficients vanish, the sites at distance $R$ from $z$ are
exactly those of $S$ by strict centering. Equality in each comparison thus
gives inclusion of one label in the other, so the labels coincide.

In the positive case the translated vectors $s-z$ on the union of the
two labels have pairwise nonpositive products. We extend both families
of coefficients by zero and subtract the two representations of $x-z$.
Only on $S$ can a first coefficient exceed the second, so the positive
part of the difference is supported on $S$. Likewise the negative part
is supported on the second label. The two parts give equal vectors with
nonpositive inner product, so both vectors vanish. Yet no nonempty
positive combination within either label can vanish. Indeed, for $s\in S$,
\[
 2(s-z)\cdot(c_S-z)=2+|c_S-z|^2-r_S^2>0.
\]
Thus the site coefficients agree and their positive supports give the
same label, even at a multiple tie. Finally, if $x$ lay outside the open
neighborhood, the competing ball $(x,a)$ would force $R=a$ and $z=x$,
which is impossible by the same positive combination test.

The sectors therefore partition the open neighborhood exactly.
This proves Proposition~\ref{prop:partition}. Passing to closed
balls changes only a subset of finitely many null spheres. At the configuration
$\{\pm a e_i:1\le i\le4\}$ the origin is an eight-way tie at distance $a$. It belongs
to no sector, and no choice of five of the eight tied sites is required.
\section{Angle fractions and the finite volume bound}\label{sec:account}
In this section we give every full cell and every sector a score, and we
derive the first inequality in \eqref{eq:union} from the signs of the
full-cell scores, which Section~\ref{sec:signs} establishes. The sectors are
disjoint, so their scores can be summed, whereas the sign of a full-cell
score is a question about at most five sites.

Let $S$ be a label and let $K$ be $K_S$ or $C_S$.
For a site or an edge midpoint $p$ in the labeled simplex, define the
direction cone and its angle fraction by
\[
 D(K,p)=\{u:\exists\,s>0,\ p+s u\in K\},\qquad
 A(K,p)=v^{-1}\left|D(K,p)\cap B_1(0)\right|.
\]
For each edge $e=\{p,q\}$ set $m_e=(p+q)/2$ and $\ell_e=|p-q|$. The score is
\begin{equation*}\tag{4}\label{eq:score}
 \gamma_S(K)=|K|-12\sum_{p\in S} A(K,p)
             +\frac13\sum_{\substack{e\subseteq S\\\#e=2}}w(\ell_e)A(K,m_e).
\end{equation*}
We write $\gamma(K_S)=\gamma_S(K_S)$, and similarly for $C_S$.
Each edge of a label has $\ell_e\le2r_S<L$ and hence positive
weight. In sums over all pairs of sites of $X$ we can omit the
pairs at distance at least $L$, since their weight is zero.

\begin{proposition}[Volume bound from the cell scores]\label{prop:account}
Let $X$ be a finite packing.
\begin{enumerate}[label=(\alph*)]
\item For every label $S$ there is a number $\theta_S\ge0$
with $\gamma(C_S)=\theta_S\gamma(K_S)$.
\item If $\gamma(K_S)\ge0$ for every label $S$, then
\[
 \left|\bigcup_{p\in X} B_a(p)\right|
 \ge 12\,\#X-\frac13\sum_{\substack{e\subseteq X\\\#e=2}} w(\ell_e)
 =8\,\#X+\frac16\sum_{p\in X}(24-B_X(p)).
\]
\end{enumerate}
\end{proposition}

We prove (a) in Section~\ref{account:multiplier} and (b) in
Section~\ref{account:summation}. We first express the angle fractions
by small balls.

Let $p\in\operatorname{conv}S$ and $0<\tau\le1$. If
$x=\sum_s\lambda_ss+tz$ lies in a mixed set, then so does
$p+\tau(x-p)$, because its site coefficients are $\tau\lambda_s$ plus
nonnegative numbers, and its endpoint coefficient is $\tau t$ with the
same $z$. Consequently the sets $\epsilon^{-1}(K-p)\cap B_1(0)$
increase as $\epsilon$ decreases to zero. Already the sequence
$\epsilon=1/n$ exhausts $D(K,p)\cap B_1(0)$, so this set is
measurable. By scaling and continuity from below,
\[
 A(K,p)=\lim_{\epsilon\downarrow0}
   \frac{|K\cap B_\epsilon(p)|}{|B_\epsilon(p)|}.
\]
This also holds when $p\notin K$.

Now let $p=m_e$ for an edge $e=\{q,q'\}$. We claim that adding any multiple of the
edge vector $q'-q$ preserves $D(K,m_e)$. Indeed, suppose that
$m_e+su\in K$. Then $m_e+s'u\in K$ for $0<s'\le s$, and its
coefficients at $q$ and $q'$ tend to $1/2$ as $s'\downarrow0$. Adding
$s'\alpha(q'-q)$ changes only these two coefficients, by $-s'\alpha$
and $s'\alpha$. Therefore, for small $s'$ the point
$m_e+s'(u+\alpha(q'-q))$ still lies in $K$. It follows that the direction cone is
a product of the edge line with a transverse cone in the
orthogonal three-space. This cone fills the same fraction of each
positive-radius slice perpendicular to the edge, so $A(K,m_e)$ is
the usual transverse fraction. This identifies \eqref{eq:score} with
the angle convention in the full-cell formulas. The finite account
itself only uses small balls.

\subsection{A common multiplier}\label{account:multiplier}
To prove (a), we show that passing from the full cell to the sector
multiplies the volume and all the angle fractions by the same factor. When
$T_S=\varnothing$ we take $\theta_S=1$, since $C_S=K_S$. Otherwise the set
with $t=0$ lies in a proper affine subspace and is null. On the positive
part of $K_S$ each point has a unique endpoint, by
Proposition~\ref{prop:partition}(b) applied to the packing $S$, for which
$C_S=K_S$. This endpoint map is measurable, because the inverse image of any
closed subset of $T_S$ in the positive part is the countable compact-image
union for the corresponding positive coefficients.

Let $W$ be any measurable set preserved by all isometries fixing every
site in $S$. We push volume on $K_S\cap W$ to $T_S$ by the endpoint,
ignoring the null simplex. Each such isometry carries a representation
to one with the same coefficients, so by uniqueness it commutes with
the endpoint map. The perpendicular bisector of any two distinct
endpoints contains $S$, and reflection in it exchanges them while
preserving volume and $W$. Thus the induced measure gives the same
mass to all open balls of a fixed radius centered in $T_S$.

To see directly that any two of these measures $\mu,\nu$ are proportional on
closed sets, denote their open ball masses at radius $\epsilon>0$ by $m,n$.
Fubini applied to $|z-z'|<\epsilon$ gives $n\mu(T_S)=m\nu(T_S)$. Restricting
$z$ to a closed subset $F\subseteq T_S$ gives $n\mu(F)\le m\nu(F_\epsilon)$,
where $F_\epsilon$ is the open $\epsilon$-neighborhood of $F$.
For nonzero measures both ball masses are positive, since finitely
many such balls cover $T_S$. Hence
\[
 \frac{\mu(F)}{\mu(T_S)}
 \le \frac{\nu(F_\epsilon)}{\nu(T_S)}.
\]
By finiteness, $\nu(F_\epsilon)$ decreases to $\nu(F)$ as
$\epsilon\downarrow0$. Exchanging the measures gives equality of
the normalized masses of $F$. The cross-multiplied identity holds
also when either measure vanishes. We now take $F=Y_S$ and compare
the measures for $W$ and for the whole space. This gives
\[
 |C_S\cap W|=\theta_S|K_S\cap W|,\qquad \theta_S=|C_S|/|K_S|\ge0,
\]
where we set $\theta_S=0$ if $|K_S|=0$, since then $C_S\subseteq K_S$
gives zero on both sides.

Every isometry fixing the sites of $S$ fixes their convex hull
pointwise. Thus the small balls about the vertices and edge
midpoints are invariant tests. Passing to the limit gives the same
multiplier on all fractions, and hence $\gamma(C_S)=\theta_S\gamma(K_S)$.
This proves (a).

\subsection{Summation}\label{account:summation}
To prove (b), we sum the scores of the sectors and compare the total with
the volume of the union. Assume that $\gamma(K_S)\ge0$ for every label $S$.
The sector scores are then nonnegative by (a). Call $C_S$ incident to a site
$p$ if $p\in S$, and to a midpoint $m_e$ if $e\subseteq S$. Every point of
the open unit ball about $p\in X$ has $p$ as its unique nearest site.
Therefore, by Proposition~\ref{prop:partition}, the sectors incident to $p$
cover that ball and are disjoint, and so their fractions sum to one. At an
edge midpoint the incident sectors are disjoint, so the fractions sum to at
most one. Both statements follow by passing finite sums to the small-ball
limits.

We now sum \eqref{eq:score} over the sectors. By Proposition~\ref{prop:partition}
the volumes of the sectors add up to the volume of the open
neighborhood, which is also the volume of the union of the closed
balls. Since $w\ge0$, the edge credits add up to at most
$\frac13\sum_e w(\ell_e)$. This gives the inequality in (b). Each
unordered positive edge occurs twice in the sum of the star counts
$B_X(p)$, which gives the identity. Both also hold for the empty packing.

We now deduce \eqref{eq:union}. Let $S$ be a label. By
Proposition~\ref{prop:partition} its sites are affinely independent and
$\#S\le5$. They are at pairwise distance at least two since $X$ is a
packing, and $r_S<a$ by the definition of a label. Thus
Proposition~\ref{prop:cell} below gives $\gamma(K_S)\ge0$, which is the
hypothesis of (b). Now let $X$ be a finite subset of a packing $\Lambda$.
Only the finitely many centers within distance $L$ of $p$ can
contribute to $B_\Lambda(p)$. Since $w\ge0$, for every $p\in X$ we have
\[
 24-B_X(p)\ \ge\ 24-B_\Lambda(p)\ \ge\ 0,
\]
where the last inequality is \eqref{eq:count}. Substitution in (b)
gives both inequalities in \eqref{eq:union}.
\section{The full-cell inequalities}\label{sec:signs}

This section proves that every full-cell score is nonnegative, which is
the hypothesis of Proposition~\ref{prop:account}(b).

\begin{proposition}[Nonnegative full-cell scores]\label{prop:cell}
Let $S$ consist of $k$ affinely independent sites, $1\le k\le5$,
with all pairwise distances at least two and circumradius strictly
less than $\sqrt2$. Then $\gamma(K_S)\ge0$.
\end{proposition}

We call a set $S$ satisfying these hypotheses a legal configuration. The
full cell depends only on the sites in $S$. A legal configuration is a
label of the packing $S$, so Proposition~\ref{prop:partition}(a) applies
to it. In particular its circumcenter is a convex combination of its
sites with positive coefficients, which we call the barycentric weights.
Every nonempty subset of a legal configuration is again legal. Projecting
the original circumcenter onto the affine span of the subset gives its
circumcenter and cannot increase the radius.

For $k\le3$, Section~\ref{signs:low} gives explicit lower bounds for the
score, and Sections~\ref{cells:sections} and~\ref{cells:lower} prove
them positive. For four and five sites we first divide the cell into
pyramids with tetrahedral bases. Each pyramid in turn splits into
twelve simplices, one for each choice of a triangular face of the base
and an edge of that face. We call such a chain of faces a \emph{flag}.

Sections~\ref{signs:high} and~\ref{signs:flags} show that the score of
a pyramid divided by its volume is a weighted average of a function
$\varphi$ of four squared distances. Each weight is the product of
two barycentric coordinates, one from each cut. Our lower bound for
$\varphi$ includes correction terms of either sign.
Section~\ref{signs:averages} shows how to discard them after averaging
with these weights. The corrections let us use a single comparison
with a regular tetrahedron for both sizes of cell.
We state the comparison and deduce the result
in Section~\ref{signs:proof}. Section~\ref{app:cells} proves the
comparison using polynomial inequalities in at most three variables.

\subsection{One to three sites}\label{signs:low}
One site gives the open ball of radius $a$ with score $2\pi^2-12>0$.
For two sites we put $h=a\cos t$, $0<t\le\pi/4$, where $h$ is half the
edge length. The cell contains the open double cone whose apices are the
two sites and whose middle section is a three-ball of radius
$\sqrt{2-h^2}$. The cone apertures bound the vertex charges from above,
and the midpoint has full angle. This gives the lower bound
\[
 \frac{8\pi}{3}\cos t\sin^3t-\frac{24}{\pi}(t-\sin t\cos t)+\frac13w(2a\cos t).
\]

For three sites the circumcenter divides the triangle into three smaller
triangles. For each outer edge, we form an open wedge by joining the
interior of that edge to the open disk of radius $\sqrt{2-r^2}$
centered at the circumcenter in the normal plane. Here $r$ is the
circumradius of the original triangle. We write $h=a\cos t$ for half
the edge length, $r=a\cos\beta$, $u=\sin\beta/\sin t$ and $b=\sqrt{1-u^2}$.
Strict centering gives $h<r$, and hence $0<\beta<t\le\pi/4$. Summing the
following expression over the three edges gives a lower bound for the score:
\[
 \frac{2\pi}3 u^2 b\sin^3t\cos t
 -\frac{12}{\pi}\big(\arctan(b\tan t)-bt\big)
 +\frac{w(2a\cos t)u^2}{6(1+b)}.
\]
Indeed, the open wedges are disjoint. At each vertex the closed vertex cones
of the incident wedges cover all charged directions. The open sections of
each midpoint cone give a lower bound for its positive credit.
Sections~\ref{cells:sections} and~\ref{cells:lower} give the
integrations and prove strict positivity throughout the two domains.

\subsection{Cells as unions of simplices}\label{signs:high}
Let $S$ be a legal configuration of four or five sites. Up to a null
set we can write $K_S$ as a disjoint union of open simplices. At five sites
$T_S$ is empty, so $K_S=M(S,\varnothing)$ is the open $4$-simplex with
vertex set $S$. At four sites $T_S$ consists of two points $Z,Z'$,
which lie on the line through $c_S$ orthogonal to $\operatorname{aff}S$
(Section~\ref{partition:centering}). By the definition of the mixed set,
$K_S$ is then the union of the open simplices with vertex sets
$S\cup\{Z\}$ and $S\cup\{Z'\}$ and the relative interior of
$\operatorname{conv}S$. The reflection in $\operatorname{aff}S$
exchanges the two simplices and fixes every site and every edge
midpoint, while the relative interior of $\operatorname{conv}S$ is null
in every ball.

We extend the score \eqref{eq:score} to an open simplex $K$ and a set
$S$ of its vertices by the same formula,
\[
 \gamma_S(K)=|K|-12\sum_{p\in S} A(K,p)
             +\frac13\sum_{\substack{e\subseteq S\\\#e=2}}w(\ell_e)A(K,m_e).
\]
We call $S$ the charged set. The other vertices of $K$ carry no charge.
For $y$ in the closure of $K$, contracting $K$ toward $y$ by any factor
in $(0,1]$ maps $K$ into itself. The argument of Section~\ref{sec:account} shows
that $A(K,y)$ is the limit of $|K\cap B_\epsilon(y)|/|B_\epsilon(y)|$
as $\epsilon\downarrow0$. By the preceding paragraph,
\begin{equation}\label{signs:double}
 \gamma(K_S)=2\gamma_S(\Delta)\quad(\#S=4),\qquad
 \gamma(K_S)=\gamma_S(K_S)\quad(\#S=5),
\end{equation}
where $\Delta$ denotes the open simplex with vertex set $S\cup\{Z\}$.

The following lemma cuts an open simplex at the circumcenter of its
charged vertices. We use it once for a five-site cell and twice for
every pyramid.

\begin{lemma}[Splitting at a center]\label{signs:split}
Let $\Delta$ be a nondegenerate open $4$-simplex with vertex set $V$.
Suppose that $S\subseteq V$ is a legal configuration with $\#S\ge3$.
Let $\beta_p$ be the barycentric coordinates of its circumcenter $c$
with respect to $S$. For $p\in S$ let $\Delta_p$ be the
open simplex with vertex set $(V\setminus\{p\})\cup\{c\}$. Then the
following hold.
\begin{enumerate}[label=(\alph*)]
\item The sets $\Delta_p$ are pairwise disjoint subsets of $\Delta$ that
cover $\Delta$ up to a null set, and $|\Delta_p|=\beta_p|\Delta|$.
\item The scores satisfy
$\gamma_S(\Delta)=\sum_{p\in S}\gamma_{S\setminus\{p\}}(\Delta_p)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $(y_v)_{v\in V}$ denote barycentric coordinates with respect to $V$,
so that $\Delta$ is the set where all of them are positive. The weights
$\beta_p$ for $p\in S$ are positive and sum to one. We put
$\beta_v=0$ for $v\in V\setminus S$, so that $c$ has coordinates
$\beta$. For $p\in S$ the affine map $g_p(x)=x+y_p(x)(c-p)$ fixes the
vertices other than $p$ and sends $p$ to $c$. Let $d_p$ be the linear
part of $y_p$. The linear part of $g_p$ is the identity plus the
rank-one map $u\mapsto d_p(u)(c-p)$, so its determinant is
$1+d_p(c-p)=1+y_p(c)-y_p(p)=\beta_p>0$. Thus $g_p$ maps $\Delta$
bijectively onto $\Delta_p$, and $|\Delta_p|=\beta_p|\Delta|$.
The barycentric coordinates of $g_p(x)$ are $\beta_p y_p(x)$
at $p$ and $y_v(x)+\beta_v y_p(x)$ at $v\ne p$. Hence
$\Delta_p\subseteq\Delta$, and every point of $\Delta_p$ satisfies
\begin{equation}\label{signs:minimal}
 y_p/\beta_p<y_v/\beta_v\qquad\text{for all } v\in S\setminus\{p\}.
\end{equation}
Consequently the sets $\Delta_p$ are pairwise disjoint. Their
volumes add up to $|\Delta|$. Since the pieces are disjoint subsets of
$\Delta$, they cover $\Delta$ up to a null set, which proves (a). In
particular $|\Delta\cap W|=\sum_p|\Delta_p\cap W|$ for every measurable
set $W$.

For (b) let $y$ be a vertex $v\in S$ or the midpoint $m_e$ of an edge
$e\subseteq S$. Taking small balls about $y$ for $W$, we see that
$A(\Delta,y)$ is the sum over $p\in S$ of the limits of
$|\Delta_p\cap B_\epsilon(y)|/|B_\epsilon(y)|$. Suppose first that
$p=v$, or that $p\in e$, respectively. Choose $v'\in S$ outside
$\{v\}$, or outside $e$, which is possible since $\#S\ge3$. At $y$ the
coordinate at $p$ is at least $1/2$ and the coordinate at $v'$
vanishes. Thus the strict inequality $y_p\beta_{v'}>y_{v'}\beta_p$
holds on a neighborhood of $y$, which misses $\Delta_p$ by
\eqref{signs:minimal}, and the limit for $p$ vanishes. In all other
cases $y$ is a vertex, or the midpoint of an edge, of the charged set
$S\setminus\{p\}$ of $\Delta_p$, and the limit is $A(\Delta_p,y)$.
Summing the terms of the score with their weights therefore proves
(b).
\end{proof}

\subsection{Flags}\label{signs:flags}
Let $T$ be a legal configuration
of four sites and let $Z$ be a point at the same squared distance $x_4$
from all sites of $T$, where $x_4>r_T^2$. The open simplex with vertex
set $T\cup\{Z\}$ is nondegenerate, since the only equidistant point in
$\operatorname{aff}T$ is $c_T$. We call it the pyramid with base $T$ and
apex $Z$. By \eqref{signs:double}, a four-site cell gives such a
pyramid with $x_4=2$. A five-site cell gives five pyramids with apex
$c_S$ and $x_4=r_S^2$, as we show in Section~\ref{signs:proof}.
In either case we split the pyramid first at the circumcenter of $T$
and then at the circumcenters of its triangular faces. To describe the
resulting simplices, we determine the distances between these centers.

For a legal configuration $F$ we write $\beta^F_p$ for the barycentric
weights of its circumcenter $c_F$. Expanding
$|p-z|^2=|p-c_F|^2+2(p-c_F)\cdot(c_F-z)+|c_F-z|^2$ and using
$\sum_p\beta^F_p(p-c_F)=0$, we obtain for every point $z$
\begin{equation}\label{signs:average}
 \sum_{p\in F}\beta^F_p|p-z|^2=r_F^2+|c_F-z|^2 .
\end{equation}
Suppose next that $z$ is equidistant from the sites of $F$. For
$p,p'\in F$ the equations $|z-p|=|z-p'|$ and $|c_F-p|=|c_F-p'|$ give
$(z-c_F)\cdot(p-p')=0$. Since $c_F\in\operatorname{aff}F$, it follows
that $z-c_F$ is orthogonal to $\operatorname{aff}F$, and
\begin{equation}\label{signs:pyth}
 |z-p|^2=r_F^2+|z-c_F|^2\qquad\text{for } p\in F .
\end{equation}

\begin{lemma}[A face and its facets]\label{signs:faces}
Let $F$ be a legal configuration of $n\ge2$ sites, let $i\in F$ and put
$F'=F\setminus\{i\}$, $x=r_F^2$, $y=r_{F'}^2$ and $h=|c_F-c_{F'}|$.
\begin{enumerate}[label=(\alph*)]
\item We have $x=y+h^2$, and $c_F-c_{F'}$ is orthogonal to
$\operatorname{aff}F'$.
\item We have $2-x\le r_Fh$. Consequently $h>0$, $y<x$ and
$xy\le4x-4$.
\item We have $h\le\beta^F_i(r_F+h)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is \eqref{signs:pyth} for $F'$ at $z=c_F$.

(b) The sites of $F'$ are at distance at least two from $i$, so
\eqref{signs:average} for $F'$ at $z=i$ gives
$4\le y+|c_{F'}-i|^2\le y+(h+r_F)^2=2x+2r_Fh$, where we used (a).
Hence $2-x\le r_F h$, and since $x<2$, we have $h>0$ and $y<x$.
Squaring gives $(2-x)^2\le xh^2=x(x-y)$, which is equivalent to
$xy\le4x-4$.

(c) By \eqref{signs:average} for $F$ at $z=c_{F'}$, and since the sites
of $F'$ are at squared distance $y$ from $c_{F'}$, we have
$\beta^F_i(|i-c_{F'}|^2-y)=x+h^2-y=2h^2$. The left side is at most
$\beta^F_i((r_F+h)^2-y)=2\beta^F_ih(r_F+h)$. Dividing by $2h>0$ proves
(c).
\end{proof}

The function giving the score per unit volume has two integrals, one
for the two vertex charges together and one for the edge credit. For
$0<x\le2$ we put
\[
 \omega(x)=\big(2+\sqrt2-(1+\sqrt2)\sqrt x\big)^3 ,
\]
so that $\omega(x)=w(2\sqrt x)$. For $1\le x_1<x_2<x_3<x_4$ with
$x_1\le2$ and $u,v\in[0,1]$ put
\[
 k=k(u,v)=x_2-x_1+(x_3-x_2)u^2+(x_4-x_3)u^2v^2 .
\]
Since $k\ge x_2-x_1>0$, the following integrals are finite. We define
\begin{equation}\label{signs:phi}
 \varphi(x_1,x_2,x_3,x_4)=1-\frac{144}{\pi^2}\int_0^1\!\!\int_0^1\!\!\int_0^1
   \frac{uz^2\,dz\,du\,dv}{(x_1+kz^2)^2}
 +\frac{\omega(x_1)}{\pi\sqrt{x_1}}\int_0^1\!\!\int_0^1
   \frac{u\,du\,dv}{k^{3/2}} .
\end{equation}

\begin{lemma}[Flag simplices]\label{signs:flag}
Let $T$, $Z$ and $x_4$ be as above, and let $L\subset F\subset T$ with
$\#L=2$ and $\#F=3$. Put $x_1=r_L^2$, $x_2=r_F^2$ and $x_3=r_T^2$. Let
$p,p'$ be the sites of $L$, and let $P$ be the open simplex with
vertices $p,p',c_F,c_T,Z$.
\begin{enumerate}[label=(\alph*)]
\item We have $1\le x_1<x_2<x_3<x_4$. The vectors $p-c_L$, $c_L-c_F$,
$c_F-c_T$ and $c_T-Z$ are pairwise orthogonal, with squared lengths
$x_1$, $x_2-x_1$, $x_3-x_2$ and $x_4-x_3$, and $p'-c_L=c_L-p$.
\item The score of $P$ with charged vertices $L$ is
$\gamma_L(P)=|P|\,\varphi(x_1,x_2,x_3,x_4)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The midpoint $c_L$ satisfies $x_1=|p-p'|^2/4\ge1$, and
Lemma~\ref{signs:faces}(b) gives $x_1<x_2<x_3$. By
\eqref{signs:pyth}, applied to $L$ at $z=c_F$, to $F$ at $z=c_T$ and to
$T$ at $z=Z$, the vectors $c_F-c_L$, $c_T-c_F$ and $Z-c_T$ are
orthogonal to $\operatorname{aff}L$, $\operatorname{aff}F$ and
$\operatorname{aff}T$, respectively. Since $p-c_L$, $c_L-c_F$ and
$c_F-c_T$ are parallel to $\operatorname{aff}L$, $\operatorname{aff}F$
and $\operatorname{aff}T$, respectively, the four vectors are pairwise
orthogonal. The same applications of \eqref{signs:pyth} give
$x_2=x_1+|c_F-c_L|^2$, $x_3=x_2+|c_T-c_F|^2$ and
$x_4=x_3+|Z-c_T|^2$.
Part (b) is proved in Section~\ref{cells:flag}.
\end{proof}

The twelve flags in $T$ correspond to ordered pairs of distinct sites
$i,j\in T$. Deleting $i$ gives a triangle, and deleting $j$ from that
triangle gives an edge. We weight the first deletion by $\beta_i^T$
and the second by $\beta_j^{T\setminus\{i\}}$. This gives the
average
\begin{equation}\label{signs:nestedsum}
 N_T(x_4)=\sum_{i\in T}\beta^T_i\sum_{j\in T\setminus\{i\}}
   \beta^{T\setminus\{i\}}_j\,
   \varphi\big(r^2_{T\setminus\{i,j\}},\,r^2_{T\setminus\{i\}},\,
   r_T^2,\,x_4\big).
\end{equation}

\begin{proposition}[Pyramid score]\label{signs:pyramid}
The pyramid $\Delta$ with base $T$ and apex $Z$ satisfies
$\gamma_T(\Delta)=|\Delta|\,N_T(x_4)$.
\end{proposition}

\begin{proof}
We apply Lemma~\ref{signs:split} to $\Delta$ with $S=T$ and $c=c_T$.
The piece $\Delta_i$ has vertex set $(T\setminus\{i\})\cup\{c_T,Z\}$,
charged set $F_i=T\setminus\{i\}$ and volume $\beta^T_i|\Delta|>0$. Next
we apply the lemma to $\Delta_i$ with $S=F_i$ and $c=c_{F_i}$. Its
pieces are the simplices $P$ of Lemma~\ref{signs:flag} for the flags
$F_i\setminus\{j\}\subset F_i\subset T$, with charged set
$F_i\setminus\{j\}$ and volume $\beta^T_i\beta^{F_i}_j|\Delta|$.
Lemma~\ref{signs:flag}(b) evaluates their scores, and the proposition
follows from Lemma~\ref{signs:split}(b).
\end{proof}

\subsection{Averages over faces}\label{signs:averages}
Our aim is to bound the average \eqref{signs:nestedsum} from below.
It suffices to bound each summand up to a correction whose weighted
average is nonnegative. We construct this correction by tracking a
sum over edges as we pass from each face to its facets.

For distinct sites $p,q$ of a legal configuration we call
\[
 e_{pq}=|p-q|^2/4-1\ge0
\]
the excess of the pair, and we put $e_{pp}=0$. For a legal
configuration $F$ we write $\sigma(F)=\sum_{\{p,q\}\subseteq F}e_{pq}$
for the total excess, summing over unordered pairs of distinct sites.
We set $\sigma(\varnothing)=0$. For $n\ge1$ and real $x$ we set
\[
 \kappa_n(x)=1-n(2-x)/2 .
\]
For an edge $L$ we have $\sigma(L)=r_L^2-1=\kappa_2(r_L^2)$.

\begin{lemma}[Barycentric weights]\label{signs:weights}
Let $F$ be a legal configuration of $n$ sites and put $x=r_F^2$ and
$\beta=\beta^F$.
\begin{enumerate}[label=(\alph*)]
\item For $p\in F$ we have
$\beta_p=(2-x)/2+\sum_{q\in F}\beta_qe_{qp}$. In particular
$\beta_p\ge(2-x)/2$.
\item We have $\sum_{p\in F}\beta_p\sum_{q\in F}e_{pq}=\kappa_n(x)$.
In particular $\kappa_n(x)\ge0$, that is, $x\ge2-2/n$.
\item We have $\sum_{p\in F}\sigma(F\setminus\{p\})=(n-2)\sigma(F)$ and
$\sum_{p\in F}\beta_p\,\sigma(F\setminus\{p\})=\sigma(F)-\kappa_n(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $q\ne p$ we have $|q-p|^2/4=1+e_{qp}$. Thus \eqref{signs:average}
at $z=p$ gives $x/2=\sum_q\beta_qe_{qp}+1-\beta_p$, which is (a).
Summing (a) over $p$ gives (b). Finally,
$\sigma(F\setminus\{p\})=\sigma(F)-\sum_qe_{pq}$, and summing over $p$,
without and with the weights $\beta_p$, gives (c) by (b).
\end{proof}

We can refine the common lower bound for $\beta_i^F$ by using the
radius of the facet opposite $i$.

\begin{lemma}[A bound using the opposite facet]\label{signs:chord}
Let $F$ be a legal configuration of $n\ge3$ sites, let $i\in F$, and put
$x=r_F^2$ and $y=r^2_{F\setminus\{i\}}$. Then
\[
 2-x\le\beta^F_i\big(n(2-x)+x\,\kappa_{n-1}(y)\big).
\]
\end{lemma}

\begin{proof}
The factor multiplying $\beta^F_i$ is positive by
Lemma~\ref{signs:weights}(b). It equals
$2+\frac{n-1}{2}(xy-4x+4)\le2$ by Lemma~\ref{signs:faces}(b), which
explains the improvement over Lemma~\ref{signs:weights}(a).

Let $h=|c_F-c_{F\setminus\{i\}}|$, which is positive by
Lemma~\ref{signs:faces}(b), and put $\zeta=r_F/h$ and $m=n-1\ge2$. The
same lemma gives $(x-y)\zeta^2=x$, $(2-x)\zeta\le x$ and
$1\le\beta^F_i(1+\zeta)$. Since $2-x>0$, it suffices to prove
\[
 (2-x)\zeta\le m(2-x)+x\,\kappa_m(y),
\]
because adding $2-x$ to both sides and using $1\le\beta^F_i(1+\zeta)$
then gives the lemma. Lemma~\ref{signs:weights}(b) gives
$\kappa_m(y)\ge0$, which proves the inequality if $\zeta\le m$.
Otherwise, using $(x-y)\zeta^2=x$ we have the identity
\[
 \zeta^2\big(m(2-x)+x\,\kappa_m(y)-(2-x)\zeta\big)
 =\big(x-(2-x)\zeta\big)\Big(\zeta^2-\frac m2\big(x+(2-x)\zeta\big)\Big).
\]
The first factor on the right is nonnegative. Since $x<2$ and
$(2-x)\zeta\le x$ we have $x+(2-x)\zeta\le4$, and hence
$\frac m2(x+(2-x)\zeta)\le2m\le m^2\le\zeta^2$. Thus the second factor
is also nonnegative.
\end{proof}

\begin{lemma}[Averaging step]\label{signs:step}
Let $F$ be a legal configuration of $n\ge3$ sites, put $x=r_F^2$ and
$y_i=r^2_{F\setminus\{i\}}$ for $i\in F$, and let
\[
 R_i(F)=\big(2(2-x)+x\,\kappa_{n-1}(y_i)\big)\,\sigma(F\setminus\{i\})
   -(n-2)(2-x)\,\kappa_n(x).
\]
Let $\alpha,\theta,\ell$ and $f_i$ $(i\in F)$ be real numbers with
$\ell\ge0$ and
\[
 \alpha+\theta\big(\sigma(F\setminus\{i\})+\kappa_n(x)\big)+\ell\,R_i(F)
 \le f_i\qquad\text{for all } i\in F.
\]
Then $\alpha+\theta\,\sigma(F)\le\sum_{i\in F}\beta^F_if_i$.
\end{lemma}

\begin{proof}
We multiply the $i$th inequality by $\beta^F_i>0$ and sum. By
Lemma~\ref{signs:weights}(c) the first two terms give
$\alpha+\theta\sigma(F)$, so it suffices to show that
$\sum_i\beta^F_i R_i(F)\ge0$. We multiply the bound in
Lemma~\ref{signs:chord} by
$\sigma(F\setminus\{i\})\ge0$ and sum over $i$. By both parts of
Lemma~\ref{signs:weights}(c), the left side becomes
$(n-2)(2-x)\sigma(F)$ and the right side becomes
\begin{multline*}
 n(2-x)\big(\sigma(F)-\kappa_n(x)\big)
   +\sum_i\beta^F_i\,x\,\kappa_{n-1}(y_i)\,\sigma(F\setminus\{i\})\\
 =(n-2)(2-x)\sigma(F)+\sum_i\beta^F_i R_i(F) .
\end{multline*}
This proves $\sum_i\beta^F_i R_i(F)\ge0$.
\end{proof}

\subsection{The comparison and the proof of
Proposition~\ref{prop:cell}}\label{signs:proof}
We now state the comparison inequality for $\varphi$ and deduce the
cases $k=4$ and $k=5$ of Proposition~\ref{prop:cell}. Let $\mathcal D$
be the set of $(x_1,x_2,x_3,x_4)$ with
\[
 \begin{gathered}
 1\le x_1<x_2<x_3<x_4\le2,\qquad
 x_2\ge\tfrac43,\qquad x_3\ge\tfrac32,\qquad x_4\ge\tfrac85,\\
 x_1x_2\le4x_2-4,\qquad x_2x_3\le4x_3-4,\qquad x_3x_4\le4x_4-4 .
 \end{gathered}
\]
With $\kappa_2(x_1)=x_1-1$, $\kappa_3(x_2)=3x_2/2-2$ and
$\kappa_4(x_3)=2x_3-3$ we define
\begin{align*}
 \tau(x)&=-\frac{(2-x_4)(5x_4-8)}{80}
   +\frac{3x_4-4}{120}\big(\kappa_2(x_1)+\kappa_3(x_2)+\kappa_4(x_3)\big),\\
 \delta_1(x)&=\big(2(2-x_2)+x_2\kappa_2(x_1)\big)\kappa_2(x_1)
   -(2-x_2)\kappa_3(x_2),\\
 \delta_2(x)&=\big(2(2-x_3)+x_3\kappa_3(x_2)\big)
   \big(\kappa_2(x_1)+\kappa_3(x_2)\big)-2(2-x_3)\kappa_4(x_3).
\end{align*}

\begin{theorem}[Flag comparison]\label{signs:comparison}
There are functions $\lambda(x_2,x_3,x_4)\ge0$ and $\mu(x_3,x_4)\ge0$
such that every $x\in\mathcal D$ satisfies
\[
 \varphi(x)\ge\varphi\big(1,\tfrac43,\tfrac32,2\big)+\tau(x)
   +\lambda(x_2,x_3,x_4)\,\delta_1(x)+\mu(x_3,x_4)\,\delta_2(x).
\]
Furthermore, $\varphi(1,\frac43,\frac32,2)=0$.
\end{theorem}

The point $(1,\frac43,\frac32,2)$ corresponds to a regular tetrahedron
of edge length two and an apex at distance $\sqrt2$ from each vertex.
Section~\ref{cells:contact} proves the value there. Section~\ref{cells:comparison}
proves the inequality, with $\lambda$ and $\mu$ the positive parts of
explicit polynomials. The multiplier $\lambda$ does not depend on
$x_1$, and $\mu$ depends on neither $x_1$ nor $x_2$. This allows us to
average first over the edges of a triangle and then over the triangles
of a tetrahedron.

\begin{proposition}[Averaged flags]\label{signs:nested}
Let $T$ be a legal configuration of four sites, and let $x_4$ satisfy
$r_T^2<x_4\le2$ and $r_T^2x_4\le4x_4-4$. Then
\[
 N_T(x_4)\ge\chi_T(x_4)=-\frac{(2-x_4)(5x_4-8)}{80}
   +\frac{3x_4-4}{120}\,\sigma(T).
\]
\end{proposition}

\begin{proof}
First we check that every term of \eqref{signs:nestedsum} has its
arguments in $\mathcal D$. Let $L\subset F\subset T$ be a flag and put
$x=(r_L^2,r_F^2,r_T^2,x_4)$. Lemma~\ref{signs:weights}(b) gives
$x_1\ge1$, $x_2\ge\frac43$ and $x_3\ge\frac32$.
Lemma~\ref{signs:faces}(b) gives $x_1<x_2<x_3$, $x_1x_2\le4x_2-4$ and
$x_2x_3\le4x_3-4$, while the remaining conditions $x_3<x_4\le2$ and
$x_3x_4\le4x_4-4$ hold by hypothesis. Finally, $x_3\ge\frac32$ and
$x_3x_4\le4x_4-4$ give $x_4\ge\frac85$. Thus
Theorem~\ref{signs:comparison} applies to every term.

Write $\eta=-(2-x_4)(5x_4-8)/80$ and $\vartheta=(3x_4-4)/120$, and set
$x_3=r_T^2$ and $\mu=\mu(x_3,x_4)$. Fix $i\in T$, let $F=T\setminus\{i\}$
and $x_2=r_F^2$, and apply Lemma~\ref{signs:step} to $F$ with $n=3$,
\[
 \alpha=\eta+\vartheta\kappa_4(x_3)-2\mu(2-x_3)\kappa_4(x_3),\qquad
 \theta=\vartheta+\mu\big(2(2-x_3)+x_3\kappa_3(x_2)\big),
\]
$\ell=\lambda(x_2,x_3,x_4)$ and
$f_j=\varphi(r^2_{F\setminus\{j\}},x_2,x_3,x_4)$. For the edge
$L=F\setminus\{j\}$ we have $\sigma(L)=\kappa_2(x_1)$ with
$x_1=r_L^2$. Hence $R_j(F)=\delta_1(x)$ in Lemma~\ref{signs:step}, and
$\alpha+\theta(\sigma(L)+\kappa_3(x_2))=\tau(x)+\mu\,\delta_2(x)$.
The hypothesis of Lemma~\ref{signs:step} is therefore the inequality of
Theorem~\ref{signs:comparison}, and the lemma gives
\begin{multline*}
 \eta+\vartheta\big(\sigma(F)+\kappa_4(x_3)\big)
 +\mu\Big(\big(2(2-x_3)+x_3\kappa_3(x_2)\big)\sigma(F)
   -2(2-x_3)\kappa_4(x_3)\Big)\\
 \le\sum_{j\in F}\beta^F_j\,\varphi\big(r^2_{F\setminus\{j\}},x_2,x_3,x_4\big).
\end{multline*}
The expression multiplying $\mu$ is exactly $R_i(T)$. Thus the last
inequality is the hypothesis of Lemma~\ref{signs:step} for $T$ with
$n=4$, $\alpha=\eta$, $\theta=\vartheta$ and $\ell=\mu$. The lemma gives
$\eta+\vartheta\sigma(T)\le N_T(x_4)$, as claimed.
\end{proof}

At $x_4=2$ the constant term of $\chi_T(x_4)$ vanishes. For
$\frac85<x_4<2$ it is negative. If $T$ is a regular tetrahedron of
edge length two, then $\sigma(T)=0$ and the bound itself is negative.
This explains the final average over the five tetrahedra.

\begin{proof}[Proof of Proposition~\ref{prop:cell} for $k=4$ and $k=5$]
Let $S$ be a legal configuration of four sites, and let $Z\in T_S$.
Then $Z$ is at squared distance $2>r_S^2$ from every site, and
$2r_S^2\le4$. By \eqref{signs:double},
Proposition~\ref{signs:pyramid} and Proposition~\ref{signs:nested},
\[
 \gamma(K_S)=2|\Delta|\,N_S(2)\ge2|\Delta|\,\chi_S(2)
   =|\Delta|\,\sigma(S)/30\ge0 .
\]

Now let $S$ be a legal configuration of five sites, and put $x_4=r_S^2$
and $\beta=\beta^S$. We apply Lemma~\ref{signs:split} to the open
simplex $K_S$ with charged set $S$ and $c=c_S$. The piece for $i\in S$
is the pyramid $\Delta_i$ with base $T_i=S\setminus\{i\}$ and apex
$c_S$, which is at squared distance $x_4$ from the sites of $T_i$. By
Lemma~\ref{signs:faces}(b), $r_{T_i}^2<x_4$ and
$r_{T_i}^2x_4\le4x_4-4$, and also $x_4<2$. Using
Lemma~\ref{signs:split}(b), $|\Delta_i|=\beta_i|K_S|$ and
Propositions~\ref{signs:pyramid} and~\ref{signs:nested}, we obtain
\[
 \gamma(K_S)=\sum_{i\in S}\gamma_{T_i}(\Delta_i)
 \ge|K_S|\sum_{i\in S}\beta_i\,\chi_{T_i}(x_4).
\]
It remains to show that this sum is nonnegative. Write
$\Sigma=\sum_i\beta_i\sigma(T_i)$. Lemma~\ref{signs:weights}(c) gives
$\Sigma=\sigma(S)-\kappa_5(x_4)$ and $\sum_i\sigma(T_i)=3\sigma(S)$,
while Lemma~\ref{signs:weights}(a) gives $\beta_i\ge(2-x_4)/2$. Hence
\[
 \Sigma\ge\frac{3(2-x_4)}2\,\sigma(S)
   =\frac{3(2-x_4)}2\big(\Sigma+\kappa_5(x_4)\big).
\]
Since $1-3(2-x_4)/2=(3x_4-4)/2$ and $\kappa_5(x_4)=(5x_4-8)/2$, this
gives $(3x_4-4)\Sigma\ge\frac32(2-x_4)(5x_4-8)$. Consequently
\[
 \sum_{i\in S}\beta_i\,\chi_{T_i}(x_4)
 =\frac{1}{120}\Big((3x_4-4)\Sigma-\tfrac32(2-x_4)(5x_4-8)\Big)\ge0 .
\]
\end{proof}

Together with Section~\ref{signs:low}, this proves
Proposition~\ref{prop:cell}. The summation in
Section~\ref{sec:account} now proves \eqref{eq:union}, which is part
(a) of Theorem~\ref{thm:main}.
\section{Windows and periodic equality}\label{sec:window}
For part (b) of Theorem~\ref{thm:main}, we use the counting argument
of Section~\ref{sec:intro}. For $y\in\mathbb R^4$ and $r>0$ put
$X_r=\Lambda\cap B_r(y)$. This set is finite by separation, and
\eqref{eq:union} gives $8\,\#X_r\le v(r+a)^4$. For $t>0$, every closed
unit ball meeting $B_t(y)$ has its center in $X_{t+1}$, including in
the case of tangency. The covered volume is therefore at most
$v\,\#X_{t+1}$. Dividing by $vt^4$ gives~\eqref{eq:window}, while
taking $r=t$ in the count gives
\[
 \frac{\#X_t}{vt^4}\le\frac18\left(1+\frac{a}{t}\right)^4.
\]
Both right sides are independent of $y$. We may therefore take the
supremum over $y$ at each $t$, followed by the upper limit as
$t\to\infty$. This proves part (b) for every packing, including the
empty packing. The window center may vary arbitrarily with the radius.

For the uniqueness in part (c), we first show that every center of a
periodic packing attaining either bound has cubic count 24. The equality
case of Proposition~\ref{prop:local} then lets us reconstruct the lattice.

\subsection{Deficits recur in a periodic packing}\label{window:deficits}
In a periodic packing, a deficit at one center recurs throughout
its translation orbit. We show that this lowers the density by a
definite amount.

Suppose that $u_1,\dots,u_m$ represent the translation orbits of a
nonempty packing $\Lambda$. If $B_\Lambda(p)=24-\delta$ at a center
$p$ with $\delta>0$, put $C=\sum_i|p-u_i|$. For each $x\in X_r$
choose a representation $x=u_i+z$ with $z$ a period of $\Lambda$.
Then $p+z$ has the same deficit $\delta$ as $p$ and belongs to
$X_{r+C}$ since $|p+z-x|=|p-u_i|\le C$. The map $x\mapsto p+z$
has at most $m$ preimages per image, since the image and $i$
determine $x$. Thus at least $\#X_r/m$ centers in $X_{r+C}$ have
deficit $\delta$, and all other deficits are nonnegative. By
\eqref{eq:union},
\[
 \left(8+\frac{\delta}{6m}\right)\#X_r
 \le 8\,\#X_{r+C}+\frac16\sum_{q\in X_{r+C}}(24-B_\Lambda(q))
 \le v(r+C+a)^4.
\]
Using $r=t+1$ and $r=t$ as above gives upper density at most
$v/(8+\delta/(6m))<\pi^2/16$ and center density at most
$1/(8+\delta/(6m))<1/8$. Hence every center of a periodic packing
attaining either bound has cubic count 24.

\subsection{Propagation}\label{window:propagation}
By the equality case of Proposition~\ref{prop:local}, every center of
a periodic packing attaining either bound has a regular contact
shell. From here on, this local condition and nonemptiness suffice.
The shell at one center determines those at its neighbors, forcing
a whole copy of the lattice, which leaves no room for further centers.

An orthogonal transformation takes $\sqrt2D_4$ onto
\[
 H=2\mathbb Z^4\ \cup\ (d+2\mathbb Z^4),\qquad d=(1,1,1,1).
\]
Indeed, on each of the two coordinate pairs we apply
$(x,y)\mapsto((x+y)/\sqrt2,(x-y)/\sqrt2)$. The sums and differences
of the corresponding pairs of integer coordinates of a point of
$D_4$ all have the same parity. Conversely, applying this involution
to a point of $H$ gives $\sqrt2$ times an integer vector whose
coordinate sum is even. The group $H$ is generated by $d$ and
$a_i=2e_i$. Its 24 vectors of length two are the eight signed axis
steps and the 16 sign vectors.

At each site we define the local lattice as the integer span of its contact
displacements. By congruence with the shell just described, this lattice
is an orthogonal image of $H$, and its length-two vectors are exactly the
contact displacements.

Choose coordinates in which the contact displacements at some site
are the 24 vectors of length two in $H$. We propagate this property
along steps by the generators and their negatives. If a site has
this property and we move one such step $g$, the local lattice at the
new site contains $-g$. It also contains $z-g$ for every old contact
vector $z$ satisfying $|z-g|=2$.
Thus it contains $g$ and all these $z$. For $g=d$ this includes every $a_i$. For
$g=a_i$ it includes $d$ and each $d-a_j$ with $j\ne i$, giving all $a_j$. Negating
the construction covers the opposite steps. Consequently, the new local lattice
contains $H$ in these coordinates. All the length-two vectors in $H$ are then
length-two vectors of the new local lattice, so they occur as
contacts at this new site. These exhaust its 24 contacts, so the
induction continues. Since all points of $H$ are integer combinations
of the generators, the packing contains the entire translate of $H$.

It remains to show that there are no other centers. For a real coordinate,
the distances to the nearest even and odd integers are $s$ and $1-s$ for
some $0\le s\le1$, and their squared sum is at most one. Rounding all four
coordinates separately in each grid gives total squared error at most four
over the two grids, so one grid point is within $\sqrt2<2$. Therefore, no
extra site can occur. This uses no prior connectivity of the packing.

\subsection{Attainment}\label{window:attainment}
Finally, we show that the lattice attains both bounds. Each grid has a
tiling by half-open cubes of volume 16 and circumradius two. In each
tiling the cubes with centers in $B_t(y)$ cover $B_{t-2}(y)$ and lie in $B_{t+2}(y)$
when $t>2$. Adding and dividing by two gives
\[
 v(t-2)^4\le8\,\#(H\cap B_t(y))\le v(t+2)^4.
\]
For $t>3$ the disjoint open unit balls with centers in $B_{t-1}(y)$
lie in the window, and only balls with centers in $B_{t+1}(y)$ can
meet it. Applying the grid estimates at these two radii bounds the
covered fraction between
\[
 \frac{v}{8}\left(1-\frac3t\right)^4
 \quad\text{and}\quad
 \frac{v}{8}\left(1+\frac3t\right)^4 .
\]
Thus the center ratio converges to $1/8$ and the covered fraction
to $v/8=\pi^2/16$, uniformly in $y$. These statements hold for
every isometric image of $H$, whose translations act transitively
on the centers. This proves Theorem~\ref{thm:main}.\hfill$\square$

\paragraph{Deleting centers.}
Deleting $k$ centers from $\sqrt2D_4$ changes the covered fraction
by at most $k/t^4$ and the center ratio by at most $k/(vt^4)$,
uniformly in $y$. Thus both densities are unchanged. If $k>0$, any
period of the remaining set is a difference of two surviving centers
and hence a period of the original lattice. It must therefore preserve
the finite nonempty set of deleted centers. Only the zero translation
can do so. The remaining set is infinite and has infinitely many
translation orbits. In particular, deleting the origin gives a
nonperiodic maximizer.

\paragraph{Open balls of arbitrary radius.}
For pairwise disjoint open balls of radius $\rho>0$, the centers
are at pairwise distance at least $2\rho$. Scaling by $1/\rho$
gives a unit-ball packing. The set of centers is countable by local
finiteness, so replacing the open balls and the open window by
closed ones changes the covered region only on a countable union
of null spheres. Applying \eqref{eq:window} at radius $t/\rho$
bounds the covered fraction in every window of radius $t>0$ by
\[
 \frac{\pi^2}{16}\left(1+\frac{\rho(1+\sqrt2)}{t}\right)^4.
\]
The scaled lattice $\rho\sqrt2D_4$ attains the limiting bound
even with all windows centered at the origin. If the packing has
four linearly independent periods, reduction modulo their integer
span puts a representative of every orbit into a bounded
parallelepiped. There are only finitely many such centers. Within
this periodic class, attaining the bound at the origin already
forces an isometric copy of $\rho\sqrt2D_4$, since the supremum over
window centers can only increase the covered fraction.
\section{Certificates for the cubic count}\label{app:stars}

The argument of Section~\ref{sec:local} uses three certificates
involving quartets of directions. The first bounds the dispersion of
the whole star at mass 24. The second gives a lower bound for the angular excess
of the 24 inner directions by assigning marks to the omitted ones.
The third bounds a harmonic energy of the inner directions from above.
To bound the same energy from below, we use a test polynomial for one
deep direction or a joint estimate for all the omitted directions.
We also give the polynomial for the site budget of
Section~\ref{local:budget} and the kernel used in
Section~\ref{app:pairing}.

\subsection{Harmonic kernels and the number of sites}\label{stars:sites}

We begin with the harmonic kernels used throughout this section and with
the polynomial for the site budget. Write $P_j=U_j/(j+1)$ on $S^3$, where
$U_j$ is the Chebyshev polynomial of the second kind, and write
$\mathcal L_j$ for the Legendre polynomial with $\mathcal L_j(1)=1$ on
$S^2$. Both are Gram kernels by the addition formula
\cite[Section~2]{BV}. In particular, on $S^3$ we can choose
real vector-valued functions $Y_j$ with
$\langle Y_j(x),Y_j(y)\rangle=P_j(x\cdot y)$.

For the site budget we take $f=\sum_{j=0}^{16} A_jP_j$, where
the integers $A_j$ are, in order,
\[
 (80,304,615,921,1115,1122,935,628,315,95,0,0,34,56,48,26,7).
\]

\paragraph{Interval sign test.}
Several one-variable signs in this section use the same test. Let
$p=\sum_{k=0}^n c_kt^k$ have integer coefficients, and let $a<b$ and
$d>0$ be integers. Put $t=(a+by)/(d(1+y))$, which maps $y\in[0,\infty)$
onto $[a/d,b/d)$. If the polynomial
\[
 \sum_{k=0}^n c_k(a+by)^k\big(d(1+y)\big)^{n+1-k}
 =\big(d(1+y)\big)^{n+1}p(t)
\]
has nonnegative coefficients in $y$, then $p\ge0$ on $[a/d,b/d)$, and by
continuity on $[a/d,b/d]$. Up to positive factors, these coefficients are
the Bernstein coefficients of $p$ of degree $n+1$ on $[a/d,b/d]$. The
extra degree comes from the factor $1+y$.

To show that $f\le0$ on $[-1,3/4]$, we expand $-7735f$ in
monomials with the recurrence $U_0=1$, $U_1=2t$ and
$U_{j+1}=2tU_j-U_{j-1}$. The result has integer coefficients and
passes the interval sign test on four consecutive intervals with
endpoints $-256,-178,11,112,192$ divided by 256. Since $P_j(1)=1$,
we have $f(1)=6301$ and $f(1)/A_0=6301/80<79$.

For triples we use the pivot construction of~\cite{BV}. Put
$\xi_c(t)=2(1+t)/(1+c)-1$ and
\[
  V_k(t;c)=(\mathcal L_j(\xi_c(t)))_{0\le j\le8-k},
  \qquad 0\le k\le8 .
\]
Let $x,y$ be the cosines of two legs with a pivot, and let $t$ be their
mutual cosine. The transverse kernel at the pivot is
\[
  H_k(t,x,y)=r^k\mathcal L_k((t-xy)/r),
  \qquad r^2=(1-x^2)(1-y^2).
\]
Indeed, the two normalized projections lie on $S^2$, and we multiply the
harmonic feature on each projection by the $k$th power of its
unnormalized length. At length zero we take zero if $k>0$ and one for
$k=0$. The result is the polynomial
\[
 2^{-k}\sum_{b=0}^{\lfloor k/2\rfloor}
 (-1)^b\binom{k}{b}\binom{2k-2b}{k}(t-xy)^{k-2b}r^{2b}.
\]
On a repeated leg this is $(1-x^2)^k$. By a pivot form with leg vectors
$v_k$ and matrices $F_k$ we mean the kernel
$\sum_k H_k(t,x,y)v_k(x)^t F_k v_k(y)$ on the legs. When the $F_k$ are
positive semidefinite, taking tensor products shows that this kernel is
positive. The same argument applies to global forms on the sphere, with
$P_j(t)$ in place of $H_k$.

\subsection{A kernel on unordered pairs}\label{stars:frames}

Next, we construct a kernel on unordered pairs of directions. We use the
four-dimensional pair construction of~\cite[Sections 2 and 3]{DLLK}. The
following realization fixes the normalizations, including those for
coinciding or antipodal directions. We represent a quaternion $x$
by the matrix
\[
 Q(x)=
 \begin{pmatrix}
 x_1+\mathrm i x_2 & x_3+\mathrm i x_4\\
 -x_3+\mathrm i x_4 & x_1-\mathrm i x_2
 \end{pmatrix}.
\]

Fix integers $\ell\ge m\ge0$, and put $s=\ell-m$ and $d=\ell+m$. For a
pair of real columns $V=(v_1,v_2)$, complex indeterminates $b,z$ of
length two and $0\le k\le s$, set
\[
 N=[\overline{Q(v_1)}b,\overline{Q(v_2)}b],
 \qquad
 \Phi_k(V)=\det(N)^m(z^tN_1)^{s-k}(z^tN_2)^k.
\]
Here the bar means entrywise complex conjugation, and $N_1,N_2$ are the
columns of $N$. We declare the monomials
$z_1^{s-j}z_2^j b_1^p b_2^{d-p}$ orthogonal, with squared norms
\begin{equation}\label{stars:norm}
 \frac{2^s}{(s+1)(d+1)\binom{s}{j}\binom{d}{p}} .
\end{equation}
Up to a common positive factor this is the symmetric tensor norm.
For instance, symmetrizing $j$ copies of the second basis vector and
$s-j$ of the first averages $\binom{s}{j}$ orthogonal unit tensors.
Hence unitary changes of $b$ and $z$ preserve the inner product.

We also need to know how rotations act on these features. A proper
rotation acts by $Q(x)\mapsto A Q(x)B$ for two unit quaternion matrices.
To see why, recall that reflection normal to a unit quaternion $u$ acts
by $x\mapsto-u\bar x u$ in quaternion notation, since
$u\bar x+x\bar u=2u\cdot x$. A product of two reflections has the
stated form, and every proper rotation is a product of an even number
of reflections. Under this action the substitutions in $\Phi_k$ are
$z\mapsto\bar A^t z$ and $b\mapsto\bar B b$, with $\det\bar A=1$.
To include improper rotations, let $R$ reverse the last real coordinate
and use the real feature
\[
 \Psi_k(V)=2^{-1/2}(\Phi_k(V),\Phi_k(RV))
\]
with the real part of the coefficient inner product. The simultaneous
inner products are invariant under the full orthogonal group, because
proper rotations preserve each summand and $R$ interchanges them.

\paragraph{Frame polynomials.}
For orthonormal two-frames $V,W$ we take $V$ to the first two coordinate
vectors and write $W=((a,b,e,0),(c,d',f,g'))$, which uses only a
further change in the last two coordinates. Here $a,b,c,d'$ are the
entries of $V^tW$ in column order. To compute
$\langle\Psi_i(V),\Psi_j(W)\rangle$, we expand in the two sets of
indeterminates and contract with~\eqref{stars:norm}. Reflection
averaging deletes odd powers of $g'$. We then reduce successively with
\[
 (g')^2=1-c^2-(d')^2-f^2,\quad ef=-ac-bd',\quad e^2=1-a^2-b^2 .
\]
All terms still containing $e$ or $f$ cancel in the checked range.
Thus each inner product is a polynomial in $a,b,c,d'$, with no
division by a minor. The formal proof derives the entries of the
polynomial table from the features. It uses a recurrence for the
central coefficient of a product of powers of three quadratics.

\paragraph{From frames to pairs.}
We now pass from frames to unordered pairs. For $A=\{x,y\}$, writing
directions for their indices, we take $V_A=(x+y,x-y)$ and
$t_A=x\cdot y$. We use every feature
\[
 t_A^j\Psi_k(V_A),\qquad
 \ell+m\le14,\quad 0\le 2j\le16-\ell-m,\quad
 0\le k\le\ell-m,\quad k+m\ \text{even}.
\]
The feature has degree $\ell-k$ in the first column of $V_A$ and
$m+k$ in the second. Reversing the endpoints negates the second
column, and this preserves the feature because $k+m$ is even. The columns
are orthogonal with squared lengths $2(1+t_A),2(1-t_A)$. We therefore
apply the frame polynomial to the normalized columns and restore the
lengths by homogeneity. We record each monomial in the cross products by
its $2$ by $2$ exponent matrix. Its margins give the degrees used in
the two columns of $V_A$ and in the two columns of $V_B$. Subtracting
each from the corresponding degree of homogeneity gives four even
nonnegative integers, as we check for every term. Hence the remaining factors are
powers of squared lengths. By continuity we have the same polynomial for
a zero column, including at exact antipodes. If $B=\{u,v\}$ and
$(a,b,c,d')=(x\cdot u,x\cdot v,y\cdot u,y\cdot v)$, then
the cross products for $V_A^tV_B$ in column order are
\[
 (a+b+c+d',\ a+b-c-d',\ a-b+c-d',\ a-b-c+d').
\]
The 60 nonempty blocks have 792 ordered frame entries. Transposition
leaves 490 representatives, which have 22562 nonzero coefficients and
common denominator $2029052025$.

In each block we contract the feature inner products against a positive
semidefinite matrix on the indices $(j,k)$, and we sum the blocks to
obtain $K(A,B)$. For any real weights $w_A$ the ordered sum
$\sum_{A,B}w_Aw_B K(A,B)$ is nonnegative, because in each block it
contracts a positive matrix with the Gram matrix of the weighted
feature sums. For unit weights we group the terms by union. This gives
$K_2$ on a pair, $K_3$ on a triple and $K_4$ on a quartet, with
multiplicities $1,6,6$. Specifically, $K_2(A)=K(A,A)$,
\[
 K_3(T)=\sum_{i\in T}C_i(T),\qquad
 C_i(T)=2K(\{i,j\},\{i,k\}),\quad \{j,k\}=T\setminus\{i\},
\]
and $K_4$ counts all three partitions into pairs in both orders.
All subsequent set sums are over distinct unordered sets.

\subsection{The matching kernel}\label{stars:archive}

For the small excess argument of Section~\ref{pair:quartets}, we adapt
the construction of~\cite{DLLK} to a set of 24 directions. We use a
separate family of 60 rational matrices. In each block $(\ell,0)$ we
append a singleton feature to the pair features. At $x$ it is the
feature with $j=k=0$ at the repeated argument $(x,x)$, with columns
$(2x,0)$. In the constant block we can also include the empty set by
adding $1/24$ of its feature to each singleton. Summing over the 24
directions then supplies that feature once.

We sum the resulting kernel over ordered choices of two sets, each a
singleton or a pair. Each matrix passes the positivity test in
Section~\ref{stars:bounds}, so the total is nonnegative. To group the
terms by union size, we divide each singleton diagonal equally among
its 23 incident pairs. Two distinct singletons contribute to $K_2$ in
both orders. A singleton and a pair contribute in both orders to $K_2$
if incident and to $K_3$ otherwise. Two pairs contribute as in
Section~\ref{stars:frames}, so $K_4$ still counts exactly the disjoint
pairs. This redistribution preserves the total for any cosines. When
a cosine exceeds $1/2$, Lemma~\ref{pair:price} supplies a separate
estimate for the quartet terms.

\subsection{How the polynomial bounds are certified}\label{stars:bounds}

The dispersion certificate, the marked inequality and the harmonic
upper bound each use their own pair matrices. In this subsection we
describe the conventions for their finite checks.

\paragraph{Positive matrices.}
For each pair matrix or slack matrix we clear a positive denominator
and write $G$ for the resulting symmetric integer matrix. The certificate
supplies a positive integer $c$ and an integer matrix $Z$. Lean checks
the following inequalities for $R=cG-ZZ^\top$,
\[
 R_{ii}\ge\sum_{j\ne i}|R_{ij}|
 \quad\text{for every }i.
\]
The inequality $2|uv|\le u^2+v^2$ shows that $R$ is positive
semidefinite. Hence so is $cG=R+ZZ^\top$, and therefore $G$.
The four pair kernels use 240 matrices in all. We also apply the
matrix test to the quartet slacks and the additional forms in the
matching argument. In each case the proof checks the matrix entries
against the supplied witnesses.

\paragraph{Slacks.}
Write $T_j$ for the Chebyshev polynomials of the first kind. On an
interval, a slack of order $r$ in the variable $z$ mapped to $[-1,1]$
is a positive quadratic form in $T_0,\ldots,T_r$ plus $1-z^2$ times
one in $T_0,\ldots,T_{r-1}$. For an angular edge with cap $c$, let
$g_c(t)=(1+t)(c-t)$. On a triple with all caps $c$, the multipliers
for the quadratic forms are one, the three elementary symmetric
functions of $g_c$ on the edges, and the determinant
\[
 \mathcal D(t,x,y)=1-t^2-x^2-y^2+2txy .
\]
On a triple with caps $(c,b,b)$ we use the multipliers
\[
 1,\quad g_c(t),\quad g_b(x)+g_b(y),\quad
 g_b(x)g_b(y),\quad \mathcal D(t,x,y).
\]
We use the first list for symmetric terms and the second when one
edge is distinguished, even if the caps coincide. Each multiplier
acts on a sum of positive semidefinite quadratic forms in
polynomials. Their signs follow from the caps and the physical Gram
condition. The proof checks the expanded polynomials, with the
required permutations of the cosines.

On a quartet with edge order $(12,13,14,23,24,34)$ the twelve
multipliers are one, the full Gram determinant, the six elementary
symmetric functions of the edge values $g_c$, and the four elementary
symmetric functions of the principal minors of order three.
All are nonnegative, including on singular Gram matrices. Each of the
three certificates has 23 sums of quadratic forms, each attached to one
of these multipliers. The entries of the vectors in a form are
polynomials in six affine coordinates. We sum over the 24 permutations
of the vertices and divide the weighted sum by $24\cdot 2^{304}$. The
factor $2^{304}$ restores the scale of the integer data. This defines
a nonnegative slack $S_4$. Its sign needs no assumption of linear
independence or orthogonality of the polynomials in the forms.

\paragraph{Face transfer.}
Each certificate uses its own signed polynomial $F(t,x,y)$ of total
degree at most 14 in the three cosines of a triangle, with rational
coefficients. The face term $D_3$ is the mean of $F$ over the six orders
of the three edges, so it does not depend on how the triangle is
labeled. Exactly the same function is used in the triple residual and on each
of the four faces in
\begin{equation}\label{stars:quartet}
 R_4(I)=K_4(I)-\sum_{\substack{T\subset I\\|T|=3}}D_3(T)+S_4(I).
\end{equation}
The total degree is at most 16. There are
$\binom{22}{6}=74613$ possible monomials in six variables at this
degree or below. Lean computes the coefficients over a common
denominator and compares them with a second array for the residual.

\paragraph{Uniform bounds.}
To bound the quartet residual we map each interval $[-1,c]$ to
$[-1,1]$ and convert powers with
\[
 z^m=2^{-m}\sum_{j=0}^m\binom mj T_{|m-2j|}(z).
\]
Every product of these Chebyshev polynomials has absolute value at
most one on the cube. We bound the sum of the absolute values of the
resulting coefficients by $e_4$. Thus $R_4\le e_4$ on the entire
cube, and on a physical quartet $S_4\ge0$ gives
$K_4\le\sum D_3+e_4$.

For the triple and radial checks we use Bernstein coefficients. On $[0,1]$ put
\[
 B_{r,i}(x)=\binom ri x^i(1-x)^{r-i},\qquad
 B_r(x)=(B_{r,i}(x))_{i=0}^r .
\]
These functions are nonnegative with sum one, and $x^j$ has degree
$r$ Bernstein coefficients $\binom ij/\binom rj$ for $j\le r$.
The minimum and maximum of a tensor coefficient array therefore
enclose the polynomial on the entire closed box. We subdivide at the
midpoint by repeated averages of adjacent entries and take the
left and right boundaries of the resulting triangle for the two
children. This also follows by expanding the basis on each half.
For three cosines we use degree 16 in every coordinate.

The following strict exclusions suffice for the triple checks.
For cosines in $[l_i,h_i]$ put
$L_i=\arccos h_i$ and $U_i=\arccos l_i$. Actual spherical distances
satisfy the triangle inequalities and have sum at most $2\pi$. To see
the latter, we go through the antipode of the third point to bound the
distance between the first two. Thus we may discard a box if
$L_i>U_j+U_k$ or if $\sum L_i>2\pi$. In the first test we require
$l_j+l_k>0$ and take $(u,v)=(l_j,l_k)$. In the second we require
$h_j+h_k<0$ and take $(u,v)=(h_j,h_k)$. These signs place the sum
of the two corresponding angles below or above $\pi$, respectively.
In each case the remaining test is
\[
 uv-h_i>0,\qquad (uv-h_i)^2>(1-u^2)(1-v^2).
\]
This is the cosine addition formula, with the sign checked before
squaring. To prove an upper bound $R\le e$ on a triple, we check that
$e-R$ has nonnegative Bernstein coefficients on every surviving
box, splitting further if needed. All operations on coefficients and endpoints
here are rational.

\subsection{Dispersion at mass 24}\label{stars:dispersion}

In this subsection we prove the dispersion bound that
Section~\ref{local:mass} uses. For a separated star let $2\le d_i<L$,
$h_i=(d_i-2)/g$, $w_i=(1-h_i)^3$ and $p_i=1-w_i$. Suppose that
$\sum w_i=24$, and write $w_I=\prod_{i\in I}w_i$. We show that
\[
                     Z=\sum_i w_i p_i<.255 .
\]
All angular caps in this calculation are $c=3/4$. The proof uses three
positive sums, with the following conventions.

\begin{enumerate}
\item We multiply each unordered pair feature by $w_iw_j$. On dividing
the term belonging to each union $I$ by $w_I$, the successive
contributions are $w_iw_j K_2$, $\sum_{i\in I}w_i C_i(I)$ and $K_4$.
Indeed, a repeated index contributes one further factor of its weight.
\item At pivot $i$ we use leg vectors
$(w_j V_k(t_{ij};c),p_j V_k(t_{ij};c))$ and matrices
$w_iF_{0,k}+p_iF_{1,k}$. We call the resulting pivot kernel $H_i(j,l)$
and use half its ordered sum with weights $w_iw_jw_l$, allowing $j=l$
and excluding the pivot from the legs. Dividing by the set weight
leaves $\sum_i H_i(j,l)$ on a triple and
\[
 J_{ij}=\tfrac12\big(w_j H_i(j,j)+w_i H_j(i,i)\big)
\]
on a pair.
\item We use half the ordered sum $\sum_{i,j}w_iw_j G(i,j)$ of
\[
 G(i,j)=\sum_{k=1}^{16}P_k(t_{ij})B_6(h_i)^tG_kB_6(h_j).
\]
The singleton diagonal is $w_i^2G(i,i)/2$ before division.
\end{enumerate}

Let $A_i$ be a signed degree-nine Bernstein polynomial at $h_i$.
We use independent bits $a_i$ with means $p_i$ and put
$\bar M_{ij}=\mathbb E M_{a_i+a_j}(t_{ij})$ for three signed
polynomials of degree at most 16. The arrays for $M_0,M_1,M_2$
give coefficients in $T_0,\ldots,T_{16}$ at $\xi_c(t)$, whereas the pair
slacks use the coordinates of their separate intervals.
The dispersion constant is $L_*$, and the count coefficient is
$\gamma\ge0$. Besides~\eqref{stars:quartet}, the residuals are
\begin{align*}
 R_1(i)&=w_i\big[(24-w_i)A_i-w_iG(i,i)/2-p_i+L_*/24\big]\\
       &\hspace{12mm}-\gamma(78w_i/24-1),\\
 R_2(ij)&=(24-w_i-w_j)\bar M_{ij}/22-w_iw_j K_2(ij)\\
       &\hspace{12mm}-G(i,j)-J_{ij}-A_i-A_j-S_2(ij),\\
 R_3(T)&=22\bigg[\sum_{i\in T}\big(w_i C_i(T)+H_i(j,l)\big)
               +\bigg(24-\sum_{i\in T}w_i\bigg)D_3(T)\bigg]\\
       &\hspace{12mm}+\sum_{\{i,j\}\subset T}\bar M_{ij}+S_3(T).
\end{align*}
In a pivot term, $j,l$ are the other members of $T$. In the
variable $b_i=1-h_i$ the singleton residual has degree at most 18.
After clearing denominators, $R_1+e_1$ passes the interval sign test
of Section~\ref{stars:sites} on 16 subintervals of $[0,1]$.

For pairs we check both $[-1,1/2]$ and $[1/2,3/4]$. Put
\[
 L_+=2828427124746190097603378/10^{24},\qquad
 L_-=L_+-10^{-24}.
\]
Squaring gives $L_-<L<L_+$. Set $\rho_i=2+(L_+-2)h_i$.
The gap polynomial
\[
 \frac{\rho_i^2+\rho_j^2-4+16(L_+-L_-)-2t_{ij}\rho_i\rho_j}{8}
\]
is nonnegative. Indeed, the two squares only increase, the product
increases by at most $6(L_+-L_-)$ and separation gives the original
sign. For $S_2$ we multiply this gap by a tensor Bernstein polynomial
of degree seven in each of $h_i,h_j$. Its coefficients form a
symmetric array of interval slacks in the cosine. We expand
$R_2+e_2$ in the tensor Bernstein basis of degree 16 in each of
$t_{ij},b_i,b_j$ on each angular interval times $[0,1]^2$.
Subdivision in the angular variable alone, to depth at most six,
gives nonnegative coefficients on each resulting box.

On a triple the terms before the slack are separately affine in the
three $p_i$. Thus they equal the expectation of their values at the
eight patterns of the independent bits $a_i$ with means $p_i$. Since
$w_i=1-p_i$, the face factor $24-\sum_{i\in T}w_i$ becomes
$21+\sum a_i$ at a pattern. For each pattern we use a triple slack as
above, with symmetry determined by the equal bits. On edge $ij$, with
opposite bit $a$ and $k=a_i+a_j$, we add the term
\[
 3^{-k}g_{c_k}(t_{ij})W_a(t_{ij},t_{il},t_{jl}),
 \qquad(c_0,c_1,c_2)=(1/2,L_+/4,3/4),
\]
where $l$ is the opposite site. Here $W_a$ is a sum of positive
semidefinite forms in polynomials, independent of the endpoint bits.
The triple slack $S_3$ is the expectation of the resulting expression.

It remains to show that the added term has nonnegative expectation. Fix
the opposite bit. Because of the factor $3^{-k}$, the average
of the added term over the endpoint bits is a positive multiple of
the average of $g_{c_k}(t_{ij})W_a$ with the new means
$p_i/(3w_i+p_i)$ for the endpoint bits. Since
\[
 p_i-h_i(3w_i+p_i)=h_i^2(1-h_i)(3-2h_i)\ge0,
\]
these new means are at least $h_i$. The corner values $c_k$ give an
increasing bilinear interpolant that dominates $s(d_i,d_j)$ by
separate convexity. Thus the added term has nonnegative expectation
for each fixed opposite bit, although its individual values may have
either sign. The four bit counts represent the eight labeled patterns
by permutation. For each representative we check $R_3\le e_3$ by
triple subdivision before taking expectations.

We sum $w_I R_4$, $w_I R_3/22$, $-w_I R_2$ and
$-R_1$ at their respective orders. The completion weight outside a set is
$24-\sum_{i\in I}w_i$. Hence the face, edge and singleton transfers
cancel in turn. The sum equals $Z-L_*+\gamma(78-N)$ plus the three
positive sums and the slacks with nonnegative weights, where $N$
is the number of sites. Since $N\le78$ by Section~\ref{local:budget},
the count term is nonnegative and there are at most 78 singleton
residuals. We have used $R_1\ge-e_1$, $R_2\ge-e_2$,
$R_3\le e_3$ and $R_4\le e_4$. The following table gives upper bounds,
rounded outward.
\[
\begin{array}{@{}cccccc@{}}
 &L_*&10^{15}e_1&10^{10}e_2&10^6e_3&10^7e_4\\ \midrule
 \text{upper bound}&.252156263&2.23&2.646&6.90061&1.29904
\end{array}
\]
Expanding $(\sum w_i)^k$ gives
$\sum_{|I|=k}w_I\le24^k/k!$. Consequently, we obtain
\[
 Z\le L_*+78e_1+288e_2+\frac{2304}{22}e_3+13824e_4
 <.254675<.255 .
\]

\subsection{An angular inequality with marked directions}\label{stars:marked}

We now prove the lower bound for the angular excess used in
Section~\ref{local:marked}. Take a set $P$ of 24 unit directions and
a set $Q$ of at most 54 additional unit directions. Give each $e\in Q$ a
mark $a_e\in[0,1]$, and suppose that $n=\sum_e a_e^2\le1$. Put
$b(a)=(1-a)b_0+ab_1$. We require the three types of off-diagonal cosines
to satisfy
\[
 t_{ij}\le c,\qquad t_{ie}\le b(a_e),\qquad t_{ef}\le3/4
 \qquad(i,j\in P,\ e,f\in Q).
\]
With $\Delta(t)=(t-1/2)_+$ and
$E=\sum_{\{i,j\}\subset P}\Delta(t_{ij})$, we claim that
\begin{equation}\label{stars:markedineq}
 E>L_0+(1-n)v_0 .
\end{equation}
We use the constants
\[
 (c,b_0,b_1,L_0,v_0)=(.514846,.70741,.59407,.13559,-.155143).
\]

We use the pair kernel on $P$. In addition, we take the following positive
forms, each with half the ordered sum including its diagonal.
For a pivot $i\in P$ the matrix $F_k$ acts on the leg vectors
\[
 (V_k(t_{ij};c),0)\quad(j\in P\setminus\{i\}),\qquad
 (0,a_e V_k(t_{ie};b_0))\quad(e\in Q).
\]
For a pivot $e\in Q$ we take only legs $i\in P$, with vectors
$V_k(t_{ie};b_0)$ and matrices
$a_e[(1-a_e)A_k+a_e B_k']$, where $A_k$ and $B_k'$ are positive. We also use global forms of degrees
$1\le j\le16$ with matrices $U_j'$ of size two, labels $(1,0)$ on
$P$ and $(0,a_e)$ on $Q$, and kernel $P_j$. The prime distinguishes
matrices from polynomials.

We group these three half sums into the terms
\begin{equation}\label{stars:allocation}
 \frac1{22}\sum_{T\subset P,\ |T|=3} F_*(T)
 +\sum_{\substack{\{i,j\}\subset P\\e\in Q}}a_e A(a_e)
 +\sum_{\substack{i\in P\\\{e,f\}\subset Q}}a_e a_f B_* .
\end{equation}
The cosine arguments of $A$ are $(t_{ij},t_{ie},t_{je})$ and
those of $B_*$ are $(t_{ef},t_{ie},t_{if})$. The following rules
determine every contribution.
\begin{enumerate}
\item On a pure triple and for each pivot we put in $F_*$ the
off-diagonal kernel on its two legs, multiplied by 22, and half of each
leg diagonal. There are 22 possible other legs for each diagonal.
On each edge of the triple we add the global terms
$(U_j')_{11}(P_j(t)+1/23)$. Each edge is in 22 triples, and
$276/23=12$ supplies half the global diagonal.
\item On $\{i,j,e\}$ we put all three off-diagonal pivot terms in
$a_e A(a_e)$. We include $1/46$ of each mixed leg diagonal, for each
choice of pivot at either end of a mixed edge. Each such diagonal
has 23 occurrences. We include $1/23$ of each global mixed edge and
$1/552$ of the global diagonal at $e$, which occurs on
276 pairs. After extracting $a_e$, the mixed leg diagonals at
$i,j$ and the global diagonal at $e$ retain one factor $a_e$.
The terms at pivot $e$ retain the affine matrix interpolation.
These prescriptions define $A(a)$ as an affine polynomial even
at $a=0$.
\item On $\{i,e,f\}$ we take the off-diagonal term at pivot $i$ and
$1/24$ of the global off-diagonal term at $e,f$, and we extract
$a_ea_f$. There are exactly 24 choices for $i$.
\end{enumerate}
In these rules each off-diagonal counts the two orders of the
corresponding half sum.

We also include singleton features in the pair kernel. In each
block $(\ell,0)$ for $1\le\ell\le14$ we append to the pair feature sums
the vector
\[
 \gamma_\ell\sum_{e\in Q}a_e\Psi_0((2e,0)),\qquad
 \gamma_\ell=2^{-192}\left\lfloor
 \sqrt{2^{384}(\ell+1)/8^\ell}\right\rfloor .
\]
The 14 enlarged matrices are positive semidefinite and contain the
pair matrices as principal blocks. We write $p(t,x,y)$ for the pair and singleton
cross term, including both orders and the factor $\gamma_\ell$,
summed over the blocks with the mark extracted. The cross products
are $2(x+y),2(x-y),0,0$ and the singleton squared lengths are $4,0$.
Let $q_*(t)$ denote the analogous singleton contribution in one
order, including $\gamma_\ell^2$ and the last matrix diagonal.
Before these two factors the singleton inner product is
$8^\ell U_\ell(t)/(\ell+1)^2$, as we verify by substitution in the
frame polynomials. We add
\[
 p(t,x,y)+a q_*(1)/276\quad\text{to }A(a),\qquad
 q_*(t)/12\quad\text{to }B_* .
\]
This supplies $a_e^2q_*(1)$ once per singleton and
$2a_ea_fq_*(t_{ef})$ per distinct pair. With this extension, the
nonnegative quantity is the combined sum of the pair kernel
and~\eqref{stars:allocation}.

Put $M=7.34847$. The Cauchy inequality on at most 54 marks gives
$(\sum_e a_e)^2\le54n$. Since $n\le1$, it follows that
$\sum_e a_e\le\sqrt{54}<M$ and
$2\sum_{e<f}a_ea_f=(\sum_e a_e)^2-n\le53n\le M^2-1$. We take two free
edge polynomials $R,V$ of degree at most 16, an objective $\lambda$ and
scalars $\eta,\zeta\ge0$. Both $R$ and $V$ use $T_0,\ldots,T_{16}$
at $\xi_c(t)$.
Besides~\eqref{stars:quartet}, the residuals are
\begin{align*}
 R_2&=R(t)+\Delta(t)-V(t)-M\eta
       -(M^2-1)\zeta/23-\lambda/276,\\
 R_3&=22K_3+\sum_{\rm edges}(K_2+R)+462D_3+F_*+S_3,\\
 R_A&=A(a)-\eta-aV(t)+(1-a)S_{A0}+a S_{A1}+S_X(a),\\
 R_B&=B_*-\zeta+S_B .
\end{align*}
We check $R_2\ge0$ directly by the interval sign test of
Section~\ref{stars:sites}. We use 28 subintervals on $[-1,1/2]$
and a single test on $[1/2,c]$.
For the mixed triple slacks $S_{Ai}$ and $S_B$ the caps are
$(c,b_0,b_0)$ and $(3/4,b_0,b_0)$, respectively. The moving term is
\[
 S_X(a)=g_{b(a)}(x)W(t,x,y)+g_{b(a)}(y)W(t,y,x)
\]
with a common positive semidefinite form $W$ in polynomials.
We check $R_A\le e_A$ at $a=0,1$ on the same larger domain, with
caps $(c,b_0,b_0)$ and the physical Gram condition. Affine interpolation
then gives $R_A\le e_A$ at the actual mark. We use the sign $S_X(a)\ge0$
only at this mark, where both $x,y\le b(a)$. The checks for these two
endpoints, $R_B\le e_B$ and $R_3\le e_3$ all use triple subdivision.

Let $T$ be the sum of $R_3/22$, $R_4$, $a_eR_A$ and
$a_ea_fR_B$ over their respective sets. The face terms cancel, since each
triple in $P$ has 21 completions and $462/22=21$. Each pair in $P$ lies in
22 triples in $P$, so $R$ occurs once per pair. The coefficient of
$V$ on that pair is $-\sum_e a_e^2=-n$. The scalar subtractions total
\[
 276\eta\sum_e a_e+24\zeta\sum_{e<f}a_ea_f
 \le C,\qquad C=276M\eta+12(M^2-1)\zeta .
\]
The pure triples and quartets have total weights $\binom{24}3/22=92$
and $\binom{24}4=10626$. Thus the upper bounds on the residuals give
\[
 T\le\mathcal E,\qquad
 \mathcal E=92e_3+10626e_4+276M e_A+12(M^2-1)e_B .
\]
Write $\sum R$ and $\sum V$ for the sums over the 276 unordered
pairs in $P$. Nonnegativity of the combined kernel sum and the
slacks gives the first inequality below. Summing $R_2\ge0$ gives
the second.
\[
 T\ge\sum R-n\sum V-C,\qquad
 \sum R\ge -E+\sum V+C+\lambda .
\]
Substitution cancels $C$, so
\[
 E\ge\lambda+(1-n)\sum V-\mathcal E .
\]
It remains to bound the signed price $\sum V$ from below. We subtract
$\theta(t)=\sum_j\theta_j(P_j(t)+1/23)$ from $V(t)$, with supplied
rational $\theta_j\ge0$. These are nonzero precisely for
$j=1,2,3,4,5,11,15,21$. The sum of $\theta$ over the 276
edges is nonnegative by the addition formula. The polynomial
$V-\theta-v_0/276$ has degree 21. After
clearing denominators, it passes the interval sign test of
Section~\ref{stars:sites} on 26 closed subintervals covering
$[-1,c]$. Summing over
the edges gives $\sum V\ge v_0$.

The following bounds round the objective down and the quartet error up.
\[
\begin{array}{@{}ccccc@{}}
 \lambda&10^6 e_3&10^{11}e_4&10^8 e_A&10^8 e_B\\ \midrule
 .13594902464&1.79764665&3.82118&8.71133285&2.44577281
\end{array}
\]
Even with these rounded bounds, $\lambda-\mathcal E$ exceeds
$.13559099$. Since $1-n\ge0$,
this proves~\eqref{stars:markedineq}.

\subsection{A harmonic upper bound}\label{stars:harmonic}

The upper bound of Section~\ref{local:return} concerns a set $P$ of
24 unit directions $u_i$ with $t_{ij}\le c=.503$ off the diagonal.
We use the same $E$
as above. The upper bound and both lower bounds use the coefficients
\[
 2^{59}(\mu_1,\ldots,\mu_5)=
 \begin{pmatrix}
 7636774326155519\\
 16\cdot1332883534079027\\
 4\cdot4661735095876931\\
 8\cdot2449687917271515\\
 8156984935013927
 \end{pmatrix}^{\!t}.
\]
Define
\[
 M_\mu(t)=2\sum_{j=1}^5\mu_j(P_j(t)+1/23),\qquad
 \mathcal M=\sum_{\{i,k\}\subset P} M_\mu(t_{ik})
 =\sum_{j=1}^5\mu_j\left\|\sum_{i\in P}Y_j(u_i)\right\|^2 .
\]
Indeed, $2\cdot276/23=24$ restores the diagonal.

We use the pure triple construction for $F_*$ above, with leg vectors
$V_k(t;c)$ for $0\le k\le8$ and only the two scalar global terms
at degrees 15 and 16. This certificate has its own matrices, signed
polynomial $R$ and face transfer $D_3$. The coefficients of $R$ again
refer to $T_0,\ldots,T_{16}$ at $\xi_c(t)$. The pair and triple residuals are
\begin{align*}
 R_2&=R(t)+\Delta(t)-M_\mu(t)-\lambda/276,\\
 R_3&=22K_3+\sum_{\rm edges}(K_2+R)+462D_3+F_*+S_3,\\
 \lambda&=-732165177347338023/1801439850948198400000 .
\end{align*}
The quartet residual is~\eqref{stars:quartet}. All matrices of this
certificate pass the test of Section~\ref{stars:bounds}.

The interval sign test gives $R_2\ge0$ on 22 subintervals
of $[-1,1/2]$ and on $[1/2,c]$. We retain a small allowance $e_2$
by using the weaker inequality $R_2\ge-e_2$. Triple subdivision gives
$R_3\le e_3$, and the Chebyshev bound gives $R_4\le e_4$ with
\[
 e_2=2.072\cdot10^{-12},\qquad e_3=8.370\cdot10^{-13},
 \qquad e_4=4.369\cdot10^{-11}.
\]
Adding the quartet sum to the triple sum divided by 22 cancels
the face terms and gives $\sum R\le92e_3+10626e_4$. The lower
sign for $R_2$ then yields
\[
 \mathcal M-E\le-\lambda+276e_2+92e_3+10626e_4<.000407 .
\]

\subsection{A test function for one direction}\label{stars:single}

The first lower bound in Section~\ref{local:return} uses just one
omitted direction $e$. Suppose that $u_i\cdot e\le u$ for all 24
inner directions. For any polynomial
\[
 \varphi(t)=\sum_{j=1}^5\varphi_jP_j(t)\le -1\quad(-1\le t\le u),
 \qquad W=\sum_{j=1}^5\frac{\varphi_j^2}{\mu_j},
\]
we have $W\mathcal M\ge576$. Indeed, in degree $j$ we give each inner
direction weight one and $e$ weight $\lambda\varphi_j/\mu_j$.
Multiplying the squared norm by $\mu_j$ and summing gives, for
$\lambda\ge0$,
\[
 0\le\mathcal M+2\lambda\sum_i\varphi(u_i\cdot e)+\lambda^2 W
 \le\mathcal M-48\lambda+\lambda^2 W .
\]
This forces $W>0$, and taking $\lambda=24/W$ proves the claim.

Put $a_1=.70711>L/4$. If $u\le a_1-h$ with
$7/500\le h\le113/2000$, we obtain $\mathcal M\ge4.5h^2$.
To see this, expand
\[
 p_h(t)=(t-a_1+h)\big(t^2+(a_1+6h/5)t+59h/100\big)^2
       =\sum_{j=0}^5 c_j(h)P_j(t).
\]
The coefficients have degree at most three in $h$. On the indicated
interval we have
\[
 c_0(h)\ge10^{-6},\qquad
 576c_0(h)^2-\frac92 h^2\sum_{j=1}^5\frac{c_j(h)^2}{\mu_j}\ge0 .
\]
After clearing denominators, each inequality passes a single interval
sign test of Section~\ref{stars:sites}. We take $n=4$ and $9$ respectively,
one more than the degree in each case. Thus
$\varphi=p_h/c_0(h)-1$ has zero constant coefficient in the $P_j$
basis and is at most $-1$ on $[-1,u]$. Since $4.5h^2 W\le576$,
the claimed lower bound follows.

\subsection{Depths of exterior directions}\label{stars:exterior}

Our second lower bound in Section~\ref{local:return} uses all the
omitted directions together. Put $a_0=L/4$ and $\Delta=11/200$.
Take 24 inner directions $u_i$ and at most 54 further directions $e$,
all of unit length. Assign depths $0\le h_e\le\Delta$ satisfying
\[
 u_i\cdot e\le a_0-h_e\quad(h_e>0),\qquad
 e\cdot f\le s(L-4h_e,L-4h_f)\quad(e\ne f).
\]
We will show that $\mathcal M\ge3.7\sum_eh_e^2$. No mass condition
enters this estimate.

Put $x_e=h_e/\Delta$. In degree $j$ we form the three sums
\[
 T_j'=\sum_i Y_j(u_i),\qquad A_j'=\sum_e h_eY_j(e),\qquad
 B_j'=\sum_e h_ex_eY_j(e).
\]
For $1\le j\le5$ we use the following matrix on these sums,
with $\tau=681624560443/2^{40}$,
\[
 \begin{pmatrix}
 \mu_j&\tau q_j&\tau\Delta f_j\\
 \tau q_j&p_j&r_j\\
 \tau\Delta f_j&r_j&s_j
 \end{pmatrix},\qquad
 \begin{aligned}
 q&=(1,3a_0,4,5a_0,3)/16,\\
 f&=(16a_0,15,16a_0,5,0)/16 .
 \end{aligned}
\]
In degrees six and seven we use only the lower two by two block on
$A_j',B_j'$. The remaining coefficients are
\[
 \begin{array}{@{}rrrr@{}}
 j&2^{40}p_j&2^{40}r_j&2^{40}s_j\\ \midrule
 1&228632831863&-10226693072&122272249241\\
 2&243018183514&32224729166&80161464238\\
 3&816456065381&127010754600&19758247650\\
 4&714291822592&17783827756&11734586180\\
 5&1049877356995&-21386862&35695899\\
 6&529107735402&-142416140196&38333144440\\
 7&508308295186&-199751133094&78496695800
 \end{array}
\]
All seven matrices are positive definite. For the first five,
$\mu_j>0$ and the two diagonal entries of $\mu_j$ times the Schur
complement are
$\mu_jp_j-\tau^2q_j^2$ and $\mu_js_j-\tau^2\Delta^2 f_j^2$.
Both are positive rationals since $a_0^2=1/2$. Their product exceeds
$(\mu_jr_j-\tau^2\Delta q_j f_j)^2$. As $q_j f_j/a_0$ is rational,
this last comparison follows by convexity in $a_0$ from substitution
of the two endpoints of $2.828427124746190<4a_0<2.828427124746191$.
The remaining two blocks have positive diagonals and determinants
by direct substitution.

The pure inner term of the sum of the seven forms is $\mathcal M$.
The choice of $q,f$ gives a negative contribution for each positive
depth. Indeed,
\[
 \begin{aligned}
 Q_0(t)&=\sum_{j=1}^5q_jP_j(t)=(t-a_0)t^2(t+a_0)^2,\\
 F_0(t)&=\sum_{j=1}^5 f_jP_j(t)=t^2(t+a_0)^2-1/4 .
 \end{aligned}
\]
If $h_e>0$, then $t=u_i\cdot e\le a_0-h_e$ and
\[
 Q_0(t)+h_e F_0(t)=(t-a_0+h_e)t^2(t+a_0)^2-h_e/4\le-h_e/4 .
\]
When $h_e=0$ the weight vanishes. Thus the mixed terms in both
orders sum to at most $2\tau\sum_e 24 h_e(-h_e/4)=-12\tau\sum_eh_e^2$.

The exterior term is $\sum_{e,f}h_eh_f K(e\cdot f,x_e,x_f)$, where
\[
 K(t,x,y)=\sum_{j=1}^7\big(p_j+(x+y)r_j+xy s_j\big)P_j(t).
\]
For $e\ne f$ we prove $K(e\cdot f,x_e,x_f)\le10^{-5}$ by splitting
the square of depth ratios. The comparison radii $L-4h_e$ lie in
$[2,L]$, so $e\cdot f\le s(L,L)=3/4$. If both ratios are at least
$1/2$, then both radii are at most $L-.11$, giving the stronger bound
$s(L-.11,L-.11)\le.73$.

For fixed $t$, the function $K$ is affine in each ratio separately.
By symmetry it suffices to check the corners of $[0,1/2]\times[0,1]$
for $-1\le t\le.75$ and those of $[1/2,1]^2$ for $-1\le t\le.73$.
The corner $(1/2,1)$ of the second square is already covered by
the first rectangle. After clearing denominators, $10^{-5}-K(t,x,y)$
passes the interval sign test on the following subdivisions, with
all endpoints multiplied by 1000.
\[
 \begin{array}{@{}cl@{}}
 (x,y)&\text{Endpoints}\\ \midrule
 (0,0)&-1000,-403,-217,230,279,480,750\\
 (0,1/2)&-1000,-366,39,731,750\\
 (0,1)&-1000,-598,-477,59,198,750\\
 (1/2,1)&-1000,-436,217,750\\
 (1/2,1/2)&-1000,-366,285,730\\
 (1,1)&-1000,-392,254,730
 \end{array}
\]
On the diagonal, $K(1,x,x)$ is convex since $\sum_j s_j\ge0$,
and both endpoint values are at most $3.71956$. Thus the exterior
term is at most
\[
 3.71956\sum_e h_e^2+10^{-5}\Big(\sum_e h_e\Big)^2
 \le3.7201\sum_e h_e^2
\]
by the Cauchy inequality on at most 54 terms. Nonnegativity of the
sum of the seven forms now gives
\[
 \mathcal M\ge(12\tau-3.7201)\sum_eh_e^2\ge3.7\sum_eh_e^2 .
\]
\section{Pairing and rigidity near the regular 24-cell}\label{app:pairing}

This section proves the angular estimate used in
Section~\ref{local:small}. It places 24 directions with small excess
close to the normalized roots of $D_4$, with a total squared error
quadratic in the excess.

\begin{proposition}[Angular rigidity at small excess]\label{pair:statement}
Consider a separated star of mass 24 as in Section~\ref{local:mass}.
Number its 24 inner sites $d_i u_i$ from 1 to 24. Write
$\delta_i=d_i-2$, $t_{ij}=u_i\cdot u_j$ and $\Delta(t)=(t-1/2)_+$.
Suppose that
\[
  \sigma=\sum_i\delta_i<10^{-4},
  \qquad E=\sum_{i<j}\Delta(t_{ij})\le 9\sigma/4 .
\]
Then in some orthonormal basis the vectors
$(\pm e_j\pm e_k)/\sqrt2$, $1\le j<k\le4$, admit a labeling
$v_1,\ldots,v_{24}$ such that
\[
                  \sum_i |u_i-v_i|^2\le 100\sigma^2 .
\]
\end{proposition}

The proof has five steps, one in each subsection. First, we bound the
quartet terms of a positive kernel when cosines exceed $1/2$. A
three-point inequality then forces twelve nearly opposite pairs. The
lines of these pairs determine three nearly orthogonal bases. Aligning
one basis places the directions within squared distance $.187$ of the
roots of a regular 24-cell. Finally, an infinitesimal rigidity estimate
at the best alignment gives the bound $100\sigma^2$.

Separation and \eqref{local:pair} give
$4\Delta(t_{ij})\le\delta_i+\delta_j\le\sigma$ for distinct indices.
In particular $t_{ij}\le c=20001/40000$. The estimates below permit
equality at this cap.

\subsection{A bound for the quartet contribution}\label{pair:quartets}
We use the matching kernel of Section~\ref{stars:archive}, based on
the construction of de Laat, Leijenhorst and de Muinck Keizer~\cite{DLLK}.
We write $K_2,K_3,K_4$ for its contributions on pairs, triples and
quartets after the redistribution of the empty and singleton terms.
Thus $K_4$ sums the six terms on ordered pairs of disjoint two-element
sets, and positivity gives
\begin{equation}\label{pair:union}
  \sum_{|S|=2}K_2(S)+\sum_{|S|=3}K_3(S)+\sum_{|S|=4}K_4(S)\ge0 .
\end{equation}
This holds even if some cosines exceed $1/2$. To bound the possible
positive contribution from $K_4$ in that case, we use the constant
\[
 \alpha=\left(\frac{931686048952910}{10^{15}}\right)^2 .
\]

\begin{lemma}[Quartet bound]\label{pair:price}
For four unit vectors with mutual cosines $t_e\le c$ indexed by the
six edges $e$ of a tetrahedron,
\[
                K_4\le \frac{\alpha}{1600}\sum_e\Delta(t_e)+10^{-9}.
\]
\end{lemma}

\begin{proof}
Put $s_e=(1+t_e)(1/2-t_e)$ and let $e_j$ denote the elementary
symmetric polynomial of degree $j$. The certificate gives an identity
\[
 K_4=\rho-\alpha\left(A_0+\sum_{j=1}^6 e_j(s)A_j(t)\right).
\]
Here $A_0$ is a sum of positive semidefinite forms weighted by one,
the Gram determinant, or one of the first three elementary symmetric
polynomials of the four principal minors of order three. Thus $A_0\ge0$
on Gram matrices. Each $A_j$, $j\ge1$,
is a sum of positive semidefinite quadratic forms in polynomials of
degree at most $8-j$. We average these forms over the permutations
of the four vertices as in Section~\ref{stars:bounds}.

The remainder $\rho$ has total degree at most 16 in the six cosines.
After multiplication by $2^{240}3^5 5^{30}1001^2$, the exact expansion
has integer coefficients of absolute value at most $2^{224}$.
Since each monomial has absolute value at most one, this gives
\[
 |\rho|\le
 \frac{\binom{22}{6}2^{224}}{2^{240}3^5 5^{30}1001^2}<10^{-9}.
\]
It therefore suffices to prove that
\begin{equation}\label{pair:bill}
 -\sum_{j=1}^6 e_j(s)A_j(t)\le\frac1{1600}\sum_e\Delta(t_e).
\end{equation}

\paragraph{Loose and tight edges.}
Set
\[
 h=\frac1{2600},\qquad w=\frac1{3800},\qquad
 \mu=(1+c)(c-1/2)<h/10 .
\]
Call an edge loose if $s_e\ge h$ and tight otherwise.
Every $s_e$ belongs to $[-\mu,9/16]$. We claim that $e_j$ on $n$
entries is nonnegative if at least $j$ entries are loose,
for $1\le j\le n\le6$. Indeed, the partial derivatives are
$e_{j-1}$ on the remaining entries, at least $j-1$ of which are loose.
They are nonnegative by induction starting at $e_0=1$, so one can lower
$j$ chosen loose entries to $h$ and the others to $-\mu$ without
increasing $e_j$. At this endpoint the value divided by $h^j$ is
\[
 \sum_{\ell=0}^{\min(j,n-j)}
       \binom j\ell\binom{n-j}\ell(-\mu/h)^\ell>0 ,
\]
as checked by rational substitution for the 21 pairs $(j,n)$.

Suppose some excess is positive, since otherwise every $s_e$ is
nonnegative and the left side of \eqref{pair:bill} is at most zero.
Since $w(3/2-w)>h$ and $c-1/2<w$,
a tight cosine lies within $w$ of either $-1$ or $1/2$, and at least one
lies near $1/2$. Two kinds of triangle cannot occur. First, two edges
near $-1$ in one triangle would force the third cosine to be
at least $1-4w>c$ by the triangle inequality. Second, if just one is
near $-1$ and both others are near $1/2$, the sum of the vectors on the
first edge has length at most $\sqrt{2w}$ and projection at least
$1-2w$ on the third vector, also impossible.

\paragraph{The negative products.}
Let $r$ be the number of loose edges. If $j\le r$ then $e_j(s)\ge0$
by the claim. Since $A_j\ge0$, such a term does not increase the left
side of \eqref{pair:bill}, and only the terms with $j>r$ need be
considered. A negative $s_e$ means
$t_e>1/2$, and then $|s_e|=(1+t_e)\Delta(t_e)\le1.501\Delta(t_e)$.
Every negative product in $e_j$ contains such a factor. We bound the
product by $|s_e|$ times the absolute product of its other factors,
once for each such choice. This can only increase the upper bound.
The other $j-1$ factors come from the remaining
five edges, which include $r$ loose ones and $m=5-r$ tight ones. With
$b=j-1-r$, their sum of absolute products of degree $j-1$ is at most
\[
                   \binom mb h^b\prod_{i\ {\rm loose}}(s_i+mh).
\]
Indeed, omitting $\ell$ loose factors replaces $\binom mb$ by
$\binom m{b+\ell}\le\binom mb m^\ell$ and costs $\ell$ additional
powers of $h$. Consequently it suffices to bound
\begin{equation}\label{pair:box}
 1.501\prod_{i\ {\rm loose}}(s_i+mh)
    \sum_{j=r+1}^6\binom m{j-1-r}h^{j-1-r}A_j
\end{equation}
by $1/1600$ for each possible pattern.

\paragraph{Evaluation on the patterns.}
The three choices for each edge, namely loose, tight near $-1$ and
tight near $1/2$, give $3^6-2^6=665$ patterns containing an edge of
the last kind. The two triangle tests leave 183 patterns in 19 orbits
under the permutations of the four vertices. For each representative,
we use the three intervals
\[
 [-1,1/2],\qquad [-1,-1+w],\qquad [1/2-w,c].
\]
We map each of the six edge intervals affinely onto $[-1,1]$ and expand
\eqref{pair:box} in products of Chebyshev polynomials $T_k$ of the first
kind. The sum of the absolute values of the coefficients bounds
\eqref{pair:box} on the whole box. In all 19 cases this sum is at most
$1/1600$. Lean carries out these 19 checks exactly, with the interval
endpoints on a grid of mesh $1/760000$.
\end{proof}

\subsection{A three-point inequality for opposite pairs}\label{pair:opposites}
We now combine the quartet bound with an inequality on triples to obtain
twelve nearly opposite pairs. Put
\[
 b(x)=\frac1{23}-\max\{1-100(1+x),0\},
 \qquad P_g(x)=\frac{U_g(x)}{g+1},
\]
where $U_g$ is the Chebyshev polynomial of the second kind.
Let $\mathcal L_g$ be the Legendre polynomial normalized to equal one
at one. For $0\le g\le8$ we use the transverse kernel of
Section~\ref{app:stars} with a positive semidefinite matrix $F_g$
of size $9-g$. Its entries are integers divided by $2^{192}$. We write
\[
 \begin{aligned}
 \widehat V_g(x)&=\left(\mathcal L_i\left(\frac{2(1+x)}{1+c}-1\right)
                                        \right)_{i=0}^{8-g},\\
 W(x,y)&=(1-x^2)(1-y^2),\\
 H_g(z,x,y)&=W(x,y)^{g/2}\,
               \mathcal L_g\left(\frac{z-xy}{\sqrt{W(x,y)}}\right),\\
 \mathcal K_g(x,y,z)&=H_g(z,x,y)\,\widehat V_g(x)^\top F_g \widehat V_g(y).
 \end{aligned}
\]
Parity gives a polynomial extension of $H_g$ through $W=0$.
These are the projected harmonic kernels of the three-point method
\cite{BV}.

The scalar coefficients $a_g$ are squares of rational numbers with
denominator $10^{15}$. They are nonzero for odd $g$ through 15 and for
$g=2,4,10$. Put
\[
 q_*=\left(\frac{19737220982466}{10^{15}}\right)^2 .
\]
Define
\[
 \begin{aligned}
 C(x)&=K_2(x)+q_* b(x)-\Delta(x)
          +\sum_{g=1}^{16} a_g\bigl(P_g(x)+1/23\bigr),\\
 \mathcal K(x,y,z)&=\sum_{g=0}^8 \mathcal K_g(x,y,z).
 \end{aligned}
\]
For $x,y,z\in[-1,c]$ with $G=1+2xyz-x^2-y^2-z^2\ge0$, the
certified inequality is
\begin{equation}\label{pair:triple}
 \begin{aligned}
 22K_3(x,y,z)
   &+\sum_{\rm cyc}\bigl(C(x)+22\mathcal K(x,y,z)+\mathcal K(x,x,1)\bigr)
   \le \frac1{800000} .
 \end{aligned}
\end{equation}

To relate this formula to the face transfer of Section~\ref{stars:bounds},
start with a penalty $-(1+231\alpha/1600)\Delta(x)$ per edge and
assign $\alpha(\Delta(x)+\Delta(y)+\Delta(z))/3200$ to each triangle.
Each edge belongs to two faces of a quartet, so the four assignments
sum to the excess term in Lemma~\ref{pair:price}. Each triangle occurs
in 21 quartets. Thus, in the triple inequality scaled by 22, the
assignment adds $22\cdot21\alpha/3200=231\alpha/1600$ to the coefficient
of each excess, leaving $-\Delta(x)$ in $C(x)$.

\paragraph{The sign check.}
In each variable we use the closed intervals cut out by
$-1,-.99,1/2,c$. On each such interval the terms $q_*b$ and $\Delta$ are
affine, and symmetry reduces the check to the ten sorted products of
intervals. Four of them contain no point with $G\ge0$. Indeed, two
cosines at most $-.99$ force the third to be at least $2(.99)^2-1>c$.
If one cosine is at most $-.99$, the sum of the corresponding vectors
has length at most $\sqrt{.02}$, which rules out two other cosines
at least $1/2$. These arguments apply even when $G=0$, since the
three by three Gram matrix is positive semidefinite whenever its
principal minors are nonnegative. On each of the other six products
we map the intervals affinely
to $[0,1]$ and expand the polynomial part in tensor Bernstein polynomials
of degree 16 in each variable. These are nonnegative with sum one, so
the largest coefficient bounds the polynomial on the box. We subdivide
until the bound is at most $1/800000$, discarding subboxes that contain
no point with $G\ge0$ by the tests of Section~\ref{stars:bounds}.

\paragraph{Summation over the triples.}
We now sum \eqref{pair:triple} over the $\binom{24}3=22\cdot92$ unordered
triples and divide by 22. Each pair occurs 22 times. The sum of
$P_g(x)+1/23$ over unordered pairs is half the sum of $P_g$ over
all ordered pairs, including the diagonal, since $276/23=12$.
It is therefore nonnegative by the addition theorem on $S^3$.
The terms for $\mathcal K_g$, including $\mathcal K_g(x,x,1)$, give exactly
\[
        \frac12\sum_i\sum_{j,k\ne i}
                  \mathcal K_g(t_{ij},t_{ik},t_{jk}),
\]
where $j=k$ is allowed. For each fixed $i$, we project onto the
three-space perpendicular to $u_i$. The addition theorem on its unit
sphere gives a positive semidefinite Legendre kernel, with the row
and column factors $(1-t_{ij}^2)^{g/2}$ restoring $H_g$. Zero
projections are included by continuity. Multiplication entry by
entry by the Gram matrix from $F_g$ preserves positivity. Thus
these sums too are nonnegative.

Every pair belongs to $\binom{22}2=231$ quartets. Using
\eqref{pair:union} and Lemma~\ref{pair:price} on each of the
$\binom{24}4=10626$ quartets, we obtain
\[
 \begin{aligned}
 q_*\sum_{i<j} b(t_{ij})
     &\le \Bigl(1+\frac{231\alpha}{1600}\Bigr)E+\frac{92}{800000}
          +\frac{10626}{10^9}\\
     &\le \Bigl(1+\frac{231\alpha}{1600}\Bigr)\frac9{40000}
          +\frac{92}{800000}+\frac{10626}{10^9}
         <q_* .
 \end{aligned}
\]
Two neighbors of one direction both having cosine below $-.99$
with it would have mutual cosine at least $2(.99)^2-1>c$.
Hence the edges below $-.99$ form a matching of size $n\le12$.
At the threshold itself the subtracted term in $b$ is zero. Since
\[
      \sum_{i<j} b(t_{ij})
          =12-n+100\sum_{\rm matched}(1+t_{ij})<1 ,
\]
we have $n=12$ and $\sum_{\rm matched}(1+t_{ij})<.01$.

\subsection{Rounding twelve lines to three cliques}\label{pair:lines}
Next we show that the lines of these pairs form three nearly orthogonal
bases, by rounding a matrix built from their squared cosines to the
adjacency matrix of a graph.

Write $u_i^\pm$ for the endpoints of each pair and $\delta_i^\pm$
for their respective radial excesses. Let $m_i$ be the pair mean
and $z_i$ the normalized difference $u_i^+-u_i^-$. Then
\[
 u_i^\pm=m_i\pm a_i z_i,\qquad
 |z_i|=1,\quad m_i\perp z_i,\quad
 \lambda_i=|m_i|^2,\quad a_i=\sqrt{1-\lambda_i}.
\]
Consequently
$M=\sum_i\lambda_i=\tfrac12\sum_{\rm matched}(1+t_{ij})<.005$.
For $i\ne j$ put $c_{ij}=z_i\cdot z_j$. We average
$u_i^\epsilon\cdot u_j^{\epsilon'}$ over the two sign choices with
$\epsilon\epsilon'=\operatorname{sgn}(c_{ij})$, taking either product
when $c_{ij}=0$. The mixed terms cancel, giving
\[
 a_i a_j |c_{ij}|\le \tfrac12-m_i\cdot m_j+E_{ij},\qquad
 E_{ij}=\frac{\delta_i^++\delta_i^-+\delta_j^++\delta_j^-}{8}.
\]
Thus $E_{ij}\le\sigma/8$ and $\sum_{i<j}E_{ij}=11\sigma/8$.

To bound the negative inner products, we use
\[
 4\sum_{i<j}(-m_i\cdot m_j)_+
 =\sum_{i,j}|m_i\cdot m_j|-\Big|\sum_i m_i\Big|^2
 \le\Big(\sum_i |m_i|\Big)^2\le12M .
\]
Moreover,
$a_i a_j\ge\sqrt{1-M}>.997$, and rationalizing gives
$1-a_i a_j\le.501(\lambda_i+\lambda_j)$. It follows that
\[
 (|c_{ij}|-.5)_+\le
 \frac{.2505(\lambda_i+\lambda_j)+(-m_i\cdot m_j)_++E_{ij}}
      {.997}<.004 ,
\]
where the last bound uses $|m_i\cdot m_j|\le M/2$.

Define $A_{ii}=0$ and $A_{ij}=1-4c_{ij}^2$ off the diagonal.
In scalar sums over entries of $A$ we count unordered pairs once.
Let $L_-=\sum_{A<0}|A|$ and $Z_-=\sum_{A<0}A^2$.
For $.5\le |c_{ij}|\le.504$ we have
$4c_{ij}^2-1\le4.016(|c_{ij}|-.5)$, so that
\[
 \begin{aligned}
 L_-&\le\frac{4.016}{.997}
            \bigl((11\cdot.2505+3)M+11\sigma/8\bigr)<.117,\\
 Z_-&\le .017L_-<.002 .
 \end{aligned}
\]
In the nine-dimensional space of traceless symmetric matrices
the Gram matrix of $h_i=2z_i z_i^\top-I_4/2$ is $G=3I-A$.
Consequently
\[
 \begin{aligned}
 Y&=18-\sum_{i<j}A_{ij}=\tfrac12\left\|\sum_i h_i\right\|_F^2\ge0,\\
 H&=\sum_{i<j}A_{ij}^2-18\ge0,\qquad
 T=\sum_{A\ge0}A(1-A)\ge0 .
 \end{aligned}
\]
For $H$ we use $\operatorname{tr}(G^2)\ge36^2/9$, since $G$ has rank
at most nine and trace 36. Cancellation gives
\[
                     Y+H+T=L_-+Z_-<.119 .
\]

\paragraph{The degrees.}
We round $A_{ij}$ to one if $A_{ij}>1/2$ and to zero otherwise, and
call the resulting adjacency matrix $D_0$. Each row sum of $G$
has magnitude at most $\sqrt{6Y}$ by the Cauchy inequality. The sum of
absolute rounding changes in a row is at most $2T+L_-$, since
$\min(a,1-a)\le2a(1-a)$ on $[0,1]$. Hence
\[
 |\deg(i)-3|
      \le\sqrt{6Y}+2T+L_-
      \le\sqrt{6Y}+2(.119-Y)+.117<1 .
\]
The last expression increases in $Y$ on $[0,.119]$ and is below one at
the right endpoint, so all degrees are three.

\paragraph{The cliques.}
Take the coordinates of $h_i$ in an orthonormal basis of the traceless
symmetric matrices as the rows of a matrix $B$, so that $G=BB^\top$.
Write $G_0=3I-D_0$, $W=G_0-G=A-D_0$ and
\[
       X=\|B^\top B-4I\|_F,\qquad Z=\|W\|_F.
\]
Then
\[
 X^2=\operatorname{tr}(G^2)-8\operatorname{tr}(G)+144=2H,
 \qquad Z^2\le2(T+Z_-),
\]
where the second bound uses $\min(a,1-a)^2\le a(1-a)$ on $[0,1]$.
It follows that $(X+Z)^2\le2(X^2+Z^2)<.484$, so $X+Z<.7$.
We have $\|B\|_{\rm op}^2\le4+X$ and
$\|G-2I\|_{\rm op}\le2+X$ since $0\le G\le(4+X)I$. Expanding
$G_0^2-4G_0$ as
\[
 B(B^\top B-4I)B^\top+(G-2I)W+W(G-2I)+W^2
\]
therefore gives
\[
 \begin{aligned}
 \|D_0^2-2D_0-3I\|_F
   &=\|G_0^2-4G_0\|_F\\
   &\le(4+X)X+2(2+X)Z+Z^2\\
   &=4(X+Z)+(X+Z)^2<3.29 .
 \end{aligned}
\]

Let $N[i]$ be the closed neighborhood of $i$ in the graph $D_0$, of size
four. With $K=D_0+I$ we have $D_0^2-2D_0-3I=K^2-4K$, so its entry at
$(i,j)$ is $|N[i]\cap N[j]|-4K_{ij}$. These integer entries vanish on
the diagonal and have zero row sums, since $\sum_j|N[i]\cap N[j]|=16$.
On an edge the entry is at most zero, with equality exactly when
$N[i]=N[j]$. Call an edge unequal if $N[i]\ne N[j]$. Given such an edge,
take $k\in N[i]\setminus N[j]$. Since $j\notin N[k]$, the edge $ik$
is also unequal. Thus any row with an unequal edge has at least two
negative entries. They contribute at least two to its sum of squares,
and the positive integer entries contribute at least two more since
the row sum is zero.

Now each vertex $l\in N[i]$ lies on an unequal edge, either $li$ if
$N[l]\ne N[i]$, or $lj$ otherwise. These four rows alone would give a
squared Frobenius norm of at least 16, contradicting the upper bound
$3.29^2<12$.
Thus $N[i]=N[j]$ on every edge, and the closed neighborhoods are three
disjoint four-cliques.

\subsection{Orthogonal alignment}\label{pair:polar}
We now replace one clique by an exact orthonormal basis and locate the
other two relative to it.

We will use the following observation twice. Given two finite lists
$p_i,q_i$ of vectors in $\mathbb R^4$, apply an orthogonal
transformation to the $p_i$ to minimize $\sum_i|p_i-q_i|^2$.
Such a transformation exists by compactness.
At a minimum the sum $\sum_i p_i\cdot q_i$ is maximal. If we now rotate
the $p_i$ in the coordinate plane $(a,b)$ with cosine $C$ and sine $S$,
the contribution from these two coordinates becomes $AC+BS$, where
\[
 A=\sum_i(p_{ia}q_{ia}+p_{ib}q_{ib}),\qquad
 B=\sum_i(p_{ia}q_{ib}-p_{ib}q_{ia}).
\]
Its maximum $\sqrt{A^2+B^2}$ occurs at $(C,S)=(1,0)$, so $B=0$.
Thus $\sum_i p_iq_i^\top$ is symmetric.

For each clique we form the matrix with its four $z_i$ as rows. The
sum over these three matrices of the squared Frobenius errors of
their row Grams from the identity is
$\tfrac12\sum_{\rm edges}(1-A_{ij})\le T$, since $A_{ij}>.5$
on edges. Hence one of these matrices, denoted $V$, satisfies
$\|VV^\top-I\|_F^2\le T/3<.04$.

Choose coordinates to minimize $f=\|V-I\|_F$. The observation above,
applied to the four rows and the standard basis, shows that $V$ is
symmetric. Reflection across the hyperplane perpendicular to a unit
vector $x$ changes $f^2$ by $4x^\top Vx$, so $V$ is positive semidefinite.
Hence $|(V+I)x|\ge |x|$ for all $x$. Applying this to the columns of
$V-I$ gives $f\le\|V^2-I\|_F<.2$. Now
\[
 2f=\|V^2-I-(V-I)^2\|_F<.2+f^2,
\]
so $f<.1058$ and $f^2<.0112$.

We stack the remaining two matrices to form $B_0$. For any unit vector
$x$ we have
\[
 4\sum_{i=1}^{12}(z_i\cdot x)^2-12
 =\left\langle\sum_i h_i,2xx^\top-I_4/2\right\rangle_F
 \le\sqrt{6Y}<1 .
\]
Thus $|B_0x|^2+|Vx|^2\le3.25$. Since $\|V^2-I\|_{\rm op}<.2$,
we have $|Vx|^2>.8$ and $\|B_0\|_{\rm op}^2\le2.5$. In particular,
\[
       \|B_0(I-V)^\top\|_F^2\le2.5\cdot.0112=.028 .
\]

Across cliques we have $A_{ij}\le.5$, so $|c_{ij}|\ge.35$ and
\[
 (|c_{ij}|-.5)^2=\frac{A_{ij}^2}{(4|c_{ij}|+2)^2}
                \le\frac{A_{ij}^2}{11.56}.
\]
For $0\le A\le.5$ we have $A^2\le A(1-A)$. Thus, with $S$ equal
to half the entrywise sign matrix of $B_0V^\top$,
\[
        \|B_0 V^\top-S\|_F^2
                  \le\frac{T+Z_-}{11.56}<.0105 .
\]
Adding the two errors entrywise and using
$(a+b)^2\le1.6 a^2+(8/3)b^2$ gives
\[
       \|B_0-S\|_F^2
          \le1.6\cdot.028+(8/3)\cdot.0105<.073 .
\]
We assign the standard basis to the first clique and the rows of $S$ to
the others. These unit vectors $z_i^0$ satisfy
\[
 \begin{aligned}
 \sum_i |z_i-z_i^0|^2
   &=\|V-I\|_F^2+\|B_0-S\|_F^2\\
   &< .0112+.073<.088 .
 \end{aligned}
\]

Finally, we assign $u_i^\pm$ to $\pm z_i^0$. The two squared errors sum to
$4(1-a_i)+2a_i|z_i-z_i^0|^2$. Since $a_i>.997$, the total is
below $2.01M+2\cdot.088<.187$. A repeated label would force
two actual directions to have squared distance below
$2\cdot.187<2-2c$, a contradiction. Thus the labels exhaust the
eight signed axes and the sixteen vectors with coordinates
$\pm1/2$ in this basis. Applying the normalized two by two
Hadamard matrix on each of two coordinate pairs sends this set
to the normalized roots of $D_4$.

\subsection{The tangent inequality}\label{pair:tangent}
The alignment bounds the total squared error by a constant. To improve
this to $100\sigma^2$, we use a quadratic inequality for tangent vectors
at the roots.

Write $R_i=\sqrt2\,v_i$ for the 24 roots in standard coordinates, so
that $R_i\in\mathbb Z^4$ and $|R_i|^2=2$. Call $\{i,j\}$ an edge if
$R_i\cdot R_j=1$. Each root lies on eight edges, and $\bar\imath$
denotes the label of $-R_i$. We say that vectors $z_i$ are stationary if
$\sum_i z_i v_i^\top$ is a symmetric matrix.

\begin{lemma}[Infinitesimal rigidity]\label{pair:infinitesimal}
Let $z_i\perp v_i$ be stationary, and let $\eta_i\ge0$ satisfy
\[
          2(z_i\cdot v_j+v_i\cdot z_j)\le \eta_i+\eta_j
                   \qquad\text{on every edge}.
\]
Then $\sum_i|z_i|^2\le(17/8)(\sum_i\eta_i)^2$.
\end{lemma}

\begin{proof}
Put $p_i=\sqrt2\,z_i$, so that $p_i\perp R_i$ and the edge condition
reads $R_j\cdot p_i+R_i\cdot p_j\le\eta_i+\eta_j$. To each root we attach
nine oriented rows, indexed by $j=i$ and by the eight $j$ with
$R_i\cdot R_j=1$. The row $(i,j)$ has the integer column
\[
 c_{ij}=\bigl((R_i\cdot R_j)R_i-2R_j,\;2\bigr)\in\mathbb Z^5 .
\]
Its value on $(p_i,\eta_i)$ is $g(i,j)=2(\eta_i-R_j\cdot p_i)$, since
$p_i\perp R_i$. The reversal of the row $(i,j)$ is $(j,i)$, and each
singleton row is its own reversal. By hypothesis,
\begin{equation}\label{pair:rowsign}
 g(i,j)+g(j,i)\ge0\quad\text{for every row}.
\end{equation}

The 24 singletons and 96 edges give 120 unoriented rows. We define a
matrix $\Pi$ on these rows with entries in $\{0,\ldots,24\}$. For
oriented rows $d,e$, let $(x,y)$ and $(u,w)$ be their pairs of roots,
repeating the root for a singleton. Put
\[
 (a,b,c,h)=(x\cdot u,x\cdot w,y\cdot u,y\cdot w),\qquad
 n=[x=y]+[u=w],
\]
and set $s=a+b+c+h$, $p=ah+bc$ and $q=a^2+b^2+c^2+h^2$.
We set $\Pi_{d,e}=0$ except for the seven tuples in the following table.
\[
 \begin{array}{rrrr@{\qquad}r}
 n&s&p&q&\Pi_{d,e}\\ \midrule
 1& 4& 2& 4&24\\
 0&-6& 5&10&18\\
 0&-3&-1& 7&17\\
 0& 3&-1& 7&11\\
 0& 2& 1& 2& 3\\
 0&-2& 1& 2& 3\\
 0& 0&-1& 2& 2
 \end{array}
\]
Interchanging the rows or reversing either one preserves $n,s,p,q$.
Thus $\Pi$ is symmetric and $\Pi_{d,e}$ is unchanged when $d$ or $e$
is reversed. For each pair of roots $i,k$ it satisfies the identity of
$5\times5$ integer matrices
\begin{equation}\label{pair:block}
 \sum_{j,l}\Pi_{(i,j),(k,l)}\,c_{ij}c_{kl}^\top=
 \begin{pmatrix}
 T_{ik}&0\\
 0&4\kappa(i,k)
 \end{pmatrix},
\end{equation}
where
\[
 T_{ik}=8\bigl((R_i\cdot R_k)I-R_kR_i^\top\bigr)-[i=k]\,96(2I-R_iR_i^\top)
\]
and $\kappa(i,k)$ is $88$ if $i=k$, $280$ if $k=\bar\imath$, and
$204$, $84$ or $56$ if $R_i\cdot R_k$ is $1$, $-1$ or $0$, respectively.

Five pairs of roots suffice to check \eqref{pair:block}. An orthogonal
map $U$ permuting the roots permutes the rows and preserves $\Pi$ and
$\kappa$ by invariance of inner products. It sends $c_{ij}$ to
$\operatorname{diag}(U,1)c_{ij}$ and $T_{ik}$ to $UT_{ik}U^\top$, so
it conjugates both sides by $\operatorname{diag}(U,1)$. Signed coordinate
permutations relate any two pairs with the same inner product, except
that orthogonal roots can have equal or disjoint supports. The reflection
$I-J/2$, where $J$ is the matrix of ones, joins these cases. It fixes
$e_1-e_2$ and sends $e_1+e_2$ to $-e_3-e_4$, and likewise for all
coordinate permutations. With $R_i=e_1+e_2$, summing the $9^2$ terms gives
\eqref{pair:block} for $R_k=R_i,-R_i,e_1+e_3,-e_1+e_3,e_1-e_2$.
Lean checks all $24^2$ pairs directly.

First, we show that $\sum\Pi_{d,e}\,g(d)g(e)\ge0$, summed over all rows
$d,e$. Put $f(d)=\sum_e\Pi_{d,e}g(e)$. Since $\Pi$ is invariant under
reversal of $e$, $f(d)$ is half the sum of
$\Pi_{d,e}(g(e)+g(\bar e))$, where $\bar e$ is the reversal of $e$. Thus
$f(d)\ge0$ by \eqref{pair:rowsign}. Similarly, $f(\bar d)=f(d)$, so
$\sum_d f(d)g(d)$ is half of $\sum_d f(d)(g(d)+g(\bar d))\ge0$.

Next, we contract \eqref{pair:block} with $(p_i,\eta_i)$ and
$(p_k,\eta_k)$ and sum over $i,k$. Since $p_i\perp R_i$, this gives
\[
 \begin{aligned}
 0\le{}&4\sum_{i,k}\kappa(i,k)\eta_i\eta_k-192\sum_i|p_i|^2\\
       &+8\sum_{i,k}\bigl((R_i\cdot R_k)(p_i\cdot p_k)
                                  -(R_k\cdot p_i)(R_i\cdot p_k)\bigr).
 \end{aligned}
\]
With $S=\sum_ip_iR_i^\top$ the last sum is
$\operatorname{tr}(S^\top S)-\operatorname{tr}(S^2)$, which vanishes
because $S$ is symmetric by stationarity. For the first sum, note that
$\kappa(i,k)\le204+76[k=\bar\imath]-116[i=k]$ and
$\sum_i\eta_i\eta_{\bar\imath}\le\sum_i\eta_i^2$. Since $\eta\ge0$, it
follows that $\sum_{i,k}\kappa(i,k)\eta_i\eta_k\le204(\sum_i\eta_i)^2$.
Hence $192\sum_i|p_i|^2\le816(\sum_i\eta_i)^2$, and
$\sum_i|z_i|^2=\frac12\sum_i|p_i|^2\le\frac{17}8(\sum_i\eta_i)^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pair:statement}]
We minimize $y=\sum_i|u_i-v_i|^2$ over orthogonal alignments, with the
labeling of Section~\ref{pair:polar} fixed. By that section $y<.187$
and $\sum_i u_iv_i^\top$ is symmetric in the minimizing basis. Put
\[
      x_i=u_i-v_i,\qquad q_i=|x_i|^2,\qquad z_i=x_i+q_i v_i/2.
\]
Since $v_i\cdot x_i=-q_i/2$, we have $z_i\perp v_i$ and
$|z_i|^2=q_i-q_i^2/4$. The vectors $z_i$ are stationary, since
$z_iv_i^\top$ differs from $u_iv_i^\top$ by a multiple of
$v_iv_i^\top$. On edges,
\[
 \begin{aligned}
 z_i\cdot v_j+v_i\cdot z_j
   &=u_i\cdot u_j-1/2-x_i\cdot x_j+(q_i+q_j)/4\\
   &\le(\delta_i+\delta_j)/4+3(q_i+q_j)/4 .
 \end{aligned}
\]
Thus Lemma~\ref{pair:infinitesimal} with
$\eta_i=(\delta_i+3q_i)/2$ gives
\[
 y-y^2/4\le\sum_i|z_i|^2\le\frac{17}8\left(\frac{\sigma+3y}{2}\right)^2
 \le\frac{9}{16}(\sigma+3y)^2 .
\]
Rearranging gives $y(16-85y-54\sigma)\le9\sigma^2$. For $y\le.187$
and $\sigma<10^{-4}$ the parenthesis is at least $.09$, so
$y\le100\sigma^2$ as claimed.
\end{proof}
\section{Evaluation of the cell scores}\label{app:cells}

For one, two and three sites the signs of the scores admit a direct
proof, which we give in Sections~\ref{cells:sections} and
\ref{cells:lower}. For four and five sites we compute the score of a
flag simplex in Section~\ref{cells:flag} and evaluate the regular
contact case in Section~\ref{cells:contact}. Section~\ref{cells:comparison}
then proves the comparison inequality of
Theorem~\ref{signs:comparison}, and Section~\ref{cells:data} gives the
polynomials and the exact checks of their signs.

We use the same normalization throughout. The score is the volume minus
twelve times the sum of the vertex fractions, plus $w(\ell_e)/3$ times
the midpoint fraction for each site edge $e$ of length $\ell_e$. Here a
fraction is the volume of the entering directions in a unit ball,
divided by $\pi^2/2$. Thus we may enlarge a vertex cone and shrink a
midpoint cone when proving a lower bound. In computing these volumes
we may discard sets of measure zero.

\subsection{Sections of the lower cells}\label{cells:sections}

We derive the lower bounds for two and three sites that are stated in
Section~\ref{signs:low}, computing volumes and angles by sections.  For
$-1\le s\le1$ let $R(s)=\sqrt{1-s^2}$. For $0\le s\le1$ and $k\ge0$ put
\[
 P_k(s)=\min(ks,R(s)),\qquad F_s(p)=(1-s^2)p-p^3/3.
\]
We use the two elementary integrals
\begin{align}
 \int_0^1 P_k(s)^3\,ds
    &=\frac38\left(\arctan k-\frac{k}{1+k^2}\right),
       \label{cells:cap}\\
 \int_0^1 F_s(P_k(s))\,ds&=\frac14\arctan k.
       \label{cells:disc}
\end{align}
To prove them, let $t=\arctan k$ and split at $s=\cos t$.  The first
parts have integrands $k^3s^3$ and $ks-(k+k^3/3)s^3$.  The second parts
are respectively $1$ and $2/3$ times the common integral
\[
 \int_{\cos t}^1 R(s)^3\,ds=\int_0^t\sin^4 v\,dv
 =\frac{3t-\cos t\sin t(5-2\cos^2 t)}8.
\]
Adding the parts proves both formulas.

\paragraph{One and two sites.}
A single site gives the open ball of radius $a=\sqrt2$, whose score is
$2\pi^2-12>0$.  For two sites we write their distance as $2h$ with
\[
 h=a\cos t,\qquad H=\sqrt{2-h^2}=a\sin t,\qquad 0<t\le\pi/4.
\]
Put the sites at $(0,0)$ and $(2h,0)$ in axial and transverse
coordinates $(s,z)$.  The points of $T_S$, which we call auxiliary
points, are $(h,z_0)$ with $|z_0|=H$.  The open double cone
\[
 h|z|<H\min(s,2h-s)
\]
lies in the full cell.  Indeed, take weight $|z|/H$ on an auxiliary
point in the direction of $z$ (arbitrary at $z=0$), weight
$(s/h-|z|/H)/2$ on the second site, and the remaining weight on the
first site.  Both site weights are positive.  Conversely, a direction
entering from the first site satisfies $h|z|\le Hs$, by the same
representation.  The midpoint is interior.  Integrating transverse
three-balls gives a volume $2\pi hH^3/3$.  At either vertex the tangent
volume is bounded above by
\[
 \frac{4\pi}{3}\int_0^1P_{H/h}(s)^3\,ds
    =\frac\pi2(t-hH/2)
\]
by \eqref{cells:cap}.  The score is therefore at least
\begin{equation}\label{cells:pair}
 \frac{2\pi}3hH^3-\frac{24}{\pi}(t-hH/2)+\frac13w(2h).
\end{equation}

\paragraph{Three sites.}
For three sites let $O$ be the triangle center and $r$ its radius.  We
bound the score from below by three terms, one from an open wedge along
each edge.  For an edge $AB$ of half-length $h$ keep $H,t$ as above and
put
\[
 q=\sqrt{r^2-h^2},\qquad \rho=\sqrt{2-r^2},\qquad b=q/H,\qquad k=q/h .
\]
Strict centering and $r<a$ give $0<b<1$.  We use axial coordinate $s$
from $A$ toward $B$, coordinate $p$ perpendicular to $AB$ toward $O$,
and $z\in\mathbb R^2$ normal to the triangle.  Thus $O=(h,q,0)$, and the
auxiliary points are $(h,q,z_0)$ with $|z_0|=\rho$.  The open wedge
\[
 0<p<q,\qquad hY<s<2h-hY,\qquad |z|<\rho Y,\qquad Y=p/q
\]
lies in the full cell.  Indeed, the coefficients at $B,A$ are
$(s/h-Y)/2$ and $1-Y-(s/h-Y)/2$.  The remaining mass $Y$ splits between
an auxiliary point with weight $|z|/\rho$ and $O$ with positive weight,
and expanding $O$ gives positive weights on all three sites.  The three
wedges have disjoint interiors, since they project into the three open
triangles cut out by joining $O$ to the vertices.  Our wedge contributes
volume
\[
 \int_0^q 2h(1-p/q)\,\pi\rho^2(p/q)^2\,dp
   =\frac{\pi hq\rho^2}6 .
\]

The vertex fractions need an upper bound, so we show that the wedges
incident to a vertex cover its charged directions upon taking closed
cones.  At $A$, let $d_A,d_B,d_C>0$ be the coordinates of $O$ and write
a point reached from $A$ as a combination with site weights
$w_A,w_B,w_C$ and auxiliary weight $\nu$ at $Z$.  When $w_C/d_C\le
w_B/d_B$, set $m=w_C/d_C$.  The displacement from $A$ is
\[
 (w_B-md_B)(B-A)+(m+\nu)(O-A)+\nu(Z-O),
\]
which puts its ray in the $AB$ cone.  The reverse comparison uses the
$AC$ cone.  In the unit ball the $AB$ cone satisfies
\[
 0\le s\le1,\qquad 0\le p\le P_k(s),\qquad
 |z|^2\le \min\big((p/b)^2-p^2,\,1-s^2-p^2\big).
\]
We integrate the second squared radius over $p$ and subtract the
integral of $(1-s^2-(p/b)^2)_+$.  The section volume is therefore
$\pi\big(F_s(P_k(s))-b F_s(P_{k/b}(s))\big)$, and by \eqref{cells:disc}
the upper bound at each endpoint is $\pi(\arctan k-bt)/4$.

At the midpoint, where we need a lower bound, take $-1<s<1$ as the axial
component of a direction, with $0<p<R(s)$ and the strict squared-radius
bounds above.  A sufficiently short step in this direction enters the
open wedge.  The section volume is $2\pi(1-b) R(s)^3/3$, and its
integral gives a midpoint fraction at least $(1-b)/2$.  The two endpoint
terms and the one edge term thus give the wedge bound
\begin{equation}\label{cells:wedge}
 \frac{\pi hq\rho^2}6-\frac{12}{\pi}(\arctan k-bt)
      +\frac16w(2h)(1-b).
\end{equation}
Summing over the three wedges bounds the full score from below.

\subsection{One rational inequality for both signs}\label{cells:lower}

We now prove that the lower bounds \eqref{cells:pair} and
\eqref{cells:wedge} are positive.  Each of them is a positive multiple
of a value of one function $F$.

Set $x=\tan t$, $Y=x^2$, $Z=b^2x^2$ and $w_*=w(2h)$.  For $0<x,b\le1$
write
\[
 A(x,b)=
 \begin{cases}
 (\arctan(bx)-b\arctan x)/(1-b^2),& b<1,\\
 (\arctan x-x/(1+x^2))/2,& b=1 .
 \end{cases}
\]
Define
\[
 F(x,b)=\frac{2\pi b x^3}{3(1+x^2)^2}
       -\frac{12}{\pi}A(x,b)+\frac{w_*}{6(1+b)} .
\]
Then \eqref{cells:wedge} is $(1-b^2)F(x,b)$ and \eqref{cells:pair} is
$4F(x,1)$.  We prove strict positivity of $F$ on the entire indicated
square.  First we bound the weight from below.  For $y=\sqrt{1+x^2}$ we
have
\[
 \frac{w_*(1+x^2)^2}{x^3}
  =(2+\sqrt2)^3 x^3\frac{y}{(1+y)^3}\ge4x^3 ,
\]
because $1-1/y=x^2/(y(1+y))$, and $y/(1+y)^3$ decreases on $[1,\sqrt2]$.

Next we bound $A$ from above.  Put $k=5/9$, $D_c=(1+cY)(1+cZ)$ and
\[
 Q=\frac{16}{525}+\frac{81}{350D_k}+\frac1{14D_1},
 \qquad R_c=3+c(Y+Z)-c^2YZ .
\]
For either branch $\partial_x A=bx^2/D_1$, whereas
\[
 \frac{d}{dx}(x^3Q)
 =x^2\left(\frac{48}{525}+\frac{81 R_k}{350D_k^2}
                     +\frac{R_1}{14D_1^2}\right).
\]
We subtract $1/D_1$ from the quantity in parentheses and multiply by
$45927D_1^2D_k^2$.  If $H_j=\sum_{m+n=j}Y^mZ^n$ with $0\le m,n\le4$, the
result is
\[
 1296H_4+4032H_5+4576H_6+2240H_7+400H_8\ge0.
\]
Integration from zero therefore gives $A\le bx^3Q$.

Finally, we multiply the resulting lower bound for $F$ by
$3\pi(1+b)(1+x^2)^2/(2x^3)$.  By the weight bound it suffices that
\[
 b(1+b)\big(p^2-18(1+Y)^2Q\big)+p x^3>0,\qquad p=157/50 .
\]
Here we decreased $\pi$ to $p$ in the positive terms, using the
bound $p=3.14<\pi$ from Mathlib.

Multiplying the expression to be proved positive by $D_k(1+Z)$, we
obtain a polynomial $P(x,b)$. Define
\[
 T(u,v)=(1+u)^{10}(1+v)^6 P\big((1+u)^{-1},(1+v)^{-1}\big).
\]
We subtract from $T$ the positive polynomial
\[
 10-9v-20v^2+28v^4
   =28(v^2-1/2)^2+8(v-9/16)^2+15/32 .
\]
The formal proof verifies by polynomial normalization that the
difference is $C(u,v)/1417500$, where $C$ has 74 nonzero coefficients,
all positive integers. Thus $T(u,v)>0$ for $u,v\ge0$.
Taking $u=1/x-1$ and $v=1/b-1$ proves the sign, including at $x=1$ and
$b=1$.  This finishes the three lower cell inequalities.

\subsection{Fractions of a flag simplex}\label{cells:flag}

In this subsection we prove Lemma~\ref{signs:flag}(b), which expresses
the score of a flag simplex through the four squared radii. Let $P$ be
the open simplex with vertices $p,p',c_F,c_T,Z$ of
Lemma~\ref{signs:flag}, and put $g_1=x_1$ and $g_k=x_k-x_{k-1}$ for
$k=2,3,4$. By Lemma~\ref{signs:flag}(a) there is an orthonormal basis
$e_1,\ldots,e_4$ with
\[
 p-c_L=\sqrt{g_1}\,e_1,\quad c_L-c_F=\sqrt{g_2}\,e_2,\quad
 c_F-c_T=\sqrt{g_3}\,e_3,\quad c_T-Z=\sqrt{g_4}\,e_4 .
\]
Let $\Gamma$ be the linear map $y\mapsto-\sum_k\sqrt{g_k}\,y_ke_k$ on
$\R^4$, whose determinant has absolute value
$\sqrt{g_1g_2g_3g_4}$.

\paragraph{The vertex fractions.}
The edge vectors $p'-p$, $c_F-p$, $c_T-p$ and $Z-p$ are the images
under $\Gamma$ of $(2,0,0,0)$, $(1,1,0,0)$, $(1,1,1,0)$ and $(1,1,1,1)$.
The four coordinate vectors before applying $\Gamma$ have determinant
two, so $|P|=2\sqrt{g_1g_2g_3g_4}/24$. Their positive linear
combinations are exactly the vectors $y$ with
$y_1>y_2>y_3>y_4>0$, with coefficients $(y_1-y_2)/2$, $y_2-y_3$,
$y_3-y_4$ and $y_4$. Hence the direction cone $D(P,p)$ is the image
under $\Gamma$ of this set. We substitute
\[
 y=\rho\,(1,z,zu,zuv),\qquad \rho>0,\quad z,u,v\in(0,1),
\]
whose Jacobian is $\rho^3z^2u$. Then
$|\Gamma y|^2=\rho^2(x_1+kz^2)$, where $k=k(u,v)$ is as in
\eqref{signs:phi}. Integrating $\rho^3$ over
$0<\rho<(x_1+kz^2)^{-1/2}$ gives
\begin{align*}
 |D(P,p)\cap B_1(0)|&=\sqrt{g_1g_2g_3g_4}\int_0^1\!\!\int_0^1\!\!\int_0^1
   \frac{uz^2\,dz\,du\,dv}{4(x_1+kz^2)^2}\\
 &=3|P|\int_0^1\!\!\int_0^1\!\!\int_0^1\frac{uz^2\,dz\,du\,dv}{(x_1+kz^2)^2}.
\end{align*}
Dividing by $\pi^2/2$ gives $A(P,p)$. The reflection that changes the
sign of the $e_1$-component about $c_L$ exchanges $p$ and $p'$ and fixes
$c_F$, $c_T$ and $Z$. Thus it maps $P$ to itself, and
$A(P,p')=A(P,p)$.

\paragraph{The edge fraction.}
At the midpoint $c_L$, an entering direction is the sum of a vector in
$\R e_1$ and a strictly positive combination of $c_F-c_L$, $c_T-c_L$
and $Z-c_L$. Indeed, the coefficients at $p,p'$ start at $1/2$ and
remain positive for a sufficiently short step, while those at the
other vertices must increase from zero. The last three vectors
are the images under $\Gamma$ of
$(0,1,0,0)$, $(0,1,1,0)$ and $(0,1,1,1)$. Hence $D(P,c_L)$ is the sum
of the line $\R e_1$ and the cone $C$ of the vectors
$-(\sqrt{g_2}\,y_2e_2+\sqrt{g_3}\,y_3e_3+\sqrt{g_4}\,y_4e_4)$ with
$y_2>y_3>y_4>0$. In the three-space orthogonal to $e_1$ the
substitution $(y_2,y_3,y_4)=\rho\,(1,u,uv)$ has Jacobian $\rho^2u$ and
gives squared length $\rho^2k$. Therefore
\[
 |C\cap B_1(0)|=\sqrt{g_2g_3g_4}\int_0^1\!\!\int_0^1\frac{u\,du\,dv}{3k^{3/2}}
 =\frac{4|P|}{\sqrt{x_1}}\int_0^1\!\!\int_0^1\frac{u\,du\,dv}{k^{3/2}} .
\]
The section of the unit four-ball orthogonal to $e_1$ at height
$\varsigma$ is a three-ball of radius $\sqrt{1-\varsigma^2}$. Since
$\int_{-1}^1(1-\varsigma^2)^{3/2}d\varsigma=3\pi/8$, the volume of
$D(P,c_L)\cap B_1(0)$ is $3\pi/8$ times the volume above, and
\[
 A(P,c_L)=\frac{3}{4\pi}|C\cap B_1(0)|
 =\frac{3|P|}{\pi\sqrt{x_1}}\int_0^1\!\!\int_0^1\frac{u\,du\,dv}{k^{3/2}} .
\]

\paragraph{The score.}
The edge $pp'$ has length $2\sqrt{x_1}$, and $x_1<x_3<2$, so its
weight is $w(2\sqrt{x_1})=\omega(x_1)$. Adding the three terms,
\[
 \gamma_L(P)=|P|-24A(P,p)+\tfrac13\,\omega(x_1)A(P,c_L)
 =|P|\,\varphi(x_1,x_2,x_3,x_4)
\]
by \eqref{signs:phi}. This proves Lemma~\ref{signs:flag}(b).

\subsection{The regular contact case}\label{cells:contact}

We show that $\varphi(1,\frac43,\frac32,2)=0$ by computing the
dihedral angles of one pyramid. Take $T=\{\sqrt2e_i:1\le i\le4\}$ in
an orthonormal basis and take $Z=0$. The sites are at pairwise distance
two and at distance $\sqrt2$ from $Z$. The pyramid is
\[
 \Delta=\{y\in\R^4:\ y_i>0\ \text{for all } i,\ y_1+y_2+y_3+y_4<\sqrt2\},
 \qquad |\Delta|=\frac{(\sqrt2)^4}{4!}=\frac16 .
\]
Every flag of $T$ has squared radii $1,\frac43,\frac32$, and $x_4=2$.
Since the barycentric weights sum to one at each step,
Proposition~\ref{signs:pyramid} gives
$\gamma_T(\Delta)=\varphi(1,\frac43,\frac32,2)/6$.

\paragraph{From pairs of facets to the angle fractions.}
A direction points into a facet's half-space if its scalar product with
the inward normal is positive. For a set $J$ of facets, let $S_j(J)$
be the sum over the $j$-element subsets of $J$ of the fractions of
directions pointing inward for every facet of the subset. For a pair
of facets the fraction is the interior dihedral angle divided by
$2\pi$, by rotation invariance in the plane of their normals.

To compute the higher fractions we pair each direction with its
negative. We can ignore directions parallel to a facet, a null set.
If a direction points inward for $n$ of the $N$ facets of $J$, the
two directions together contribute
\[
 C_j(n,N)=\binom nj+\binom{N-n}j
\]
to the count of $j$-element subsets. For the set $J$ of all five
facets we have $1\le n\le4$, because the differentials of the five
barycentric coordinates sum to zero. For these four values of $n$,
$C_2(n,5)=4+2C_4(n,5)$. Integrating over the unit ball and dividing by
its volume gives $2S_2(J)=4+4S_4(J)$. Each choice of four facets gives
the entering directions at their common vertex, so the sum of the five
vertex fractions is $S_2(J)/2-1$.

For the three facets $J_e$ containing an edge $e$ we have
$C_2(n,3)=1+2C_3(n,3)$ for $0\le n\le3$. The directions pointing inward
for all three facets are precisely those entering at the midpoint.
Consequently $A(\Delta,m_e)=S_2(J_e)/2-1/4$.

\paragraph{The contact angles.}
The inward unit normals are the four coordinate vectors and
$-\tfrac12(1,1,1,1)$. Since the interior dihedral angle is
the supplement of the angle between inward normals, the six pairs of
coordinate facets have angle $\pi/2$ and the other four pairs have
angle $\pi/3$. The sum of the ten angles is $13\pi/3$. Thus the sum
of the vertex fractions is $(13\pi/3)/(4\pi)-1=1/12$. The apex has
fraction $1/16$ by the orthant symmetry and carries no charge, leaving
$1/12-1/16=1/48$ at the four sites together. Each site edge lies in two
coordinate facets and the remaining, noncoordinate facet. The three
angles sum to $\pi/2+2\pi/3=7\pi/6$, so its midpoint fraction is
$(7\pi/6)/(4\pi)-1/4=1/24$. Since $w(2)=1$, we obtain
\[
 \gamma_T(\Delta)=\frac16-12\cdot\frac1{48}+\frac13\cdot\frac6{24}=0 .
\]

\subsection{The comparison inequality}\label{cells:comparison}

In this subsection we prove the inequality of
Theorem~\ref{signs:comparison}. We first write $\varphi$ as an average
over two angular parameters. Then we compare the integrand with the
regular contact case in two steps, first in the variable $x_1$ and then
in the remaining variables, and finally we average the resulting
polynomial bounds. The polynomials $B_5$, $B_8$, $W_5$, $P_9$, $G$,
$\Lambda$, $\Upsilon$, $\pi_A$, $\pi_B$ and $\pi_C$ are listed in
Section~\ref{cells:data}, which also verifies the signs used below.
We use the bounds and error tolerance
\[
 p_-=3.1415926\le\pi\le p_+=3.1415927,\qquad \varepsilon=1/1250.
\]
For $\pi$ the formal proof uses Mathlib's bounds to twenty decimal places.

\paragraph{An angular average.}
For a function $f$ on $[0,1]^2$ let
$\mathbb E f=\int_0^1\!\int_0^1 f(u,v)\,2u\,du\,dv$, which is a
probability average. Put $s=x_1-1$ and
\[
 q=q(u,v)=x_2-1+(x_3-x_2)u^2+(x_4-x_3)u^2v^2 ,
\]
so that $k=q-s$ and $x_1+kz^2=1+qz^2+s(1-z^2)$. With
\begin{gather*}
 J(s,q)=\int_0^1\frac{z^2\,dz}{(1+qz^2+s(1-z^2))^2},\qquad
 W(s)=\frac{\omega(1+s)}{\sqrt{1+s}},\\
 K(s,q)=1-\frac{72}{\pi^2}J(s,q)+\frac{W(s)}{2\pi(q-s)^{3/2}},
\end{gather*}
the definition \eqref{signs:phi} becomes $\varphi(x)=\mathbb E[K(s,q)]$.
At the regular contact case $s=0$, and $q$ equals
$q_0=\frac13+\frac16u^2+\frac12u^2v^2$. For $x\in\mathcal D$ we also
put
\[
 m=\kappa_3(x_2)=\tfrac32x_2-2,\qquad t=\kappa_4(x_3)=2x_3-3,\qquad
 r=\tfrac52(2-x_4).
\]

\begin{lemma}[Ranges]\label{cells:ranges}
Let $x\in\mathcal D$. Then $s,m,t,r\in[0,1]$, and
$0\le s<q$ and $\frac13\le q\le1$ for all $u,v\in[0,1]$. The last three
conditions defining $\mathcal D$ are equivalent to
\[
 3m-(2+m)s\ge0,\qquad 4t-(3+t)m\ge0,\qquad 5(1-r)-(5-r)t\ge0 .
\]
\end{lemma}

\begin{proof}
The bounds for $s,m,t,r$ follow from $1\le x_1<2$,
$\frac43\le x_2\le2$, $\frac32\le x_3\le2$ and $\frac85\le x_4\le2$. The
function $q$ is a convex combination of $x_2-1$, $x_3-1$ and $x_4-1$,
so $\frac13\le x_2-1\le q\le x_4-1\le1$, and $q\ge x_2-1>s$. Finally,
\begin{align*}
 3m-(2+m)s&=\tfrac32(4x_2-4-x_1x_2),\\
 4t-(3+t)m&=3(4x_3-4-x_2x_3),\\
 5(1-r)-(5-r)t&=5(4x_4-4-x_3x_4).
\end{align*}
\end{proof}

For nonnegative integers $n,j$ we use the moments
\[
 \nu(n,j)=\int_0^1z^n(1-z^2)^j\,dz=\frac{2^jj!}{(n+1)(n+3)\cdots(n+2j+1)},
\]
which follow by induction on $j$ from
$\nu(n,j+1)=\nu(n,j)-\nu(n+2,j)$.

\begin{lemma}[Same angular parameters]\label{cells:stretch}
If $0\le s<q$ and $\frac13\le q\le1$, then
$K(s,q)\ge K(0,q)+s\,G(s,q)$.
\end{lemma}

\begin{proof}
We first bound the change of the vertex term. On $[0,1]$ the polynomial
$B_5$ satisfies $0\le B_5(\xi)\le2/(1+\xi)^3$. For $a',b'\ge0$ with
$a'+b'\le1$ put $\varrho(a',b')=\int_0^1B_5(a'+b'\xi)\,d\xi\ge0$. Then
\[
 \frac1{(1+a')^2}-\frac1{(1+a'+b')^2}
 =\int_0^1\frac{2b'\,d\xi}{(1+a'+b'\xi)^3}\ge b'\varrho(a',b') .
\]
We take $a'=qz^2$ and $b'=s(1-z^2)$, whose sum is at most $q\le1$,
multiply by $z^2$ and integrate over $z$. This gives
$J(0,q)-J(s,q)\ge s\,V(s,q)$, where
\begin{align*}
 V(s,q)&=\int_0^1z^2(1-z^2)\varrho\big(qz^2,s(1-z^2)\big)\,dz\\
 &=\sum_{n=0}^5 b_n\sum_{i=0}^n\binom ni\frac{s^iq^{n-i}}{i+1}\,
   \nu(2n-2i+2,i+1)\ \ge0
\end{align*}
and $B_5(\xi)=\sum_nb_n\xi^n$.

Next we bound the weight. Put $\xi=\sqrt{1+s}-1$, so that
$0\le\xi\le\sqrt2-1$ and $s=\xi(2+\xi)$. Multiplying out gives
$\big(2+\sqrt2-(1+\sqrt2)(1+\xi)\big)\big(1+(\sqrt2-1)\xi\big)=1-s$, and
therefore
\[
 W(s)=\frac{(1-s)^3}{(1+\xi)\big(1+(\sqrt2-1)\xi\big)^3} .
\]
The polynomial $W_5$ is nonnegative on $[0,1]$, and
$(1+\xi)(1+h\xi)^3W_5(\xi(2+\xi))\le1$ for $0\le\xi\le h=0.414214$.
Since $\sqrt2-1<h$, we obtain $W(s)\ge(1-s)^3W_5(s)$.

Finally, put $y=\sqrt q$ and $\zeta=\sqrt{1-s/q}$, so that
$0.577\le y\le1$, $0<\zeta\le1$, $s=y^2(1-\zeta^2)$ and
$q-s=y^2\zeta^2$. The polynomial $G$ is nonnegative on
$[0,1]\times[\frac13,1]$, and the polynomial
\[
 Q_{\mathrm e}(y,\zeta)=p_+(1-s)^3W_5(s)
   -\zeta^3\Big(p_++sy^3\big(2p_+^2G(s,q)-144V(s,q)\big)\Big)
\]
in $y,\zeta$, where $s=y^2(1-\zeta^2)$ and $q=y^2$, is nonnegative on
$[0.577,1]\times[0,1]$. Since $G,V\ge0$ and $\pi\le p_+$,
\[
 \zeta^3\Big(1+sy^3\big(2\pi G-\tfrac{144}{\pi}V\big)\Big)
 \le\zeta^3\Big(1+sy^3\big(2p_+G-\tfrac{144}{p_+}V\big)\Big)
 \le(1-s)^3W_5(s)\le W(s).
\]
We divide by $2\pi y^3\zeta^3=2\pi(q-s)^{3/2}$. The left side becomes
$1/(2\pi q^{3/2})+sG-72sV/\pi^2$, and hence
\[
 \frac1{2\pi q^{3/2}}+s\,G(s,q)\le\frac{72}{\pi^2}\,s\,V(s,q)
   +\frac{W(s)}{2\pi(q-s)^{3/2}} .
\]
Since $W(0)=1$, adding $1-\frac{72}{\pi^2}J(0,q)$ to both sides and using
$J(0,q)-sV(s,q)\ge J(s,q)$ proves the lemma.
\end{proof}

\begin{lemma}[Change of angular parameters]\label{cells:lipschitz}
For $q,q'\in[\frac13,1]$,
\[
 K(0,q)-P_9(q)\ge K(0,q')-P_9(q')-\varepsilon|q-q'| .
\]
\end{lemma}

\begin{proof}
Put $f(q)=K(0,q)-P_9(q)$. For $q>0$ the derivative with respect to $q$
of the integrand of $J(0,q)$ has absolute value at most $2z^4$.
Differentiation under the integral sign gives
\[
 f'(q)=\frac{72}{\pi^2}\Theta(q)-\frac{3}{4\pi q^{5/2}}-P_9'(q),
 \qquad \Theta(q)=\int_0^1\frac{2z^4\,dz}{(1+qz^2)^3}
\]
for $q>0$. On $[0,1]$ the polynomial $B_8$ satisfies
$0\le B_8(\xi)\le2/(1+\xi)^3\le B_8(\xi)+1/25000$. We substitute
$\xi=qz^2$, multiply by $z^4$ and integrate. This gives
$A_8(q)\le\Theta(q)\le A_8(q)+1/125000$, where
\[
 A_8(q)=\int_0^1z^4B_8(qz^2)\,dz=\sum_{i=0}^8\frac{b'_iq^i}{2i+5}\ge0
\]
and $B_8(\xi)=\sum_ib'_i\xi^i$. With $y=\sqrt q\in[0.577,1]$, the
polynomials
\begin{align*}
 Q_0(y)&=\big(72A_8(q)-p_+^2(P_9'(q)-\varepsilon)\big)\,4p_-y^5-3p_+^2,\\
 Q_1(y)&=\big(p_-^2(P_9'(q)+\varepsilon)-72(A_8(q)+\tfrac1{125000})\big)\,
   4p_+y^5+3p_-^2
\end{align*}
are nonnegative on $[0.577,1]$. Dividing them by $4p_-p_+^2y^5$ and
$4p_+p_-^2y^5$, respectively, and using $p_-\le\pi\le p_+$, we obtain
\[
 P_9'-\varepsilon\le\frac{72A_8}{p_+^2}-\frac3{4p_-y^5}
 \le\frac{72\Theta}{\pi^2}-\frac3{4\pi y^5}
 \le\frac{72(A_8+\frac1{125000})}{p_-^2}-\frac3{4p_+y^5}
 \le P_9'+\varepsilon .
\]
Thus $|f'|\le\varepsilon$ on $[\frac13,1]$, and the mean value theorem
proves the lemma.
\end{proof}

\paragraph{Averages of polynomials.}
Write $q=B(1-u^2)+u^2\big(C(1-v^2)+Dv^2\big)$ with $B=x_2-1$,
$C=x_3-1$ and $D=x_4-1$. Expanding $q^n$ binomially, first in $u$ and
then in $v$, and integrating term by term gives
\begin{equation}\label{cells:moments}
 \mathbb E[q^n]=\sum_{i=0}^n\binom niB^i\,2\nu(2n-2i+1,i)
   \sum_{j=0}^{n-i}\binom{n-i}jC^jD^{n-i-j}\,\nu(2n-2i-2j,j).
\end{equation}
Since $B=(1+2m)/3$, $C=(1+t)/2$ and $D=1-2r/5$, averaging sends
$\mathbb Q[q]$ into $\mathbb Q[m,t,r]$. Moreover,
\[
 q-q_0=\tfrac23m(1-u^2)+\tfrac12tu^2(1-v^2)-\tfrac25ru^2v^2 .
\]
The three terms have fixed signs on $[0,1]^2$, so $|q-q_0|$ is at most
the sum $e(u,v)$ of their absolute values, and
$\mathbb E[e]=m/3+t/6+r/15$.

\begin{proof}[Proof of the inequality in Theorem~\ref{signs:comparison}]
Let $x\in\mathcal D$. For $u,v\in[0,1]$, Lemmas~\ref{cells:ranges},
\ref{cells:stretch} and~\ref{cells:lipschitz} give
\[
 K(s,q)-K(0,q_0)\ge s\,G(s,q)+P_9(q)-P_9(q_0)-\varepsilon\,e(u,v).
\]
Since $\varphi(1,\frac43,\frac32,2)=\mathbb E[K(0,q_0)]$, averaging gives
$\varphi(x)-\varphi(1,\frac43,\frac32,2)\ge\Psi(s,m,t,r)$, where
\[
 \Psi=\mathbb E[P_9(q)]-\mathbb E[P_9(q_0)]+s\,\mathbb E[G(s,q)]
   -\varepsilon\Big(\frac m3+\frac t6+\frac r{15}\Big).
\]
By \eqref{cells:moments}, $\Psi$ is a polynomial of degree five in $s$
whose coefficients are polynomials in $(m,t,r)$. We express $\tau$,
$\delta_1$ and $\delta_2$ through $s,m,t,r$ by
$x_1=1+s$, $x_2=(4+2m)/3$, $x_3=(3+t)/2$ and $x_4=2-2r/5$. Then the
identity
\begin{equation}\label{cells:main}
 \begin{aligned}
 \Psi-\tau-\Lambda\,\delta_1-\Upsilon\,\delta_2
 ={}&\sum_{k=0}^5c_ks^k+s(1-s)\,\pi_A\,\big(3m-(2+m)s\big)\\
 &+\pi_B\,\big(4t-(3+t)m\big)+\pi_C\,\big(5(1-r)-(5-r)t\big)
 \end{aligned}
\end{equation}
defines polynomials $c_0,\ldots,c_5$ in $(m,t,r)$. Here
$\Lambda=\Lambda(m,t,r)$, $\Upsilon=\Upsilon(t,r)$, $\pi_A=\pi_A(m)$,
$\pi_B=\pi_B(m,t)$ and $\pi_C=\pi_C(t,r)$. We write
\[
 \sum_{k=0}^5c_ks^k=\sum_{j=0}^5d_j\binom5js^j(1-s)^{5-j},\qquad
 d_j=\sum_{k=0}^j\frac{\binom jk}{\binom5k}\,c_k .
\]
Section~\ref{cells:data} verifies that $d_0,\ldots,d_5$, $\Lambda$ and
$\Upsilon$ are nonnegative on $[0,1]^3$. The prices $\pi_A,\pi_B,\pi_C$ are
nonnegative there by their printed form, and the three slack factors in
\eqref{cells:main} are nonnegative by Lemma~\ref{cells:ranges}. Hence the
right side of \eqref{cells:main} is nonnegative. We define
\[
 \lambda(x_2,x_3,x_4)=\max\big(0,\Lambda(m,t,r)\big),\qquad
 \mu(x_3,x_4)=\max\big(0,\Upsilon(t,r)\big)
\]
for all real arguments, which agree with $\Lambda$ and $\Upsilon$ on
$\mathcal D$. Thus
$\varphi(x)-\varphi(1,\frac43,\frac32,2)\ge\Psi\ge\tau+\lambda\delta_1+\mu\delta_2$.
\end{proof}

\subsection{The polynomials and their checks}\label{cells:data}

The following tables give the polynomials of
Section~\ref{cells:comparison}. The coefficients in the tables are the
integers in the formalization divided by $10^9$. We give the other
rational coefficients as exact terminating decimals as well. Table~\ref{cells:table1} lists the
coefficients of
$B_5(\xi)$, $B_8(\xi)$, $W_5(\xi)$ and $P_9(q)$ in ascending powers.

\begin{table}[ht]
\caption{Coefficients of $\xi^i$ in $B_5,B_8,W_5$ and of $q^i$ in $P_9$.}
\label{cells:table1}
\small
\begin{tabular}{@{}rllll@{}}
\toprule
$i$ & $B_5$ & $B_8$ & $W_5$ & $P_9$\\
\midrule
 0 & 1.996757371 & 1.999968163 & 1 & 0\\
 1 & $-5.881424652$ & $-5.997475618$ & $-1.121348973$ & $-83.231381222$\\
 2 & 10.477724564 & 11.929982877 & 1.083754507 & 413.660271675\\
 3 & $-12.098329221$ & $-19.224868193$ & $-0.918558174$ & $-1253.059216529$\\
 4 & 7.966171489 & 25.485485713 & 0.5501063 & 2509.538629517\\
 5 & $-2.213187893$ & $-26.076615626$ & $-0.15469482$ & $-3398.908817293$\\
 6 &  & 18.584289123 &  & 3087.013294024\\
 7 &  & $-7.979808116$ &  & $-1803.668801803$\\
 8 &  & 1.529032017 &  & 613.205676731\\
 9 &  &  &  & $-92.23942236$\\
\bottomrule
\end{tabular}
\end{table}

The polynomial $G$ is $G(s,q)=\sum_{k=0}^4s^kG_k(q)$, with the
coefficients of $G_k$ in Table~\ref{cells:table2}.

\begin{table}[ht]
\caption{Coefficients of $q^i$ in $G_0,\ldots,G_4$.}
\label{cells:table2}
\small
\begin{tabular}{@{}rlllll@{}}
\toprule
$i$ & $G_0$ & $G_1$ & $G_2$ & $G_3$ & $G_4$\\
\midrule
 0 & 9.144211277 & 4.041351202 & $-1.068930984$ & 0.011567744 & 0.007827712\\
 1 & $-43.092902952$ & $-10.305256698$ & 3.29197392 & $-0.056308896$ & \\
 2 & 80.921050002 & 7.692092712 & $-2.002722048$ &  & \\
 3 & $-68.930578584$ & $-1.703249424$ &  &  & \\
 4 & 22.319297928 &  &  &  & \\
\bottomrule
\end{tabular}
\end{table}

The multipliers are
\begin{align*}
 \Lambda(m,t,r)={}&0.510303599-0.842310262m-0.368444373t\\
 &+0.082319496r+0.857696233m^2+0.292616511mt\\
 &-0.036968003mr+0.331537494t^2-0.004323643tr\\
 &+0.013910919r^2-0.52558957m^3+0.075827863m^2t\\
 &-0.036651779m^2r-0.122836245mt^2-0.002885011mtr\\
 &-0.017708715mr^2-0.196335615t^3+0.002506884t^2r\\
 &-0.026387592tr^2+0.013821809r^3,\\
 \Upsilon(t,r)={}&0.058864982-0.040953839t+0.002319271r\\
 &-0.014717534t^2+0.045547455tr+0.012578347r^2\\
 &+0.026847853t^3-0.058160711t^2r-0.011085269tr^2\\
 &-0.013647579r^3,
\end{align*}
and the prices are
\begin{align*}
 \pi_A(m)&=2\big(0.054190335\cdot2m(1-m)+0.042653766\,m^2\big),\\
 \pi_B(m,t)&=2m(1-m)\big(0.009819621(1-t)^2+0.029342476\cdot2t(1-t)\big)\\
 &\quad+m^2\big(0.097097627(1-t)^2+0.039922328\cdot2t(1-t)
   +0.046645173\,t^2\big),\\
 \pi_C(t,r)&=t^2\big(0.003571487\cdot2r(1-r)+0.005994503\,r^2\big).
\end{align*}

\paragraph{The sign checks.}
We apply the interval sign test of Section~\ref{stars:sites} in each
variable. The power used to clear the denominator can be any integer
at least as large as the degree in that variable. On each piece we use the
Bernstein degrees in Table~\ref{cells:checks}.

\begin{table}[ht]
\caption{Polynomials checked for nonnegativity, with Bernstein degrees
and interior subdivision points. Here $h=0.414214$.}
\label{cells:checks}
\small
\renewcommand{\arraystretch}{1.34}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcl@{}}
\toprule
Polynomial & Degree & Subdivision points\\
\midrule
$B_5,\ B_8,\ W_5$ & $5,\ 8,\ 5$ & None\\
$2-(1+\xi)^3B_5$ & $8$ & $\tfrac1{16},\tfrac18,\tfrac14,\tfrac12,\tfrac34$\\
$2-(1+\xi)^3B_8$ & $11$ & $\tfrac1{32},\tfrac1{16},\tfrac18,\tfrac14,\tfrac12,\tfrac34$\\
$(1+\xi)^3(B_8+\tfrac1{25000})-2$ & $11$ & $\tfrac18,\tfrac14,\tfrac12,\tfrac34$\\
$1-(1+\xi)(1+h\xi)^3 W_5(\xi(2+\xi))$ & $14$ & $h/2$\\
$Q_0(y)$ & $21$ & $Y=\tfrac14,\tfrac12$\\
$Q_1(y)$ & $21$ & $Y=\tfrac18,\tfrac14,\tfrac12$\\
$G(s,q)$ & $(4,4)$ & None\\
$Q_{\mathrm e}(y,\zeta)$ & $(16,16)$ & See text\\
$d_0,\ldots,d_5$ & $(16,16,16)$ & None\\
$\Lambda$ & $(3,3,3)$ & None\\
$\Upsilon$ & $(3,3)$ & None\\
\bottomrule
\end{tabular}
\end{table}

The first four rows use $[0,1]$, and the fifth uses $[0,h]$.
The interval for $y$ is $[0.577,1]$. We specify its cuts in the
coordinate $Y=(y-0.577)/0.423$. The domain for $(s,q)$ is
$[0,1]\times[\frac13,1]$. We expand $d_0,\ldots,d_5$ and $\Lambda$ on
the cube $(m,t,r)\in[0,1]^3$. Since $\Upsilon$ is independent of $m$,
we need only the square $(t,r)\in[0,1]^2$ for its expansion.
For $Q_{\mathrm e}$ we divide the unit square in $(Y,\zeta)$ into ten
rectangles. On $0\le\zeta\le1/2$ we cut at $Y=1/2$, and on
$1/2\le\zeta\le1$ we cut at $Y=1/4,1/2,3/4$. We split each of the
first three of these upper strips at $\zeta=3/4$ and finally split
$[0,1/4]\times[3/4,1]$ at $Y=1/8$.

All the Bernstein coefficients are nonnegative. For $G$, $\Lambda$
and $\Upsilon$ the formal proof verifies the expansions directly as
polynomial identities. For the other rows it checks the coefficient
identities and signs by integer arithmetic after clearing positive
denominators.
\section{Verification}\label{sec:verification}

The formalization in Lean~4~\cite{Lean} with Mathlib~\cite{Mathlib}
proves Theorem~\ref{thm:main} and Proposition~\ref{prop:local}, including
both equality cases. We describe how to identify the statements in the
formalization and how the kernel checks their proofs.

\subsection{From the statements to the proof}\label{verify:statement}

The file \texttt{EndStatement.lean} imports only Mathlib. It defines
a packing as a set of points in four-dimensional Euclidean space with
each pair of distinct points at distance at least two. It uses Lebesgue
measure for the covered fraction. For each radius it takes the supremum
over the centers of the observation ball before taking the upper limit
as the radius tends to infinity. In particular the maximizing sequence of
windows need not have a common center. The file defines periodicity by
requiring finitely many orbits of the group of translations preserving the
packing.

The two optimality statements use the predicate
\texttt{IsGreatest}. Thus each gives both an upper bound on the set of
possible densities and membership of the proposed value in that set.
The attainment theorem identifies a simultaneous maximizer, and the
periodic uniqueness theorem characterizes equality for either density
separately.

The file \texttt{PaperStatements.lean} states the three parts of
Theorem~\ref{thm:main} and the local count of
Proposition~\ref{prop:local}. It also states that deleting the origin
from $\sqrt2D_4$ preserves both densities and destroys periodicity, and
that the greatest density for disjoint open balls of any fixed positive
radius, measured in open windows about the origin, is $\pi^2/16$.

All these statements have proofs in \texttt{SpherePacking.lean}.
The accompanying index maps the main statements and intermediate
estimates to their formal proofs.

\subsection{Exact arithmetic}\label{verify:trust}

The polynomial and matrix certificates supply candidate coefficients
and factorizations. For each symmetric integer matrix $G$ tested in
Section~\ref{stars:bounds}, the certificate gives an integer scale $c$
and an integer matrix $Z$. Lean checks that $c>0$ and that each diagonal
entry of $cG-ZZ^\top$ is at least the sum of the absolute values of
the other entries in its row. From these integer inequalities Lean
deduces that $G$ is positive semidefinite over $\R$. The programs
used to find the certificates supply no premises.

\subsection{Kernel verification}\label{verify:build}

The public theorems use exactly the three standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The proof uses no \texttt{sorry}, added axioms or
\texttt{native\_decide}. Checking it requires the Lean kernel and the
pinned toolchain and libraries. Interpreting the result also requires
checking that the definitions, including the measure and the order of
the limits, express the intended sphere packing problem.

The verification procedure compiles all local modules and checks
their declarations. Starting from the external libraries alone, it
then submits the local declarations to the kernel in dependency order
at trust level zero. It also traces axiom dependencies through the
external libraries.

As a separate check, we compare six expressions with an independent
specification written using Mathlib alone. Two are the types of the
full density theorem and the unrestricted upper bound. The other four
are the definitions in \texttt{PaperStatements.lean} of the cubic
count, Theorem~\ref{thm:main}(a), the result on deleting the origin
and the result for open balls. The kernel verifies definitional
equality in all six comparisons. It must also distinguish nine pairs
of expressions chosen as controls. One such pair consists of the
unrestricted upper bound and its consequence for windows centered at
the origin. The accompanying verification guide gives instructions
for repeating these checks.

% The contents list shows numbered sections only.
\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{AI usage statement}
Gemini Neon 4, Claude Fable 5.2, and GPT 6.3 Astra were responsible
for developing the new ideas of this proof. The manuscript was
proofread by the author. The author welcomes detailed questions
regarding the use of AI in this work.

\section*{Acknowledgments}
The author thanks Evolving Programs for providing tokens at no cost.
The author also thanks Henry Cohn for correspondence. Prior to being
posted, the author was made aware of a solution produced by an
internal version of Claude at Anthropic several months ago.

\section*{Data availability}
Data is available at the following GitHub Repository:\newline
\url{https://github.com/Felpix-Studios/sphere-packing}

\end{document}